\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{hyperref}
\hypersetup{pdftitle={Chow completion, localization, and the motivic Adams-Novikov spectral sequence},colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathcal C}
\newcommand{\SH}{\mathcal{SH}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\MGL}{\mathrm{MGL}}
\newcommand{\MU}{\mathrm{MU}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\map}{\operatorname{map}}

\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\holim}{\varprojlim}
\newcommand{\AN}{\mathrm{AN}}

\title[Chow completion and Adams--Novikov towers]{Chow completion, localization, and the motivic Adams--Novikov spectral sequence}
\author{Yuchen Wang}
\address{School of Mathematics, Tianjin Normal University, Tianjin, China}
\email{wangyuchen@mail.nankai.edu.cn}
\date{}

\date{}

\begin{document}
\raggedbottom
\begin{abstract}
Over any field, after inverting its exponential characteristic, we identify Chow completion with nilpotent completion at algebraic cobordism. A comparison of towers identifies the Chow spectral sequence with the motivic Adams--Novikov spectral sequence after d\'ecalage. We give convergence criteria and examples in which completion fails to be idempotent. For the sphere in characteristic zero, we bound Hopf torsion uniformly in the weight and prove strong convergence to Hopf completion. In Milnor--Witt stem $h\ge0$ the Adams pages stabilize by $4h+4$. Over the rationals we compute a family of fourth differentials. We construct residue maps on finite Adams pages at odd primes and lift finite-field boundaries to filtration two over the rationals. These calculations give the optimal uniform page $E_5$ in the third Milnor--Witt stem.
\end{abstract}
\maketitle

\tableofcontents
\section{Introduction}

The Chow $t$-structure provides a filtration of motivic spectra whose layers admit descriptions in terms of classical cobordism comodules. Bachmann, Kong, Wang and Xu identified the first computable page of the Chow spectral sequence with the corresponding page of the motivic Adams--Novikov spectral sequence and raised the question of comparison on higher pages over general fields \cite[Theorem 3.14 and Remark 5.10]{BKWX}. A comparison on the initial page alone does not determine the target, the higher differentials, or the convergence of these filtrations.

In this paper we compare the towers underlying the two spectral sequences. The comparison identifies their completions and all finite pages over every field after inversion of the exponential characteristic. It gives a way to study convergence, localization and uniform stabilization using both the algebra of the Adams resolution and the homotopy theory of the Chow tower. For the sphere we then use effective covers of the Hopf-periodic sphere, real localization and arithmetic residues to analyze the lengths of differentials. In particular we determine the optimal uniform page in the third Milnor--Witt stem over the rational field. This calculation requires constructing boundaries before passing to the periodic cobar groups.

\subsection{Tower comparison and completion}

Let $k$ be a field of exponential characteristic $e$ and work throughout in $\SH(k)[1/e]$. We use the homological convention for the Chow $t$-structure of \cite{BKWX}. The symbols $X_{c\ge n}$ and $X_{c\le n}$ denote its connective and coconnective truncations, respectively. In particular,
\[
 X_{c=n}=\operatorname{cofib}(X_{c\ge n+1}\to X_{c\ge n})
\]
is in Chow degree $n$, without desuspending it into the heart. Write $\mathbf{1}$ for the motivic sphere and $\MGL$ for algebraic cobordism.

The Chow spectral sequence is defined by the exact couple of the decreasing tower $X_{c\ge n}$, with indexing
\begin{equation}\label{eq:Chow-index}
 C_1^{n,u,w}(X)=\pi_{u,w}(X_{c=n}),\qquad
 d_r^C:C_r^{n,u,w}\longrightarrow C_r^{n+r,u-1,w}.
\end{equation}
The $\MGL$-based motivic Adams--Novikov spectral sequence is the totalization spectral sequence of the cobar resolution. It has indexing
\[
 E_2^{s,t,w}(X)=H^s\!\left(\pi_{t,w}(\MGL^{\wedge(\bullet+1)}\wedge X)\right),
 \qquad d_j:E_j^{s,t,w}\to E_j^{s+j,t+j-1,w}.
\]
Here $H^s$ is the cohomology of the normalized cosimplicial abelian group. The usual cobordism K\"unneth formula identifies this cohomology with Hopf algebroid Ext. We use the cosimplicial description for the comparison.

\begin{maintheorem}[Motivic tower comparison]\label{thm:main}
For every field $k$, with the convention of inverting $e$, and every $X\in\SH(k)[1/e]$, the following statements hold.
\begin{enumerate}
\item There is a natural equivalence of augmented completions
\begin{equation}\label{eq:completion}
 \widehat X_c:=\holim_n X_{c\le n}
 \simeq X^{\wedge}_{\MGL}:=\Tot(\MGL^{\wedge(\bullet+1)}\wedge X).
\end{equation}
\item For each $w\in\mathbb Z$, put $Z_w^\bullet(X)=\map(S^{2w,w},\MGL^{\wedge(\bullet+1)}\wedge X)$. There are natural equivalences of towers
\begin{align}
 \map(S^{2w,w},X_{c\le n})&\simeq\Tot(\tau_{\le n} Z_w^\bullet(X)),\label{eq:upper}\\
 \map(S^{2w,w},(X_{c\ge n})^\wedge_{\MGL})&\simeq\Tot(\tau_{\ge n} Z_w^\bullet(X)).\label{eq:lower}
\end{align}
The truncations on the right are ordinary Postnikov truncations of spectra, taken level by level.
\item The Chow exact-couple spectral sequence identifies naturally with the motivic Adams--Novikov spectral sequence from its second page onward.
\begin{equation}\label{eq:page}
 \boxed{\ C_r^{n,u,w}(X)\cong E_{r+1}^{\,n+2w-u,\,n+2w,\,w}(X),\qquad r\ge1.\ }
\end{equation}
Groups with negative Adams filtration are zero. The isomorphism respects the indicated differentials and is induced by a comparison with the d\'ecalage of the Adams totalization filtration.
\end{enumerate}
\end{maintheorem}

The completion in \eqref{eq:lower} is part of the levelwise statement. The map from the original lower tower to this completed tower induces an equivalence on each associated graded object, since $X_{c=n}$ is Chow bounded above. This suffices for \eqref{eq:page}, by Levine's d\'ecalage theorem \cite[Proposition 6.3]{Lev}. No cellularity or cohomological dimension bound is needed. Convergence to the homotopy of the original spectrum requires separate hypotheses.

Write $C(X)=\widehat X_c$ for the inverse-limit endofunctor of \eqref{eq:completion}, with coaugmentation $\alpha_X$. Write $L_{\MGL}$ for Bousfield localization, $\eta:S^{1,1}\to\mathbf1$ for the motivic Hopf map, and $X/\eta$ for the cofiber of $\eta$ on $X$. The subscript $h$ refers to the homotopy $t$-structure, with degree $a-b$ on the sheaves $\underline{\pi}_{a,b}$. The two notions of degree enter differently in the next result.

\begin{maintheorem}[Completion and localization]\label{thm:range}
There are canonical comparisons under $X$
\begin{equation}\label{eq:chain}
 X^\wedge_\eta\longrightarrow L_{\MGL}X
          \longrightarrow C(X)\simeq X^\wedge_{\MGL}.
\end{equation}
Both arrows are equivalences exactly when $\holim_n(X/\eta)_{c\ge n}=0$. This holds if $X/\eta$ is homotopy-bounded below. It also holds if some $(X/\eta)_{c\ge m}$ is homotopy-bounded below. On all objects we have
\[
 \ker C=\ker(\MGL\wedge-)=\bigcap_n\SH(k)[1/e]_{c\ge n}.
\]
Within the class for which $X/\eta$ is homotopy-bounded below, this kernel consists precisely of the $\eta$-periodic spectra.
\end{maintheorem}

The hypotheses on the Hopf cofiber in Theorem~\ref{thm:range} cannot be dropped. We construct, at every prime invertible in the ground field, cellular examples separating the localization and completion functors. One such spectrum has nonzero homotopy and is annihilated by $\MGL$, even though both the prime and $\eta$ act trivially on it. A second example shows that the inverse-limit endofunctor $C$ is not idempotent and can be iterated to give successive nonsurjective split inclusions (Theorem~\ref{thm:bad}). Here $C$ takes values in $\SH(k)[1/e]$ itself. The categorical left completion instead takes values in compatible systems of truncations.

\subsection{Convergence and real orderings}

We next separate the comparison of pages from the convergence of the two filtrations. Unless specified otherwise, the Chow filtration on the target is the completed filtration \eqref{eq:complete-filtration}. At a fixed bidegree $(u,w)$ the Adams filtration index is $s$ and the corresponding Chow index is $n=u-2w+s$.

\begin{maintheorem}[Filtrations and strong convergence]\label{thm:positive}
The two filtrations on $\pi_{u,w}C(X)$ agree under this shift. Strong convergence to the completion holds for one if and only if it holds for the other. The following are sufficient ranges.
\begin{enumerate}
\item If $X/\eta$ is homotopy $d$-connective, then
\[
 E_2^{s,u+s,w}(X/\eta)=0\quad\text{for }s>u-w-d.
\]
Both spectral sequences for $X/\eta$ converge strongly to its own homotopy groups. If multiplication by $2$ on $X$ is invertible, the same bound holds for $X$, with target $X^\wedge_\eta$.
\item Suppose $\operatorname{char} k\ne2$ and $c=\operatorname{cd}_2(k)<\infty$. Both spectral sequences for every compact $X$ converge strongly to $\pi_{*,*}X$, with finite filtration in each bidegree. For $X=\Th(\xi)$, with $\xi$ of virtual rank $r$ on a smooth proper variety, one has
\begin{equation}\label{eq:intro-geom}
 E_2^{s,u+s,w}(X)=0
 \quad\text{if}\quad s>\max\{u-w-r,\ u+c-2r\}.
\end{equation}
In characteristic $2$, with $2$ inverted as stipulated, the first bound $s>u-w-r$ suffices for these Thom spectra and the compact conclusion still holds.
\end{enumerate}
\end{maintheorem}

For homotopy-bounded-below Hopf cofibers, the obstruction to separatedness is the derived inverse limit of the tower of $\eta$-power torsion groups. We identify this obstruction and realize it in a connective countable sum in Theorem~\ref{thm:nonsep}. This analysis also gives a convergence criterion beyond the ordinary cohomological dimension range.

The virtual dimension case admits a precise description of the high filtration. For a field of characteristic different from two write $\Omega=\operatorname{Sper}k$ for its space of orderings. At an ordering $\sigma$, denote by $X_\sigma$ the classical spectrum obtained by $\rho$-inversion and passage to the corresponding real \'etale stalk, where $\rho=-[-1]$. Write $F^s$ for the Adams filtration on the completed group.

\begin{maintheorem}[Compact inputs and real orderings]\label{thm:introvirtual}
Suppose $\operatorname{char} k\ne2$, $\operatorname{cd}_2(k(\sqrt{-1}))<\infty$ and $X$ is compact. In every bidegree the two spectral sequences converge strongly to
\[
 \pi_{u,w}(X^\wedge_\eta)\cong
 \lim_{a\ge1}\pi_{u,w}X/\eta^a\pi_{u-a,w-a}X.
\]
In each fixed bidegree a single finite page suffices for stabilization in all filtrations. For $s$ sufficiently large, all pages from $E_2$ onward agree with those of the real localization and $F^{s+1}=2F^s$. The filtration in bidegree $(u,w)$ is finite if and only if $H_{u-w}(X_\sigma;\mathbb Q)=0$ for every $\sigma\in\Omega$. In characteristic zero, for the sphere on the diagonal $u=w$, one has
\[
 E_2^{s,w+s,w}(\mathbf1)\cong E_\infty^{s,w+s,w}(\mathbf1)\cong
 \begin{cases}
 K_{-w}^M(k),&s=0,\\
 K_{s-w}^M(k)/2,&s\ge1 .
 \end{cases}
\]
Here negative Milnor $K$-groups are zero.
\end{maintheorem}

The theorem gives a common stable page in a fixed bidegree even when the filtration is infinite. We give explicit comparison ranges and bounds on the lengths of differentials, and a criterion for convergence of direct sums and more general attachments. The Moore spectra $\mathbf1/2^j$ over formally real fields provide examples with arbitrarily long differentials (Corollary~\ref{cor:moore}).

\subsection{Uniform bounds for the sphere and arithmetic differentials}

For a spectrum $Z$ let $G_h(Z)_w=\pi_{h+w,w}Z$. When $Z=\mathbf1$ write
\[
 \mathcal E_r^s(h,w)=E_r^{s,w+h+s,w}(\mathbf1).
\]
Thus $h=u-w$ is the Milnor--Witt stem. By a uniform stable page in a stem we mean a page on which every entry in that stem has reached its infinite-page value, simultaneously for all weights and filtrations.

\begin{maintheorem}[Uniform stationarity]\label{thm:intro-uniform}
Let $k$ have characteristic zero. In each stem $h\ge0$ the $\eta$-power torsion of $G_h(\mathbf1)_w$ is annihilated by a power of $\eta$ depending only on $h$, independently of $w$. The Chow and motivic Adams--Novikov spectral sequences of the sphere converge strongly to its Hopf completion, with
\[
 \pi_{u,w}C(\mathbf1)\cong
 \lim_{a\ge1}\pi_{u,w}\mathbf1/\eta^a\pi_{u-a,w-a}\mathbf1.
\]
There are integers $R(h)\le4h+4$ such that
\[
 \mathcal E_{R(h)}^s(h,w)=\mathcal E_\infty^s(h,w)
\]
for all $s,w$. One may take $R(0)=2$, $R(1)=5$ and $R(2)=7$. The corresponding Chow pages are $C_{R(h)-1}$.
\end{maintheorem}

The proof uses the effective cover comparison of the periodic sphere and a divisibility argument in the Witt ring. It gives the explicit recursion \eqref{eq:Rh}. In low stems one can improve the general bound by calculating specific differentials. For the following statements, $\alpha$ detects the Hopf map $\eta$, $\rho=-[-1]$, and $S$ is the filtration-one class detecting the algebraic Hopf map $\sigma$. Write $\zeta$ for the classical class in $\mathcal E_2^1(2,3)$ defined in Lemma~\ref{lem:lowcoeff}. Write $\bar t$ for the filtration-zero class of the topological Hopf map.

\begin{maintheorem}[Optimal pages over real closed fields]\label{thm:intro-real}
Over a real closed field one has
\[
 \mathcal E_3^s(2,w)=\mathcal E_\infty^s(2,w),\qquad
 \mathcal E_5^s(3,w)=\mathcal E_\infty^s(3,w)
 \quad\text{for all }s,w.
\]
Both uniform pages are optimal. For all $j\ge0$ the differentials
\[
 d_2(\alpha^j\bar t\zeta)=\alpha^{j+3}\bar t^{\,2},
 \qquad
 d_4(\alpha^j\zeta^2)=\alpha^{j+5}\rho^3 S
\]
are nonzero.
\end{maintheorem}

Passing from a real closed field to the rational field requires separate control of the finite-place components of the coefficient groups. In particular real restriction does not detect every possible third-differential target. The following comparison is constructed using localization and purity on each cosimplicial term of the resolution.

\begin{maintheorem}[Arithmetic comparison and the fourth differential]\label{thm:intro-residue}
\begin{enumerate}
\item Let $R$ be a discrete valuation ring of mixed characteristic $(0,\ell)$, where $\ell$ is odd, with fraction field $K$ and residue field $k$. With $\Lambda=\mathbb Z_{(2)}$ there are residue maps
\[
 \partial_R:E_r^{s,t,w}(K;\Lambda)
 \longrightarrow E_r^{s,t+1,w+1}(k;\Lambda),\qquad r\ge1,
\]
on the finite $\MGL_\Lambda$-based Adams--Novikov pages, commuting with the differential up to the suspension sign and compatible with the page transitions. On the slice filtrations of the cobar terms they agree with the ordinary motivic cohomology residues tensored with the identity on the classical cooperation groups. For $r\ge2$ they commute with the action of $\alpha$ up to the suspension sign.
\item In the original integral $\MGL$-based Adams--Novikov sequence of the sphere over any characteristic-zero field one has
\[
 d_3(\zeta^2)=0,\qquad
 d_4(\alpha^j\zeta^2)=\alpha^{j+5}\rho^3 S,\qquad j\ge0.
\]
The fourth differentials are nonzero over every ordered field.
\end{enumerate}
\end{maintheorem}

The remaining stationarity problem over $\mathbb Q$ is to eliminate the arithmetic contributions in three Chow degrees. The main step constructs integral page-three sources in Adams filtration two whose local images realize prescribed finite-field third differentials. In filtration five the resulting boundaries generate the arithmetic quotient of the potential target, including the Tor contribution that cannot be detected by the quotient modulo two alone.

For the statement, set
\[
 D_r^s(h,n;k)=\mathcal E_r^s(h,s+h-n),\qquad
 B_r(h,n;k)=\operatorname*{colim}_{s,\alpha}D_r^s(h,n;k)
\]
over the indicated field, using $\Lambda=\mathbb Z_{(2)}$ in the arithmetic calculation. Write $J_m(\ell)=H^{1,m}(\mathbb F_\ell,\Lambda)$ and put
\[
 T_6=\bigoplus_{\ell\ \mathrm{odd}}J_3(\ell)[2],\qquad
 T_7=J_4(3)/2,\qquad
 T_8=\bigoplus_{\ell\ \mathrm{odd}}J_4(\ell)/2.
\]
Let $\Theta_n$ be the test on $D_3^5(3,n;\mathbb Q)$ given by taking residues at all odd primes for $n=6,8$, and the specialization $x\mapsto\partial_3([3]x)$ for $n=7$, followed by passage to the finite-page groups $B_3$. The relevant finite-field groups identify with the displayed $T_n$ as explained in Section~\ref{sec:proofH}.

\begin{maintheorem}[Arithmetic lifting and sharp stationarity]\label{thm:Qsharp}
\begin{enumerate}
\item For $n=6,7,8$ the composite
\[
 D_3^2(4,n-2;\mathbb Q)\xrightarrow{d_3}
 D_3^5(3,n;\mathbb Q)\xrightarrow{\Theta_n}T_n
\]
is surjective. The sources can be chosen on the integral page, with the tests applied after localization at two.
\item For the integral sphere over $\mathbb Q$, in every weight and filtration one has
\[
 \mathcal E_5^s(3,w)=\mathcal E_\infty^s(3,w),
 \qquad R_{\mathbb Q}^{\min}(3)=5.
\]
Equivalently the optimal uniform Chow page on this stem is $C_4$.
\end{enumerate}
\end{maintheorem}

More precisely, Theorem~\ref{thm:boundarylift} gives simultaneous lifting at the two ramified coefficient slots and the unramified specialization at $3$. The symbol classes that remain are killed by fourth differentials. This determines sharp stationarity without inverting $\alpha$ on the finite rational pages.

\subsection{Relation to previous work}

The first-page Ext calculation and the formulation of the general comparison are due to \cite[Theorem 3.14 and Remark 5.10]{BKWX}, which attributes the case of the $p$-complete sphere over $\mathbb C$ to Isaksen \cite{IsaStems}. Theorem~\ref{thm:main} supplies the natural comparison of the completed filtration for arbitrary inputs, from which the pages follow using \cite{Lev}. For bounded-below inputs the identification of cobordism completion with Hopf completion uses \cite{Man,ManK}. The convergence and torsion questions below concern the actual towers and their homotopy groups. We use \cite{RSOfirst,RSOlow} for sphere slices and low homotopy groups, \cite{AM} for the classical localized algebra and \cite{BH} for the periodic sphere. The quantitative bounds and the filtration calculations require additional arguments. Section~\ref{sec:third} explains separately the relation of its differential to the periodic slice pattern of \cite{OR}.

The bounded integer torsion result of Ananyevskiy--Elmanto--R\"ondigs--Yakerson \cite[Theorem A.2]{AERY} is uniform in the ground field at specified positive stem and weight. Our torsion estimate is for the kernel of $\pi_{h+w,w}\mathbf1\to\pi_{h+w,w}\mathbf1[\eta^{-1}]$, with a power of $\eta$ depending only on the stem $h$, independent of the weight $w\in\mathbb Z$. The two estimates concern different operators and quantifiers. In particular, we use the latter estimate to control boundaries on finite Adams pages. The low-dimensional MANSS calculations of Ormsby--\O stv\ae r \cite{OO} give important earlier results in the first stem. Our low-stem calculations concern the actual integral filtration, including ordered fields and the third stem; a computation of the underlying group alone need not determine that filtration.

Other comparisons also concern effectivity and separation. Emming \cite{Emm} studies effective, connective and very effective covers in the $2$-complete cellular category over $\mathbb C$. Here we use Chow truncations and compare on arbitrary inputs. Chen \cite[Theorem 1.5]{Chen} treats the effective covers of $\MGL$ and exhibits a failure of separation over an infinite-dimensional base. In Theorem~\ref{thm:nonsep} the base is a field and the nonseparation occurs in the Adams--Novikov and Chow filtrations of a countable sum.

For the arithmetic comparison, the slice formula for cobordism and the purity transformation are existing inputs. In particular Bachmann and Hopkins \cite[Theorems 7.2 and 7.3]{BHChar} give the integral Hopkins--Morel and slice formulas over arbitrary schemes. In Subsection~\ref{sec:residues} the earlier mixed-characteristic formula of \cite{Mixed} suffices, since the residue characteristic is inverted. The issue here is to identify the resulting maps on the cobar filtration and then realize local boundaries in a fixed, low Adams filtration.

For context, Kylling and Wilson \cite{KW} treat the motivic Adams resolution by mod-$\ell$ motivic cohomology and exhibit failure of strong convergence over number fields. Theorem~\ref{thm:introvirtual} concerns the integral $\MGL$ resolution with $e$ inverted. The torsion systems controlling this resolution involve powers of $\eta$. At real orderings, powers of $2$ reappear through the relation $\eta\rho=2$ after localization.

\subsection{Organization of the paper}
Section~\ref{sec:prelim} recalls the categorical and cobordism conventions, including the cellular Chow heart and the family of Thom probes. Section~\ref{sec:common} establishes the common lemmas on totalizations and vanishing lines. Sections~\ref{sec:proofA}--\ref{sec:proofD} prove Theorems~\ref{thm:main}--\ref{thm:introvirtual}, including the counterexamples to idempotence and strong convergence. Section~\ref{sec:proofE} treats the first two stems and then proves the uniform torsion and page bounds without a virtual dimension hypothesis. Section~\ref{sec:third} proves Theorem~\ref{thm:intro-real} by computing the finite-page coefficients over real closed fields. Section~\ref{sec:proofG} develops the residue and specialization comparison and computes the rational fourth differential. Section~\ref{sec:proofH} constructs the low-filtration rational lifts and proves Theorem~\ref{thm:Qsharp}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Categorical conventions}

Let $\C$ be a presentably symmetric monoidal stable $\infty$-category whose tensor product preserves colimits separately, with a $t$-structure (in homological grading), and let $A$ be a unital associative algebra in $\C$. For $Y\in\C$, set
\[
 B_A^q(Y)=A^{\otimes(q+1)}\otimes Y,\qquad
 L_A^{\mathrm{nil}}Y=\Tot B_A^\bullet(Y).
\]
The cosimplicial structure uses the unit and multiplication of $A$. The natural augmentation is denoted $\alpha_Y:Y\to L_A^{\mathrm{nil}}Y$. We reserve $L_A$ for Bousfield localization.

For motivic spectra we take $\C=\SH(k)[1/e]$ with the Chow $t$-structure and $A=\MGL[1/e]$. We suppress $[1/e]$ from the notation for objects. Put $K=\mathbf1/\eta$. For any spectrum $Z$, the notation $Z/\eta^i$ denotes the cofiber of $\eta^i:\Sigma^{i,i}Z\to Z$. Throughout, $\map$ denotes a mapping spectrum. The categorical statements below use homological grading.

\subsection{The resolving algebra and detection}\label{sec:resolving}

By \cite[Proposition 3.6(1)]{BKWX}, $\MGL\wedge-$ is Chow $t$-exact. Proposition 2.14 and Remark 2.19 of \cite{BKWX} imply the separatedness condition
\[
 \bigcap_n\SH(k)_{c\le n}[1/e]=0.
\]
Moreover, by \cite[Corollary 3.17]{BKWX},
\begin{equation}\label{eq:acyclic}
 \MGL\wedge Y=0\quad\Longleftrightarrow\quad Y\in\bigcap_{n\in\mathbb Z}\SH(k)_{c\ge n}[1/e].
\end{equation}
If $Y$ is Chow-bounded above, the right side implies $Y=0$ by orthogonality of the $t$-structure.

\subsection{The homotopy probes}\label{sec:probes}
Let $T=\Th(\xi)$ range over Thom spectra for virtual bundles $\xi$ on smooth proper varieties $V$ over $k$. Such objects and their ordinary suspensions generate $\SH(k)[1/e]$ as a stable presentable category by \cite[Remark 2.19]{BKWX}. Hence the family
\[
 P_T(Y)=\map(T,Y)
\]
is jointly conservative, exact, and limit-preserving. By the duality and purity properties of \cite[Lemma 2.5 and Corollary 2.12]{BKWX}, $DT\simeq\Th(-T_V-\xi)$, and $DT\wedge-$ preserves both halves of the Chow $t$-structure.

For any $q\ge0$, any integer $j$, and any $Y$, strong duality gives
\begin{equation}\label{eq:probe}
 \pi_j P_T(B_{\MGL}^q(Y))
 \cong \pi_{j,0}(\MGL\wedge (\MGL^{\wedge q}\wedge DT\wedge Y)).
\end{equation}
The functor $\MGL^{\wedge q}\wedge DT\wedge-$ is Chow $t$-exact. By \cite[Proposition 3.6(2)]{BKWX}, if $Y$ is Chow $n$-connective then the right side of \eqref{eq:probe} is zero for $j<n$. If $Y$ is Chow $n$-coconnective then it is zero for $j>n$. This proves the required $t$-exactness on ordinary spectra.

In particular, for the Tate Thom spectrum $T=S^{2w,w}$ one obtains the formula
\[
 \pi_j\map(S^{2w,w},\MGL^{\wedge(q+1)}\wedge Y)
 \cong \MGL_{2w+j,w}(\MGL^{\wedge q}\wedge Y).
\]
Since $(2w+j)-2w=j$, its ordinary Postnikov degree is precisely the Chow degree at fixed motivic weight. The Tate probes alone need not detect arbitrary noncellular objects, which is why the full family of smooth proper Thom probes is used for the category-level completion statement.

\subsection{Cobordism comodules and the cellular Chow heart}\label{sec:comodules}
Write

\[
 (L,\Gamma)=(\MU_{2*},\MU_{2*}\MU)[1/e].
\]
The internal grading is the topological grading, so a coordinate coefficient $b_i$ has degree $2i$. We use the description of this flat Hopf algebroid by one-dimensional commutative formal group laws and strict isomorphisms, with $\Gamma=L[b_1,b_2,\ldots]$ in the source coordinate. See \cite[\S6]{Hoy} and \cite[\S3.4]{BKWX}. We regard comodules as representations of this groupoid. The two structure maps are called source and target.

Let $\mathcal D=\SH(k)^{\mathrm{cell}}[1/e]$ with its intrinsic Chow $t$-structure. By \cite[Corollaries 4.25 and 4.29]{BKWX}, every even graded comodule $M$ determines an object $E(M)$ of its heart, with $\MGL_{2*,*}E(M)=M$. Here the equivalence takes an object to its diagonal cobordism comodule, using the forgetful functor in the comonadic description. It is an exact symmetric monoidal equivalence of hearts. In particular short exact sequences give triangles in $\mathcal D$. The natural formula
\begin{equation}\label{eq:cellex}
 \pi_{2w-s,w}E(M)\cong\Ext^{s,2w}_{\Gamma}(L,M)
\end{equation}
follows from \cite[Theorem 3.14 and Example 3.5]{BKWX}. We set negative Ext groups to zero. The smaller connective part generated by the Tate spheres in that theorem is the intrinsic cellular connective part, and orthogonality on cellular objects gives the same coconnective part. We will use the naturality of \eqref{eq:cellex} in maps of the heart.

For the initial page, \cite[Theorem 3.14]{BKWX} gives the equivalent formula
\[
 C_1^{n,u,w}(X)\cong
 \Ext^{n+2w-u,2w}_{\MU_{2*}\MU}
 \bigl(\MU_{2*},\MGL_{2*+n,*}X\bigr),
\]
where coefficients are localized away from $e$. In particular the unshifted Chow layer formula contains the suspension by $n$. An element in the indicated Ext degree $s$ has motivic stem $2w+n-s$.

The corresponding normalized cobar description of the Adams page is
\begin{equation}\label{eq:prelim-ext}
 E_2^{s,t,w}(X)=\Ext_\Gamma^{s,2w}(L,M_{t-2w}(X)),
 \qquad M_n(X)=\MGL_{2*+n,*}X .
\end{equation}
This follows from the flat cobordism cooperation formula for each cobar term, without using the tower comparison.

\section{Common technical lemmas}\label{sec:common}
We first record two facts about bounded-above totalizations. The remaining estimates concern the Hopf cofiber and the normalized cobar complex.

\subsection{Bounded-above totalizations}

\begin{lemma}[Coconnective totalizations]\label{lem:tot}
Suppose $\bigcap_b\C_{\le b}=0$. If $T:\C\to\C$ is exact and $t$-exact, and $D^\bullet$ is a cosimplicial object with $D^q\in \C_{\le b}$ for every $q$, then the comparison
\[
 T\Tot D^\bullet\longrightarrow\Tot(TD^\bullet)
\]
is an equivalence.
\end{lemma}
\begin{proof}
Write $\Tot_N$ for partial totalization up through cosimplicial degree $N$. The standard totalization tower has successive fibers $\Omega^q N^qD^\bullet$, where $N^qD^\bullet$ is the normalized object, given by a finite-limit construction on the cosimplicial terms. Since $\C_{\le b}$ is closed under limits, $N^qD^\bullet$ lies in $\C_{\le b}$. Thus the successive fibers lie in $\C_{\le b-q}$.

For $M>N$ the fiber of $\Tot_M D^\bullet\to\Tot_N D^\bullet$ is a finite extension of successive fibers, hence lies in $\C_{\le b-N-1}$. Taking the inverse limit over $M$ gives
\[
 \fib(\Tot D^\bullet\to\Tot_N D^\bullet)\in\C_{\le b-N-1}.
\]
For each finite stage there is a comparison $T\Tot_N D^\bullet\to\Tot_N(TD^\bullet)$. It is an equivalence by induction on $N$. The initial stage is evaluation in degree zero, and exactness preserves the finite matching objects and the iterated loops in each successive fiber. Applying the preceding fiber bound to both $D^\bullet$ and $TD^\bullet$ and using $t$-exactness, we find that the fiber of the comparison map lies in $\C_{\le b-N-1}$ for every $N$. By the separatedness assumption it vanishes. This is the bounded-above totalization argument used in \cite[proof of Proposition 4.3]{BKWX}.
\end{proof}

\begin{lemma}[Coconnective nilpotent completeness]\label{lem:complete}
Assume the separatedness hypothesis of Lemma~\ref{lem:tot}. Suppose $A\otimes-$ is $t$-exact and that, for every bounded-above $Y$, $A\otimes Y\simeq0$ implies $Y\simeq0$. Then every bounded-above $Y$ is $A$-nilpotent complete.
\end{lemma}
\begin{proof}
If $Y\in\C_{\le b}$, then the cobar terms and their totalization are all in $\C_{\le b}$. Lemma~\ref{lem:tot} gives
\[
 A\otimes L_A^{\mathrm{nil}}Y\simeq \Tot(A\otimes B_A^\bullet(Y)).
\]
The augmented cosimplicial object on the right is split after tensoring with $A$ (use the outer factor and the multiplication of $A$ to obtain the extra codegeneracy). Consequently $A\otimes\alpha_Y$ is an equivalence. The fiber of $\alpha_Y$ is bounded above and killed by tensoring with $A$. It is zero by hypothesis.
\end{proof}

\subsection{A vanishing line from the Hopf cofiber}\label{sec:line}

In the following computation $M$ is an arbitrary even graded comodule over $(L,\Gamma)$. No finite generation or flatness of $M$ over $L$ will be required. Write $M\langle b\rangle_{2i}=M_{2(i-b)}$ for an internal shift. All lower bounds on internal degrees in this subsection use half of the topological grading.

\subsubsection{The two-cell comodule}
Let $Q\subset\Gamma$ be the subcomodule spanned over the target copy of $L$ by $1$ and $b_1$. Here $\Gamma$ is the extended comodule on $L$, and $b_i$ are the coefficients of a strict arrow, as in Subsection~\ref{sec:comodules}. They are polynomial coordinates over the target as well, since the source law is recovered by the inverse change of coordinates. Composition adds the quadratic coefficients. Consequently
\begin{equation}\label{eq:hopfext}
 0\longrightarrow L\longrightarrow Q\longrightarrow L\langle1\rangle
       \longrightarrow0
\end{equation}
has extension class killed by $2$. Indeed the difference of the two values of the coefficient of $xy$ in the universal law is $\pm 2b_1$, by comparing the quadratic terms of the strict isomorphism. This equality is integral.

We have $Q\cong A_{2*,*}K$, where $A=\MGL$ and $K=\mathbf1/\eta$. To verify the normalization, the complement of the zero section in the tautological line over $\mathbb P^1$ is $\mathbb A^2-0$. Its projection to $\mathbb P^1$ is the Hopf map before stable desuspension. Splitting off the disjoint basepoints using compatible rational points identifies the rank-desuspended Thom spectrum with $K$. Its map into the universal Thom spectrum is the restriction of the rank-one stage. Under the Thom isomorphism the homology basis dual to $1,c_1$ maps to $1,b_1$ in the polynomial description of \cite[\S6, especially the discussion before (6.2)]{Hoy}. Using the inverse strict arrow changes the sign of $b_1$ and leaves the span unchanged. This computes the comodule, including the bottom cell. The $A$-module splitting $A\wedge K\simeq A\oplus\Sigma^{2,1}A$ and the external product give for every $n$
\begin{equation}\label{eq:hopfkun}
 M_n(X/\eta)\cong Q\otimes_L M_n(X),\qquad M_n(X)=A_{2*+n,*}X .
\end{equation}
The displayed isomorphism is the external product of comodules, and no splitting of \eqref{eq:hopfext} as comodules is being used.

\begin{lemma}[Filtration of the extended comodule]\label{lem:blocks}
The quotient $\Gamma/Q$ has an exhaustive filtration by subcomodules with successive quotients $Q\langle h\rangle$, $h\ge2$. The filtration is split on the underlying graded $L$-modules.
\end{lemma}
\begin{proof}
Write a monomial as $b_1^a m$ with $m=\prod_{i\ge2}b_i^{e_i}$, and give $m$ the weight $\lambda(m)=\sum_{i\ge2}i e_i$. First filter by increasing $\lambda$. In the arrow variable $f$, composition with $g$ changes $b_i(f)$, $i\ge2$, by terms of strictly smaller weight in $f$. In fact the contribution of the degree-$(l+1)$ term of $g$ in $g(f(x))$ has total coefficient index $i-l$ in $f$, for $l\ge1$. The coefficient $b_1(f)$ is translated by $b_1(g)$. These formulas hold with $L$ acting through the target, as the comodule action transports scalars along $g$.

In the graded piece of weight $\lambda$ we thus have a separate polynomial module in $b_1$ for each monomial $m$ of that weight. Filter it by the initial segments of exponents ending in $2a+1$, for $a\ge0$. The pair of generators at the new step is
\[
 b_1^{2a}m,\quad b_1^{2a+1}m.
\]
Modulo earlier steps, translation fixes the first generator and adds $(2a+1)b_1(g)$ times the first to the second. Changing the second generator by a signed multiple $a$ of the universal $xy$ coefficient times the first changes this factor to $b_1(g)$, by the identity preceding \eqref{eq:hopfext}. Thus the pair gives $Q\langle\lambda+2a\rangle$ over the original coefficient ring. The first pair for $m=1$ is $Q$ itself. Every other pair has $\lambda+2a\ge2$. Taking the union over the exponents at each weight and then over the weights gives the asserted filtration. To make the order of the steps explicit, within each weight choose an ordering of its finitely many monomials $m$. Take inverse images of the successive submodules in that graded piece, exhausting the $b_1$-powers for one $m$ before starting the next. At a limit ordinal we take the union. At every cut the submodule is spanned over $L$ by a subset of the monomial basis. This explains the splittings, including at the cuts of infinite rank.
\end{proof}

\begin{proposition}[A uniform comodule estimate]\label{prop:extline}
Assume $M_{2i}=0$ for $i<a$. Then
\begin{equation}\label{eq:extline}
 \Ext_\Gamma^{s,2w}(L,Q\otimes_L M)=0
 \qquad\text{if}\qquad w<a+2s .
\end{equation}
In the same range $2$ annihilates $\Ext_\Gamma^{s,2w}(L,M)$.
\end{proposition}
\begin{proof}
For $s=0$ the lower internal degree bound suffices. Tensor the sequence $Q\to\Gamma\to\Gamma/Q$ with $M$ over $L$. It stays exact by the graded module splittings. With the diagonal action $\Gamma\otimes_L M$ is extended, by transport along the universal arrow. The inverse arrow gives the inverse transport, and the cobar complex of an extended comodule has an extra codegeneracy. It is therefore acyclic in positive cohomological degrees. For $s\ge1$ we get a surjection
\[
 \Ext^{s-1,2w}_\Gamma(L,(\Gamma/Q)\otimes_L M)
 \longrightarrow \Ext^{s,2w}_\Gamma(L,Q\otimes_L M).
\]
Each filtered piece on the left contributes a group with $w$ replaced by $w-h$, which is less than $a+2(s-1)$ if $w<a+2s$. The induction hypothesis and the long exact sequences give vanishing. At a limit step the extended cobar complex commutes degreewise with the filtered colimit. Normalization is a finite direct summand operation in each degree and filtered colimits of modules are exact. Thus its cohomology commutes with that colimit. The splittings in Lemma~\ref{lem:blocks} ensure exactness after tensoring even for nonflat $M$. This proves \eqref{eq:extline}. In that range \eqref{eq:hopfext} tensored with $M$ makes the connecting homomorphism onto $\Ext^{s,2w}_\Gamma(L,M)$ surjective for $s>0$. Indeed the map $2$ on $L\langle1\rangle$ lifts to a comodule map into $Q$ by sending the generator to $2b_1$ corrected by the signed $xy$ coefficient. Tensoring that lift with $M$ shows that the connecting homomorphism kills doubles. The case $s=0$ is immediate. The induction uses the strict inequality in \eqref{eq:extline} throughout.
\end{proof}

\begin{theorem}[Two degree bounds]\label{thm:line}
Assume that $A_{a,b}X=0$ for $a-b<d$. Set $u=t-s$. Then
\begin{align}
 E_2^{s,u+s,w}(X/\eta)&=0 &&(s>u-w-d),\label{eq:Kline}\\
 2E_2^{s,u+s,w}(X)&=0 &&(s>u-w-d).\label{eq:2line}
\end{align}
If, in addition, $(A/2)_{a,b}X=0$ for $a<B$ independently of $b$, then
\begin{equation}\label{eq:twobounds}
 E_2^{s,u+s,w}(X)=0\qquad
 \bigl(s>\max\{u-w-d,\ u-B\}\bigr).
\end{equation}
Here $A/2$ denotes the cofiber of multiplication by $2$ on $A$.
\end{theorem}
\begin{proof}
For $n=u+s-2w$, $M_n(X)_{2i}=0$ whenever $i<d-n$. Apply Proposition~\ref{prop:extline} using \eqref{eq:hopfkun}. The inequality $w<d-n+2s$ is precisely $s>u-w-d$.

For the other bound, compute $\Ext_\Gamma^{s,2w}(L,M_n(X))$ by the normalized cobar complex. In degree $s$ each summand is a copy of $M_n(X)_{2i}$ for $i\le w-s$. Indeed the reduced cooperations are free as a right $L$-module on positive-index monomials, and each of the $s$ factors costs at least one unit of half-degree. Thus $2i+n\le u-s$. If $s>u-B$, multiplication by $2$ is surjective on this cochain group by the cofiber sequence for $A/2$. In degree $s+1$ it is injective, since both $2i+n$ and $2i+n+1$ are then below $B$. Hence any cocycle in degree $s$ is twice a cocycle. In the region of \eqref{eq:2line} its class must be zero.
\end{proof}

\section{Proof of Theorem A: comparison of towers}\label{sec:proofA}

\subsection{The abstract comparison}

\begin{theorem}[Abstract comparison]\label{thm:abstract}
Suppose the following conditions hold.
\begin{enumerate}
\item $\bigcap_b\C_{\le b}=0$.
\item $A\otimes-$ is $t$-exact and detects zero objects among bounded-above objects.
\item There is a jointly conservative family of exact limit-preserving functors $P_\lambda:\C\to\Sp$ such that $P_\lambda(A\otimes-)$ is $t$-exact for the given $t$-structure on $\C$ and the ordinary Postnikov $t$-structure on $\Sp$.
\end{enumerate}
For $Z^\bullet_\lambda=P_\lambda B_A^\bullet(Y)$ there are natural equivalences
\begin{align}
 P_\lambda(\tau_{\le n}Y)&\simeq\Tot(\tau_{\le n}Z_\lambda^\bullet),\label{eq:abstract-upper}\\
 P_\lambda(L_A^{\mathrm{nil}}\tau_{\ge n}Y)&\simeq\Tot(\tau_{\ge n}Z_\lambda^\bullet),\label{eq:abstract-lower}\\
 L_A^{\mathrm{nil}}Y&\simeq\holim_n\tau_{\le n}Y.\label{eq:abstract-complete}
\end{align}
The equivalence \eqref{eq:abstract-complete} is compatible with the canonical maps from $Y$. The augmentation from $P_\lambda(\tau_{\ge n}Y)$ to the tower in \eqref{eq:abstract-lower} induces an equivalence on each associated graded object. Consequently the spectral sequence of $P_\lambda(\tau_{\ge n}Y)$ is canonically the d\'ecalage of the totalization spectral sequence of $Z_\lambda^\bullet$.
\end{theorem}

\begin{proof}
For every $q\ge0$, the functor $P_\lambda(A^{\otimes(q+1)}\otimes-)$ is $t$-exact, since it factors through $q$ copies of the $t$-exact functor $A\otimes-$. Hence it commutes with both truncations. The uniqueness of truncation factorizations makes these equivalences natural in the cosimplicial index. This proves
\begin{equation}\label{eq:level}
 P_\lambda B_A^\bullet(\tau_{\le n}Y)\simeq\tau_{\le n}Z_\lambda^\bullet,
 \qquad
 P_\lambda B_A^\bullet(\tau_{\ge n}Y)\simeq\tau_{\ge n}Z_\lambda^\bullet.
\end{equation}
Since $\tau_{\le n}Y$ is bounded above, Lemma~\ref{lem:complete} identifies it with its $A$-nilpotent completion. Taking totalizations in \eqref{eq:level}, and using the preservation of limits by $P_\lambda$, proves \eqref{eq:abstract-upper} and \eqref{eq:abstract-lower}.

For every $q$, the map
\[
 B_A^q(Y)\longrightarrow\holim_n B_A^q(\tau_{\le n}Y)
\]
is an equivalence. Indeed, after applying each $P_\lambda$ it is the ordinary Postnikov completion of $Z_\lambda^q$, which is an equivalence in spectra. Joint conservativity proves the assertion. Interchanging the two limits now gives the natural zigzag
\begin{align*}
 L_A^{\mathrm{nil}}Y&\simeq\Tot\left(\holim_n B_A^\bullet(\tau_{\le n}Y)\right)\\
 &\simeq\holim_n\Tot B_A^\bullet(\tau_{\le n}Y)\\
 &\simeq\holim_n\tau_{\le n}Y.
\end{align*}
All maps are compatible with the augmentations, giving \eqref{eq:abstract-complete}.

For the associated graded comparison, both $P_\lambda$ and $L_A^{\mathrm{nil}}$ are exact (totalizations are limits in a stable category). Therefore the associated graded of the augmentation of decreasing towers is
\[
 P_\lambda(\tau_{=n}Y)\longrightarrow P_\lambda(L_A^{\mathrm{nil}}\tau_{=n}Y),
\]
an equivalence by Lemma~\ref{lem:complete}. It follows by naturality of exact-couple spectral sequences that the augmentation induces an isomorphism on every page from $E_1$. The target filtration is, by \eqref{eq:abstract-lower}, the levelwise Postnikov d\'ecalage $n\mapsto\Tot(\tau_{\ge n}Z_\lambda^\bullet)$. Levine's comparison theorem completes the proof.
\end{proof}

\begin{remark}[Filtration on the completion]\label{rem:filtration}
Exactness of totalization and Lemma~\ref{lem:complete} give a fiber formula before applying any probe,
\begin{equation}\label{eq:complete-filtration}
 L_A^{\mathrm{nil}}\tau_{\ge n}Y\simeq
 \fib\bigl(L_A^{\mathrm{nil}}Y\longrightarrow\tau_{\le n-1}Y\bigr).
\end{equation}
This filtration lives on the inverse limit of truncations. Identifying its terms with the connective truncations of that limit would require additional hypotheses. Theorem~\ref{thm:bad} exhibits a failure of localization.
\end{remark}

\subsection{Application and reindexing}
Take $A=\MGL$ in $\SH(k)[1/e]$. Subsections~\ref{sec:resolving} and~\ref{sec:probes} verify the detecting and $t$-exactness hypotheses for the jointly conservative family of Thom probes. Theorem~\ref{thm:abstract} then applies to every motivic spectrum and gives \eqref{eq:completion}--\eqref{eq:lower}.

For a cosimplicial spectrum $Z^\bullet$ the totalization spectral sequence has $E_2^{s,j}=H^s(\pi_jZ^\bullet)$, contributing to stem $j-s$. The d\'ecalage filtration has $n$-th associated graded $\Tot(\tau_{=n}Z^\bullet)$ and hence initial term in stem $j'=n-s$. By Levine's d\'ecalage theorem \cite[Proposition 6.3]{Lev} (see also \cite[Theorem 2.80]{vN}),
\[
 E_r^{\mathrm{Dec},n,j'}\cong E_{r+1}^{\mathrm{Tot},n-j',n}.
\]
For $Z_w^\bullet(X)$ we have $j'=u-2w$, $s=n-j'=n+2w-u$ and the Adams--Novikov internal grading is $t=n+2w$. This gives exactly \eqref{eq:page}. As a check, the Chow differential changes $n$ by $r$ and $u$ by $-1$, so that
\[
 (s,t,w)\longmapsto(s+r+1,t+r,w),
\]
which is the $(r+1)$-st Adams--Novikov differential. This proves Theorem~\ref{thm:main}.

\section{Proof of Theorem B: localization and counterexamples}\label{sec:proofB}

\subsection{Comparison with localization and Hopf completion}\label{sec:comp}

Put $A=\MGL$, $K=\mathbf1/\eta$ and
\[
 D(X)=\holim_{n\to+\infty}X_{c\ge n},
 \qquad X^\wedge_\eta=\holim_{r\ge1}X/\eta^r.
\]
There is a natural fiber sequence
\begin{equation}\label{eq:tail}
 D(X)\longrightarrow X\xrightarrow{\alpha_X} C(X).
\end{equation}
In particular $D$ is exact since $C$ is an exact functor by Theorem~\ref{thm:main}. The input towers for $D$ and $C$ consist of truncation functors, which individually need not be exact.

\begin{proposition}[Comparison maps and kernels]\label{prop:kernel}
Both $L_AX$ and $C(X)$ are $\eta$-complete. The comparison maps in \eqref{eq:chain} are natural, and
\[
 \ker((-)^\wedge_\eta)=\{X\mid \eta_X\text{ is invertible}\}
 \ \subseteq\ \ker L_A=\ker C=\ker(A\wedge-).
\]
We have the following three equivalent conditions.
\begin{enumerate}
\item both comparison maps in \eqref{eq:chain} are equivalences,
\item $D(X)$ is $\eta$-periodic,
\item $D(X/\eta)=0$.
\end{enumerate}
The second arrow of \eqref{eq:chain} alone is an equivalence if and only if $A\wedge D(X)=0$.
\end{proposition}

\begin{proof}
By \cite[Proposition 3.2.13]{Man}, $\eta$-completion is localization at the dualizable spectrum $K$. Its acyclics are precisely the $\eta$-periodic spectra. Since $\eta$ acts trivially on $A$ by the orientation (see \cite[Theorem 3.8]{Hoy}), these are $A$-acyclic. Hence any $A$-local object is $\eta$-complete. Every $A$-module is $A$-local by the free--forgetful adjunction, and local objects are closed under limits. In particular $C(X)$ is local, by its cobar description. The universal properties give \eqref{eq:chain}.

If $A\wedge X=0$, the cobar diagram is zero. Conversely, the unit $X\to A\wedge X$ factors through $C(X)$ by evaluation in degree zero. After smashing with $A$ this unit has a left inverse given by multiplication. Thus $C(X)=0$ implies $A\wedge X=0$. Equation~\eqref{eq:acyclic} identifies the kernel with the Chow-infinitely connective spectra.

The composite of \eqref{eq:chain} is an equivalence precisely when $\alpha_X$ is a $K$-equivalence, since its target is $K$-local. If the composite is invertible, then $X^\wedge_\eta$ is already $A$-local and its unit from $X$ is an $A$-equivalence. Both arrows are therefore invertible. By \eqref{eq:tail} the criterion is $K\wedge D(X)=0$. For every dualizable $V$, smashing with $V$ preserves totalizations, so that
\begin{equation}\label{eq:dual}
 C(V\wedge X)\simeq V\wedge C(X),\qquad D(V\wedge X)\simeq V\wedge D(X)
\end{equation}
compatibly with the coaugmentations. Apply this to $V=K$. The analogous argument with the $A$-local target $C(X)$ gives the last assertion directly from \eqref{eq:tail}.
\end{proof}

\begin{proposition}[A criterion for the second application]\label{prop:idemp}
For any $X$, if one of the following maps is an equivalence, then so are the other two.
\[
 L_AX\longrightarrow C(X),\qquad
 C(\alpha_X):C(X)\longrightarrow C^2(X),\qquad
 \alpha_{C(X)}:C(X)\longrightarrow C^2(X).
\]
\end{proposition}
\begin{proof}
The first two conditions are equivalent because $C$ is exact and has the same kernel as $A\wedge-$. For the last two, the projections $C(X)\to X_{c\le n}$ factor canonically through $(C(X))_{c\le n}$. For coherence, if $i\ge j$ then the same factorization property holds for maps to $X_{c\le j}$ through $(C(X))_{c\le i}$. The end formula for natural transformations thus gives the universal property for the whole tower. We obtain
\[
 r_X:C^2(X)\longrightarrow C(X).
\]
The composites $r_X\alpha_{C(X)}$ and $r_X C(\alpha_X)$ are both the identity. For the second composite, at the $n$th level the map from $X_{c\le n}$ back to itself factors the truncation map $X\to X_{c\le n}$, hence is the identity by the same universal property. Either section being invertible forces the common retraction and the other section to be invertible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:range}]
For a homotopy-bounded-below spectrum $Y$, Mantovani's results \cite[Theorem 4.3.7, \S5.1 and Theorem 7.3.5]{Man} give
\begin{equation}\label{eq:mantovani}
 Y^\wedge_\eta\simeq L_A Y\simeq Y^\wedge_A
\end{equation}
under $Y$. Here the input on $\pi_0^h A$ is \cite[Theorem 3.8]{Hoy}. The Adams tower description of the last term agrees with our totalization by \cite[Proposition 2.14]{MNN}. One may apply the result before inverting $e$ to the underlying $e$-inverted spectrum. Its cobar and Hopf towers have $e$-inverted terms and limits. Equivalences detected by $A$ on this full subcategory are unchanged, so the resulting universal map also gives localization in that subcategory.

Now put $Y=X/\eta$. It is $K$-local, since $K$ is dualizable with dual a shift of $K$. If $Y$ is homotopy-bounded below, \eqref{eq:mantovani} shows $Y\simeq C(Y)$, and Proposition~\ref{prop:kernel} applies. More generally the class on which the composite of \eqref{eq:chain} is invertible is closed under cofiber sequences, by exactness. It contains all Chow-bounded-above objects by Lemma~\ref{lem:complete} and Proposition~\ref{prop:kernel}. Applying this observation to
\[
 Y_{c\ge m}\longrightarrow Y\longrightarrow Y_{c\le m-1}
\]
proves the asserted variant. The kernel statement follows from Proposition~\ref{prop:kernel}.
\end{proof}

\begin{corollary}[The part of the kernel seen by Hopf completion]\label{cor:quotient}
Let $\mathcal K=\ker C$, let $\mathcal P$ be the subcategory of $\eta$-periodic spectra, and let $\mathcal K_{\eta}^{\wedge}$ be the full subcategory of $\mathcal K$ on $\eta$-complete objects. Hopf completion induces an equivalence of stable categories
\[
 \mathcal K/\mathcal P\simeq \mathcal K_{\eta}^{\wedge}.
\]
\end{corollary}
\begin{proof}
The fiber of $X\to X^\wedge_\eta$ belongs to $\mathcal P\subseteq\mathcal K$. Thus Hopf completion preserves $\mathcal K$ and restricts to an exact reflective localization there, with kernel $\mathcal P$. The assertion is its Verdier quotient description.
\end{proof}

\begin{remark}[A homotopy-sheaf test]
The condition that $X/\eta$ be homotopy-bounded below is equivalent to the existence of $b$ such that
\[
 \eta:\underline{\pi}_{i+w-1,w-1}X\longrightarrow
          \underline{\pi}_{i+w,w}X
 \quad\text{is an isomorphism for all }w\text{ and all }i<b.
\]
Indeed $\Sigma^{1,1}$ preserves the homotopy degree, and the long exact sequence gives the implication in either direction, at the cost of shifting the bound by at most one. For example $X=Y\oplus U$ satisfies the condition whenever $Y$ is homotopy-bounded below and $U$ is any $\eta$-periodic spectrum.
\end{remark}

\subsection{Counterexamples at a fixed prime}\label{sec:counterstatement}
The next result establishes the strictness of the comparisons in Theorem~\ref{thm:range} outside the range proved there.

\begin{theorem}[Two obstructions at a fixed prime]\label{thm:bad}
Fix a prime $p$ invertible in $k$. There exist $p$-local cellular spectra $T$ and $W$ in $\SH(k)[1/e]$, both Chow-bounded below, on which the actions of $p$ and $\eta$ are null. In particular they are $\eta$-complete. They have the following properties.
\begin{enumerate}
\item $\pi_{0,0}T\ne0$ and $\MGL\wedge T=0$. In particular $T^\wedge_\eta\simeq T$ whereas $L_{\MGL}T=C(T)=0$.
\item $\pi_{0,0}(\MGL\wedge W)=0$. For a sequence of powers $q_j>2$ of $p$ there is an injection
\[
  \frac{\prod_{j\ge1}\mathbb F_{q_j}}{\bigoplus_{j\ge1}\mathbb F_{q_j}}
  \ \lhook\joinrel\longrightarrow\ \pi_{0,0}(\MGL\wedge C(W)).
\]
Thus $L_{\MGL}W\to C(W)$ and $\alpha_{C(W)}:C(W)\to C(C(W))$ both fail to be equivalences. In fact every map $C^r(W)\to C^{r+1}(W)$ induced by the coaugmentation at $C^r(W)$, for $r\ge1$, is a split inclusion with nonzero cofiber.
\end{enumerate}
\end{theorem}

\subsection{Cyclic automorphisms and Chow heart objects}\label{sec:cyclic}
We use the cellular Chow heart and the Hopf algebroid of Subsection~\ref{sec:comodules}.

\begin{lemma}[Automorphisms with prescribed initial coefficients]\label{lem:jet}
Fix $p\nmid e$. For any $q=p^m>2$, set $d=q-1$ and
\[
 R=\mathbb F_q[u,u^{-1}],\qquad |u|=2d.
\]
There is a graded formal group law $F$ over $R$ with a strict automorphism $\sigma$ of order $p$ satisfying
\[
 \sigma(x)=x+u x^q+O(x^{q+1}).
\]
For a given finite list of graded comodules $Q$ finite free over $L$, one can choose $q$ such that $\sigma$ acts trivially on every $Q_F=R\otimes_{L,F}Q$ in the list.
\end{lemma}
\begin{proof}
Take the unramified extension of $\mathbb Q_p$ with residue field $\mathbb F_q$ and adjoin a primitive $p$th root of unity $\zeta_p$. The element $\varpi=\zeta_p-1$ is a uniformizer, by the Eisenstein polynomial for $\zeta_p-1$. This includes $p=2$, with $\varpi=-2$. Apply Lubin--Tate theory \cite[\S1]{LT} to the power series $\varpi x+x^q$. On the reduction $F_0$ of the resulting formal module, $[\varpi](x)=x^q$. Thus
\[
 [\zeta_p](x)=F_0(x,x^q)=x+x^q+O(x^{q+1}).
\]
Its $p$th iterate is the identity and the displayed coefficient makes it nontrivial. Each Teichm\"uller unit $\xi$ of order dividing $d$ acts by $x\mapsto \xi x$, by uniqueness of the endomorphism with this linear term commuting with $\varpi x+x^q$. Consequently every monomial of $F_0$ and $[\zeta_p]$ has total exponent $1$ modulo $d$. Multiply the coefficient of each monomial of total exponent $1+rd$ by $u^r$. This is a graded change of scale, as seen after adjoining $v$ with $v^d=u$ and using $v^{-1}F_0(vx,vy)$. It gives $F$ and $\sigma$ as asserted.

In a finite homogeneous basis the coaction matrices of the specified $Q$ have polynomial entries involving only finitely many $b_i$. Take $q-1$ larger than every such index. All those coefficients of $\sigma$ agree with the identity, so each evaluated matrix is the identity.
\end{proof}

We give the cohomology computation explicitly to retain control of the maps induced by finite stages of $\MGL$. For $F$ and $\sigma$ as above, put
\[
 G=\langle\sigma\rangle,\qquad
 B=R\otimes_{L,\mathrm{source}}\Gamma,\qquad M=B^G.
\]
Here $B$ is the ring of functions on the scheme of strict arrows starting at $F$, with $L$ acting through the target. Composition at the target makes it an extended comodule. Precomposition at the source gives a commuting action of $G$. Choose the generator on functions so that it translates the normalized $q$th coefficient by $1$.

\begin{lemma}[An explicit comodule resolution]\label{lem:res}
There is an exact sequence of graded comodules
\begin{equation}\label{eq:periodic}
 0\longrightarrow M\longrightarrow B
 \xrightarrow{\sigma-1}B\xrightarrow{\mathrm{Tr}} M\longrightarrow0,
 \qquad \mathrm{Tr}=\sum_{g\in G}g .
\end{equation}
If $Q$ is finite free over $L$ and the action on $Q_F$ is trivial, then for every $s\ge0$ and every internal degree $t$ we have natural isomorphisms
\begin{equation}\label{eq:shapiro}
 \Ext_\Gamma^{s,t}(L,Q\otimes_L M)\cong (Q_F)_t.
\end{equation}
In particular $\Ext_\Gamma^{s,t}(L,M)=R_t$. The identifications are natural for maps of the stated comodules $Q$, including maps out of $L$.
\end{lemma}

\begin{proof}
Write $b_i$ for the coefficient of $x^{i+1}$ in the universal arrow. The element $z=b_{q-1}/u\in B_0$ is sent to $z+1$ under the chosen generator. Thus
\[
 \mathrm{Tr}(-z^{p-1})=-\sum_{a\in\mathbb F_p}(z+a)^{p-1}=1.
\]
The identity follows by summing powers in the prime field. Put $a_0=-z^{p-1}$. Every graded semilinear $G$-module $N$ over $B$ is projective over $\mathbb F_p[G]$ degree by degree. Indeed, the action map from $\mathbb F_p[G]\otimes_{\mathbb F_p}N$, with $G$ acting on the first factor, has the equivariant section
\[
 n\longmapsto\sum_{g\in G}[g]\otimes a_0\,g^{-1}n .
\]
On a free group module the alternating maps $\sigma-1$ and $\mathrm{Tr}$ are exact, and this holds on direct summands as well. Applying this to $B$ gives \eqref{eq:periodic}. The maps commute with the comodule structure, and the forgetful functor detects exactness by flatness of $\Gamma$.

Splice copies of \eqref{eq:periodic} and tensor with $Q$. This gives a resolution of $Q\otimes_L M$ with terms $Q\otimes_L B$. On an arrow $a:F\to F'$ the inverse of the transport $Q(a)$ identifies its target fiber with $Q_F$. The resulting isomorphism
\[
 Q\otimes_L B\simeq B\otimes_R Q_F
\]
is an isomorphism of comodules, by the composition law. It is $G$-equivariant with trivial action on the $Q_F$ factor under the hypothesis. In particular the right side is the extended comodule on $Q_F$ viewed as a graded $L$-module via $F$.

Extended comodules on a graded $L$-module $V$ are acyclic for $\operatorname{Hom}_\Gamma(L,-)$ in every internal degree. Indeed extension is the exact right adjoint of the exact forgetful functor and carries injectives to injectives. Derived adjunction reduces the assertion to projectivity of graded shifts of $L$ over itself. Applied to our resolution, the resulting cochain groups are $(Q_F)_t$. Under this identification it is the action on the \emph{invariants for the groupoid} that enters the differential. Indeed a section attached to $v\in Q_F$ has value $Q(a)v$ at $a$, and evaluation at the identity arrow recovers $v$. Precomposing $a$ with a power of $\sigma$ therefore acts on these sections through $Q(\sigma)$ or its inverse. Thus the two differentials are zero and multiplication by $p$, both zero here. For a comodule map $f:Q\to Q'$ the map on these cochain complexes is $f_F$ in every degree, since $Q'(a)f_F=f_{F'}Q(a)$. This proves \eqref{eq:shapiro}, including naturality. The norm on $B$ itself is surjective onto $M$, even though its induced map on groupoid invariants is zero.
\end{proof}

\begin{lemma}[Finite Thom stages]\label{lem:stages}
There is a sequence of finite cellular spectra $D_j$ under $\mathbf1$, $j\ge1$, with colimit $A=\MGL$ under the unit. Each $D_j$ is a finite extension of Tate spheres $S^{2a,a}$. Put $Q_j=A_{2*,*}D_j$. Then $Q_j$ is finite free over $L$, and $L\to Q_j$ admits a graded $L$-linear retraction. For every $M$ the spectrum $D_j\wedge E(M)$ belongs to the cellular Chow heart and has diagonal cobordism comodule $Q_j\otimes_L M$.
\end{lemma}
\begin{proof}
Use the Grassmannian Thom presentation in the proof of \cite[Theorem A.1]{BKWX}. One may use the tautological $a$-plane on $\operatorname{Gr}(a,a+b)$, subtracting a trivial bundle of rank $a$. The two stabilizations increase $a$ by adding a fixed line, or increase $b$ by enlarging the ambient space. The diagonal is cofinal. The proof of \cite[Theorem A.3]{BKWX} filters by open complements in a finite Bruhat stratification. The successive cofibers are Thom spaces of the sum of the given bundle and the normal bundle on affine cells. Thus after rank desuspension the filtration is finite with Tate cells of nonnegative weight. In particular each term is dualizable with cellular dual. Compactness of $\mathbf1$ lifts the unit to a map to one stage together with a homotopy of its composite to the unit. Restrict to that tail, using the images of this one lift throughout. This gives a diagram under $\mathbf1$ with the required colimit.

Each such filtration splits after smashing with $A$, in $A$-modules. In fact, a connecting map from a Tate cell into the suspension of the previous stage lies in $A_{2a-1,a}$ of that stage, zero by Chow connectivity and \cite[Proposition 3.6]{BKWX}. This proves freeness and the K\"unneth formula. More explicitly the external product
\[
 Q_j\otimes_L M\longrightarrow A_{2*,*}(D_j\wedge E(M))
\]
is a comodule map by naturality of the cooperations. The source of the external product is the ordinary graded tensor product. Indeed, extension of scalars gives
\[
 (A\wedge D_j)\wedge_A(A\wedge E(M))\simeq A\wedge D_j\wedge E(M),
\]
and the splitting reduces the underlying isomorphism to a finite sum of Tate shifts. The unit map on the resulting comodules is the tensor product of $L\to Q_j$ with the identity of $M$. Smashing the cell filtration with $E(M)$ also shows heart membership, since Tate shifts preserve the heart and the heart is extension closed. Finally the composite $Q_j\to A_{2*,*}A=\Gamma\to L$, using the counit, is an $L$-linear retraction of the unit. No comodule splitting is required.
\end{proof}

\subsection{Two cellular counterexamples}\label{sec:examples}

We prove Theorem~\ref{thm:bad}. We keep the prime $p\nmid e$ fixed throughout, including in the product construction. The notation $\Sigma$ in this subsection denotes $\Sigma^{1,0}$.

\begin{lemma}[The two scalar actions]\label{lem:scalars}
With $q>2$ as in Lemma~\ref{lem:jet}, the spectrum $E(M)$ is a commutative algebra in cellular spectra. On any $E(M)$-module, $p$ and $\eta$ act by null maps. The two short exact sequences obtained from \eqref{eq:periodic} lift to cofiber sequences of $E(M)$-modules.
\end{lemma}
\begin{proof}
The comodule algebra $B$ has an action by comodule algebra automorphisms, so $M=B^G$ is a commutative algebra in comodules. In the cellular category the inclusion of the heart is lax symmetric monoidal. Indeed the functor $\tau_{\le0}$ on the connective part is a symmetric monoidal localization onto the heart. Tensoring a map having $1$-connective fiber with a connective object preserves that property. The inclusion is the right adjoint, as in the discussion after \cite[Remark 2.26]{BKWX}. Compose with the symmetric monoidal equivalence of hearts of \cite[Corollary 4.29]{BKWX}. This gives a functorial realization of algebras and their modules. In particular all maps in \eqref{eq:periodic} are $M$-linear, including the trace, because $M$ consists of fixed elements. The image $J$ is also an $M$-module. To see the cofiber assertion, use the zero composite of each short exact sequence to map the module cofiber to the last term. Forgetting the module structure creates cofibers and detects equivalences. The map is an equivalence on underlying objects by the heart exact sequence.

By \eqref{eq:cellex} and \eqref{eq:shapiro},
\[
 \pi_{0,0}E(M)\cong R_0=\mathbb F_q,\qquad
 \pi_{1,1}E(M)\cong R_2=0.
\]
The second equality uses $q-1>1$. Thus the unit kills $p$ and $\eta$. The action of either scalar on any module factors through its image under the unit, proving the claim. In particular such modules are $p$-local. A null $\eta$-action implies $\eta$-completeness, since the fiber of Hopf completion is the limit of a tower with null transition maps.
\end{proof}

\subsubsection{An acyclic spectrum with nonzero Hopf completion}
Take any $q=p^m>2$ and let $M,B$ be as in Lemma~\ref{lem:res}. Put $J=\operatorname{im}(\sigma-1)$ and realize the two short exact sequences of \eqref{eq:periodic} in the cellular heart. The connecting maps give
\[
 b:E(M)\longrightarrow\Sigma E(J)\longrightarrow\Sigma^2 E(M).
\]
We claim that the induced maps
\begin{equation}\label{eq:dimshift}
 \pi_{-s,0}E(M)\longrightarrow\pi_{-s-2,0}E(M)
\end{equation}
are isomorphisms for all $s\ge0$. Indeed $\pi_{-s,0}E(B)=0$ for $s>0$ by extended-comodule acyclicity and \eqref{eq:cellex}. For $s=0$ we also need the map $\pi_{0,0}E(B)\to\pi_{0,0}E(M)$ induced by $\mathrm{Tr}$ to vanish. Its composite with the injection into $\pi_{0,0}E(B)$ is the norm on the groupoid invariants $R_0$, on which $G$ is trivial. The norm is multiplication by $p$ and so is zero. The two long exact sequences now give \eqref{eq:dimshift}.

Form the cellular telescope
\[
 U=\operatorname*{colim}_{r\ge0}\Sigma^{2r}E(M)
 \qquad\text{with maps }\Sigma^{2r}b .
\]
By compactness and \eqref{eq:dimshift}, $\pi_{0,0}U\cong\mathbb F_q$. On the other hand, $A_{*,*}(\Sigma^{2r}E(M))$ is concentrated in Chow degree $2r$. Consequently each fixed bidegree vanishes eventually in this direct system. The object $A\wedge U$ is cellular, so the resulting vanishing of its bigraded homotopy groups gives $A\wedge U=0$.

By Lemma~\ref{lem:scalars} we can form the telescope in $E(M)$-modules, and its underlying object is $U$ since the forgetful functor creates colimits. Thus we take $T=U$ at every allowed prime, including $2$. The module structure supplies compatible null actions along the entire diagram. Equation~\eqref{eq:acyclic} now shows that $T$ is Chow-infinitely connective. In particular the quotient in Corollary~\ref{cor:quotient} is nonzero.

\subsubsection{Failure of idempotence}
For each $j\ge1$, apply Lemma~\ref{lem:jet} to $Q_j$ from Lemma~\ref{lem:stages}, increasing the residue field degree as necessary. Use subscripts $j$ for the resulting $R_j,F_j,M_j$. By \eqref{eq:shapiro} the homomorphism
\begin{equation}\label{eq:survive}
 \Ext_\Gamma^{2j,0}(L,M_j)
       \longrightarrow\Ext_\Gamma^{2j,0}(L,Q_j\otimes_L M_j)
\end{equation}
identifies with $(R_j)_0\to ((Q_j)_{F_j})_0$. This is injective by the $L$-linear retraction in Lemma~\ref{lem:stages}. Put
\[
 V_j=\Sigma^{2j}E(M_j),\qquad
 V=\bigoplus_{j\ge1}V_j,\qquad P=\prod_{j\ge1}^{\mathcal D} V_j .
\]
By \eqref{eq:cellex} and Lemma~\ref{lem:stages}, \eqref{eq:survive} is the map on $\pi_{0,0}$ induced by $V_j\to D_j\wedge V_j$. In particular this map is injective.

We relate the cellular product to the ambient completion carefully. Let $\operatorname{Cell}$ be right adjoint to the cellular inclusion. It is Chow $t$-exact by \cite[Lemma 4.22]{BKWX} and preserves limits. Since $V_j$ has intrinsic Chow degree $2j$, the upper cellular truncation of $V$ at $n$ is $\bigoplus_{2j\le n}V_j$. Indeed the complementary tail is $(n+1)$-connective. Hence
\begin{equation}\label{eq:cellprod}
 \operatorname{Cell} C(V)
  \simeq\holim_n V^{\mathrm{cell}}_{c\le n}\simeq P .
\end{equation}
For an ambient spectrum $Z$ the counit induces an isomorphism
\[
 \pi_{*,*}(A\wedge\operatorname{Cell}Z)\xrightarrow{\ \cong\ }
 \pi_{*,*}(A\wedge Z).
\]
This follows first for each $D_j$ in place of $A$ by duality, since the dual of $D_j$ is cellular. Then pass to the filtered colimit by compactness of the spheres. Thus \eqref{eq:cellprod} suffices to compute $A_{*,*}C(V)$ even if the cellular inclusion does not preserve the product.

The map $V\to C(V)$ induces the canonical inclusion from a sum to a product on $\pi_{0,0}$, by the truncation projections in \eqref{eq:cellprod}. Consider the unit homomorphism
\begin{equation}\label{eq:unitproduct}
 \prod_{j\ge1}\mathbb F_{q_j}=\pi_{0,0}P
 \longrightarrow \pi_{0,0}(A\wedge P)
 =\operatorname*{colim}_i\pi_{0,0}(D_i\wedge P).
\end{equation}
The equality on the right uses compactness of the sphere. The kernel consists exactly of the finite-support tuples. They are in the kernel because the map on them factors through $A_{0,0}V=0$, by the positive Chow degrees $2j$ of $A_{*,*}V$. For the reverse inclusion let $x$ have infinite support. At any stage $i$, pick $j\ge i$ with $x_j\ne0$, where $x_j$ denotes the $j$th coordinate of $x$. The composite
\[
 P\longrightarrow D_i\wedge P\longrightarrow D_j\wedge P
       \longrightarrow D_j\wedge V_j
\]
takes $x$ to the image of $x_j$ in \eqref{eq:survive}. It is nonzero because the unit lifts are compatible and \eqref{eq:survive} is injective on the entire coordinate. Hence $x$ is never killed at a finite stage. This proves the claimed kernel formula without commuting smash product with an infinite product.

Take $W=V$. Each summand is killed by $p$ and $\eta$ by Lemma~\ref{lem:scalars}, so the same holds for their coproduct. Its intrinsic Chow lower bound $2$ implies the same ambient lower bound, since the cellular connective generators are ambient connective. Equations~\eqref{eq:cellprod} and \eqref{eq:unitproduct} give the asserted injection into $A_{0,0}C(W)$. Since $A_{0,0}W=0$, the map $\alpha_W$ is not an $A$-equivalence. Therefore $L_AW\to C(W)$ fails to be an equivalence and Proposition~\ref{prop:idemp} gives the same conclusion for $\alpha_{C(W)}$.

To iterate, put $P_r=C^r(W)$ for $r\ge1$. Each $P_r$ is $A$-local. Thus if $\alpha_{P_r}$ fails to be invertible, then $L_A P_r\to C(P_r)$ fails as well. Proposition~\ref{prop:idemp} propagates the failure to $\alpha_{P_{r+1}}$. Moreover $\alpha_{P_r}$ has the retraction $r_{C^{r-1}(W)}$ constructed in that proposition. This gives a nonzero complementary summand at every step and finishes the proof of Theorem~\ref{thm:bad}.

\begin{corollary}\label{cor:local}
There exist $\MGL$-local spectra on which the Chow completion map is not an equivalence. There also exist inverse systems of Chow-bounded-above objects whose limit is not fixed by $C$.
\end{corollary}
\begin{proof}
The same object $C(W)$ works for both assertions. It is local by Proposition~\ref{prop:kernel}, is the limit of the $W_{c\le n}$, and fails the fixed point condition by Theorem~\ref{thm:bad}.
\end{proof}

Proposition~\ref{prop:kernel} and the proof of Theorem~\ref{thm:range} establish the comparison and its range. The construction in this section gives the two failures described after Theorem~\ref{thm:range}.

\section{Proof of Theorem C: filtrations and convergence}\label{sec:proofC}

\subsection{Filtrations on the completion}\label{sec:fil}

\subsubsection{Compatibility with products}
The algebra $\MGL$ is commutative, the Chow $t$-structure is compatible with the symmetric monoidal structure, and the graded family $\map(S^{2w,w},-)$ has its usual lax monoidal pairings across weights. The connective truncations carry coherent products
\[
 X_{c\ge n}\wedge Y_{c\ge m}\longrightarrow (X\wedge Y)_{c\ge n+m}.
\]
The cobar construction for the commutative algebra and totalization are lax monoidal as well. The truncation comparisons in \eqref{eq:level} are induced by the universal truncation maps. On the connective towers, the two candidate product maps agree after composition with the untruncated target. This verification takes place in each cosimplicial degree before totalization. There the source is connective in the sum of the filtration indices and the truncation universal property gives a contractible space of compatible lifts. Thus the comparison with the completed d\'ecalage filtration respects the natural pairings of filtered spectra. To identify the page-turning comparison with the usual multiplicative spectral sequences, one can use the lax monoidal Beilinson d\'ecalage of \cite[Section 8]{Ant}, together with its identification with cosimplicial d\'ecalage in \cite[Proposition 2.82]{vN}. This gives product compatibility after the standard regrading, including for ring spectra. In particular we do not infer vanishing of hidden extensions or identification of all higher operations merely from the page comparison.

\subsubsection{The diagonal in the two towers}
Fix a weight $w$ and put $Z=Z_w^\bullet(X)$, $j=u-2w$. Write
\[
 U_n=\Tot(\tau_{\le n}Z),\qquad V_s=\Tot_s Z,\qquad
 R_{n,s}=\Tot_s(\tau_{\le n}Z),\qquad V_{-1}=0 .
\]
These are ordinary spectra. Put $B=\Tot Z$. Both towers have this limit, which is the mapping spectrum from $S^{2w,w}$ to $C(X)$. On $G_j=\pi_jB$ define
\[
 F_c^nG_j=\ker(G_j\to\pi_jU_{n-1}),\qquad
 F_{\AN}^sG_j=\ker(G_j\to\pi_j V_{s-1})\quad(s\ge0).
\]
For $s\le0$ extend the second filtration by $G_j$. The first filtration comes from the tower in \eqref{eq:complete-filtration}. Its limit at $+\infty$ is zero, and it is exhaustive since $U_n\in\Sp_{\le n}$.

\begin{proposition}[Diagonal comparison]\label{prop:diag}
For each $s\ge0$ there is a natural inclusion compatible with the maps from $G_j$,
\begin{equation}\label{eq:interleave}
 \operatorname{im}(\pi_j V_{s+1}\to\pi_j V_s)
 \ \subseteq\ \pi_j U_{j+s}\ \subseteq\ \pi_j V_s .
\end{equation}
These inclusions are compatible with the transition maps. In particular
\begin{equation}\label{eq:targetfil}
 F_c^{u-2w+s}\pi_{u,w}C(X)=F_{\AN}^s\pi_{u,w}C(X)
\end{equation}
for every $s$, including in the presence of classes of infinite filtration.
\end{proposition}
\begin{proof}
The two comparison fibers satisfy the estimates
\[
 \fib(U_n\to R_{n,s})\in\Sp_{\le n-s-1},\qquad
 \fib(V_s\to R_{n,s})\in\Sp_{\ge n+1-s}.
\]
The first is the totalization estimate of Lemma~\ref{lem:tot}. For the second, the fiber is $\Tot_s(\tau_{\ge n+1}Z)$. The normalized term in degree $a$ is a retract of the term in that degree by the splitting of codegeneracies, so its $a$-fold loop spectrum is $(n+1-a)$-connective. Use the finite tower for $0\le a\le s$.

Put $n=j+s$. The map from $U_n$ to $R_{n,s}$ is injective on $\pi_j$, and that from $V_s$ is an isomorphism on $\pi_j$. Using $s+1$ at the same $n$, the map from $U_n$ to $R_{n,s+1}$ is an isomorphism on $\pi_j$. Thus the transition from $V_{s+1}$ factors on $\pi_j$ through the indicated subgroup. Naturality in the two variables proves compatibility, by restricting both composites to the rectangle with the smaller indices. Taking kernels proves \eqref{eq:targetfil}, using $\pi_jU_n=0$ for $n<j$.
\end{proof}

\subsubsection{A convergence test for upper towers}
For a complete exhaustive tower we require the induced filtration on homotopy to be separated and complete, with associated graded equal to $E_\infty$. This is strong convergence as in \cite[Definition 2.44]{vN}. In particular the infinite page uses intersections of cycle groups and unions of boundary groups, with no stationarity assumption. This convention tests the Chow sequence against $C(X)$. When $X\simeq C(X)$ by the coaugmentation, the original connective filtration itself agrees with the completed one by \eqref{eq:complete-filtration}.

For an inverse sequence of abelian groups $H=(H_a)$ write
\[
 I_a(H)=\operatorname{im}(\lim_b H_b\to H_a),\qquad
 J_a(H)=\bigcap_{b\ge a}\operatorname{im}(H_b\to H_a).
\]
Always $I_a\subseteq J_a$. The second condition below measures whether lifts of arbitrary finite length can be made compatible.

\begin{lemma}\label{lem:strong}
Let $B=\holim_a B_a$, and assume $H_a^j=\pi_jB_a$ is zero for $a\ll0$ for each $j$. For a tower starting at $0$ extend it by zero to the left. Use the layers $\fib(B_a\to B_{a-1})$ and $F^aG_j=\ker(\pi_jB\to H_{a-1}^j)$. Strong convergence in all degrees is equivalent to
\begin{equation}\label{eq:strongtest}
 \lim\nolimits^1_a H_a^j=0,\qquad I_a(H^j)=J_a(H^j)
 \quad\text{for all }a,j.
\end{equation}
In particular the Mittag--Leffler condition for $H^j$ for every $j$ suffices. The two towers of Proposition~\ref{prop:diag} have equivalent strong convergence tests.
\end{lemma}
\begin{proof}
Milnor's sequence gives a surjection $G_j\to\lim H_a^j$ with kernel $\lim^1 H_a^{j+1}=\bigcap F^aG_j$. Since $\lim I_a(H^j)=\lim H_a^j$, the map to the ordinary completion of $G_j$ is surjective, and injectivity is exactly the separatedness condition.

For clarity, the upper-tower exact couple gives the following description at layer $a$.
\begin{align*}
 E_\infty^{a,j}&=J_a(H^j)\cap\ker(H_a^j\to H_{a-1}^j),\\
 \gr_F^aG_j&=I_a(H^j)\cap\ker(H_a^j\to H_{a-1}^j).
\end{align*}
Indeed put $L_a=\fib(B_a\to B_{a-1})$. A class in $\pi_jL_a$ survives as an $r$-cycle precisely when it lifts to $\pi_j\fib(B_{a+r-1}\to B_{a-1})$, by successive application of the exact couple. Equivalently its image in $H_a^j$ lifts to $H_{a+r-1}^j$. To pass back to a specified lift in the layer one may adjust by the boundary from $H_{a-1}^{j+1}$. The union of incoming boundaries is the image of this whole group, since $H_{a-r}^{j+1}$ eventually vanishes. This proves the first formula. The second follows from the Milnor surjection. Equality of the two intersections for every $a$ implies $I_a=J_a$ by induction from the zero end. In fact one first lifts the projection of an element of $J_a$ using $I_{a-1}$, then corrects in the kernel.

Under \eqref{eq:interleave} the two groups $J$ at corresponding indices coincide, since an image from one stage farther factors through the other tower. The groups $I$ coincide by the compatible maps from $B$. The filtrations on $G_j$ agree by \eqref{eq:targetfil}, so separation agrees too. Finally, for a Mittag--Leffler tower one has $\lim^1=0$ and the stabilized images form a surjective tower, which gives $I=J$.
\end{proof}

\begin{corollary}\label{cor:stable}
If, for each $(u,w)$, the groups $\pi_{u,w}X_{c=n}$ vanish for all sufficiently large $n$, both sequences converge strongly to the completion with finite filtration in every bidegree. In each fixed bidegree the Chow upper tower of groups is eventually constant and the Adams upper tower is pro-isomorphic to the constant limit group.
\end{corollary}
\begin{proof}
The layer sequence gives eventual isomorphisms on $\pi_{u,w}$ of the Chow upper tower, using vanishing in stems $u$ and $u-1$. Apply Lemma~\ref{lem:strong} also in stem $u+1$. For the Adams upper tower, \eqref{eq:interleave} alone only ensures a pro-isomorphism. Its degree-$s$ layer on $\pi_j$ is the normalized $s$-cochain group in internal degree $j+s$, which may persist even when its cohomology vanishes. More explicitly, once the Chow groups stabilize, each Adams transition has image equal to the subgroup from the limit. The inclusion of that constant system has cokernel tower with eventually zero transitions.
\end{proof}

\subsection{Convergence from the Hopf cofiber}

The first hypothesis holds if $X/\eta$ is homotopy $d$-connective. Indeed $A$ is homotopy connective, and $A\wedge X$ is a retract of $A\wedge(X/\eta)$ by orientation. If $2$ acts invertibly on $X$, \eqref{eq:2line} gives vanishing in the same range as \eqref{eq:Kline}. The bounds apply simultaneously in all stems, so Corollary~\ref{cor:stable} and Theorem~\ref{thm:range} prove the first convergence assertion of Theorem~\ref{thm:positive}. For comparison, \cite[Proposition 5.1]{AM} studies a sharper localization range for the classical sphere at $2$. The estimate here is uniform in the bounded-below comodule $M$.

\subsection{Geometric inputs}\label{sec:geom}

We now verify the second bound of Theorem~\ref{thm:line} on geometric generators. In this subsection $c$ means ordinary $2$-cohomological dimension, not virtual cohomological dimension. Only the prime $2$ enters the field hypothesis.

\begin{lemma}\label{lem:motcd}
Assume $\operatorname{char} k\ne2$ and $\operatorname{cd}_2(k)=c<\infty$. If $Y$ is smooth of dimension $m$ over $k$, then
\[
 H^{a,b}(Y,\mathbb F_2)=0\quad(a>c+2m)
\]
for every $b$.
\end{lemma}
\begin{proof}
We may pass to the perfection by \cite[Corollary 2.1.7]{EK}, since the exponential characteristic is inverted, the base change preserves mod-$2$ motivic cohomology spectra by the Hopkins--Morel quotient description \cite[Theorem 7.12]{Hoy}, and the absolute Galois group is unchanged. For a finitely generated field $F/k$ of transcendence degree $l$, the corresponding bound is $a>c+l$. Indeed $\operatorname{cd}_2(F)\le c+l$ by the cohomological dimension inequality for field extensions \cite[Chapter II]{Ser}. One can first adjoin a transcendence basis one variable at a time, using the bound $1$ over a separable closure and Hochschild--Serre, then use the algebraic extension inequality. For $a\le b$ use the norm residue comparison \cite[Theorem 6.17]{Voe}, and for $a>b$ use the dimension bound for the cycle complex of a field. Negative weights vanish as well.

For completeness, use the filtration by codimension of supports on $Y$. In total degree $(a,b)$ the term at codimension $i$ on the first page is
\[
 \bigoplus_{y\in Y^{(i)}}
 H^{a-2i,b-i}(\kappa(y),\mathbb F_2).
\]
This follows by taking successive localization sequences with supports, passing to dense smooth opens of the closures of points, and applying purity and continuity. The filtration is finite because $0\le i\le m$. The transcendence degree of $\kappa(y)$ is at most $m-i$, so $a>c+2m$ implies $a-2i>c+m-i$. All the displayed terms vanish.
\end{proof}

\begin{proposition}[Thom spectra]\label{prop:geom}
Under the hypotheses of Lemma~\ref{lem:motcd}, let $Y$ be smooth proper of pure dimension $m$ and $\xi$ a virtual bundle of rank $r$ on $Y$. Then $X=\Th(\xi)$ is homotopy $r$-connective and
\begin{equation}\label{eq:topbound}
 \pi_{a,b}((A/2)\wedge X)=0\qquad (a<2r-c).
\end{equation}
\end{proposition}
\begin{proof}
The connectivity follows by trivializing the bundle locally, using descent and the connectivity of $\Sigma^{2r,r}\Sigma^\infty_+U$ for smooth $U$. To compute the second bound, use the effective covers $f_l A$ and their slices $s_l A$, $l\ge0$. By \cite[Theorem 8.5 and Lemma 8.10]{Hoy},
\[
 s_l A\simeq\Sigma^{2l,l}H\mathbb Z[1/e]\otimes L_{2l},
 \qquad f_l A\in\SH(k)_{h\ge l}.
\]
Here tensoring with the coefficient group denotes the finite copies prescribed by a basis over $\mathbb Z[1/e]$. Apply the exact functor $(-)/2\wedge X$ to this tower. The covers after that operation are homotopy $(l+r)$-connective and hence invisible in each fixed bidegree for $l$ large. This supplies the convergence needed for this particular use of slices.

By duality $DX=\Th(-T_Y-\xi)$, the group in bidegree $(a,b)$ of the resulting $l$th slice is a sum of copies of
\[
 H^{2l-a+2(m+r),\,l-b+m+r}(Y,\mathbb F_2).
\]
The rank of $-T_Y-\xi$ is $-m-r$, accounting for both shifts. If $a<2r-c$, the first index exceeds $c+2m$ for every $l\ge0$. Lemma~\ref{lem:motcd} and finite descent from a sufficiently high cover yield \eqref{eq:topbound}, since $f_0A=A$. For varying dimensions one works componentwise.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:positive}]
Proposition~\ref{prop:geom} and Theorem~\ref{thm:line} give \eqref{eq:intro-geom}. The class of spectra that are homotopy-bounded below and satisfy \eqref{eq:topbound} for some uniform lower bound in the first index is thick. This follows by the long exact sequences, allowing the bounds to change. The smooth proper Thom generators are compact and generate after inversion of $e$ by \cite[Remark 2.19]{BKWX}. Hence their thick closure contains all compact spectra, which are also dualizable. The vanishing and the finite-filtration conclusions follow from Theorem~\ref{thm:line} and Corollary~\ref{cor:stable}.

We spell out the identification of the target. For $c<\infty$ the field is nonreal, so a power of $2$ kills $\eta$ by the Witt ring description and the hyperbolic relation, as in \cite[Lemma 3.2.1]{ManK}. The sphere with $2$ inverted is thus $\eta$-complete. Its $2$-completion is $\eta$-complete by \cite[Theorem 5.1]{BH} applied to the very effective sphere. Inverting the odd exponential characteristic does not change the $2$-completion, since it is an equivalence modulo every power of $2$. Equivalently, the fiber of the map from the $e$-inverted sphere to its $2$-completion has $2$ invertible and hence has zero $\eta$-action. The $e$-inverted sphere is therefore $\eta$-complete. Dualizability passes this property to compact spectra, as in \cite[Lemma 3.2.2]{ManK}. Theorem~\ref{thm:range} identifies $C(X)$ with $X$ on these objects.

In characteristic $2$, the relation $\eta(2+\eta[-1])=0$ and $[-1]=[1]=0$ give $\eta=0$ after inverting $2$ \cite[Definition 3.8 and Theorem 3.10]{RSsurvey}. Thus \eqref{eq:2line} gives the stated range and the target identification follows directly. This proves all parts of the theorem.
\end{proof}

\begin{remark}[Sphere and finite stages]
For $\mathbf1$ in characteristic different from $2$ and $c<\infty$, the upper bound on the Adams filtration is $\max\{u-w,u+c\}$. In particular nonzero terms of the Chow initial page require
\[
 u-2w\le n\le u-2w+\max\{u-w,u+c\}.
\]
For a negative upper bound on the Adams filtration the interval is empty. The mod-$2$ bound supplies the divisibility step in the proof. It imposes no finiteness assumption on the integral motivic cohomology groups.
\end{remark}

\subsection{Hopf torsion and separatedness}\label{sec:torsion}
The convergence criteria can be expressed in terms of Hopf torsion. We prove the following quantitative version of the obstruction described in the introduction.

\begin{theorem}[Hopf torsion and infinite filtration]\label{thm:nonsep}
If $X/\eta$ is homotopy-bounded below, the infinite-filtration subgroup in $\pi_{u,w} C(X)$ for either spectral sequence is naturally
\begin{equation}\label{eq:intro-lim}
 \lim\nolimits^1_{a\ge1}
 \ker\bigl(\eta^a:\pi_{u-a,w-a}X\longrightarrow\pi_{u,w}X\bigr)
\end{equation}
with transition maps induced by $\eta$. The Mittag--Leffler condition on these towers in every bidegree implies strong convergence. For countable groups in these towers the condition is also necessary.

If $\operatorname{char}k\ne2$, put
\[
 X_*=\bigoplus_{i\ge1}\Sigma^{-i,-i}(\mathbf1/\eta^i).
\]
It is homotopy connective and Chow $1$-connective. The whole group $\pi_{0,0}C(X_*)$ lies in infinite filtration and surjects onto
$(\prod_{i\ge1}\mathbb F_2)/(\bigoplus_{i\ge1}\mathbb F_2)$. Strong convergence fails even upon taking the complete spectrum $C(X_*)$ as input.
\end{theorem}

The upper tower of Adams partial totalizations is exact in its input, which makes it particularly useful for comparing convergence. Write
\[
 P_m(X)=\Tot_m(A^{\wedge(\bullet+1)}\wedge X),\qquad X_a=X/\eta^a \quad(a\ge1).
\]
Here $P_m$ takes values in motivic spectra. We compare inverse systems after taking each fixed $\pi_{u,w}$. We will not require an equivalence of pro-objects in motivic spectra.

\subsubsection{Comparison of the three upper towers}
A tower of abelian groups is pro-zero if every index receives a zero transition from some later index. A level map is a pro-isomorphism if its kernel and cokernel towers are pro-zero. We use the elementary facts that pro-zero systems are closed under extensions and that pro-isomorphisms preserve $\lim$, $\lim^1$ and the Mittag--Leffler property. For the first assertion one composes two sufficiently long transitions. For the limit assertions use the kernel and cokernel of the difference map on products. For a pro-zero tower that map is invertible by a coordinatewise finite sum. For the last assertion one can interleave the towers after passing to subsequences. Indeed for any level $i$ first choose $j\ge i$ killing the kernel in level $i$ and then $l\ge j$ killing the cokernel in level $j$. Lift from the target at $l$ to the source at $j$ and project to $i$. This is independent of the lift and gives the reverse map whose composites are the corresponding transitions. Stabilization of images passes across such an interleaving.

\begin{proposition}[Pro-comparison]\label{prop:pro}
If $X/\eta$ is homotopy-bounded below, there are natural pro-isomorphisms among the following three systems in every fixed bidegree.
\begin{equation}\label{eq:protowers}
 \{\pi_{u,w}X_{c\le n}\}_n,\quad
 \{\pi_{u,w}P_m(X)\}_m,\quad
 \{\pi_{u,w}X_a\}_a.
\end{equation}
The first comparison holds for all $X$.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:diag} proves the first comparison after shifting indices. To compare the last two towers consider the diagram with two indices
\[
 P_m(X)\longrightarrow P_m(X_a)\longleftarrow X_a.
\]

For each fixed $m$ the left arrow is a pro-isomorphism on homotopy groups in the index $a$. Indeed $P_m$ is exact and commutes with sphere shifts. Its tower starts with $P_0(X)=A\wedge X$. Its successive fibers are loops of normalized terms, which are retracts of the cosimplicial terms. Each such fiber is annihilated by $\eta$. Therefore $\eta^{m+1}$ acts trivially on $P_m(X)$, since exponents add in an extension. Explicitly, if the action on the quotient is killed by $\eta^b$, the corresponding power on the middle term factors through the subobject, on which the next power acts trivially. The cofibers of the left arrow are $\Sigma^{a+1,a}P_m(X)$, with transitions given by $\eta$ up to the canonical sphere shifts. This proves the assertion.

For fixed $a$ the right arrow is a pro-isomorphism on homotopy groups in $m$. For $a=1$ this follows from \eqref{eq:Kline}, Corollary~\ref{cor:stable} and $X_1\simeq C(X_1)$. The property in all bidegrees is closed under cofiber sequences, by applying the long exact sequences to the fibers of the maps into $P_m$ and using closure of pro-zero towers under extensions. Use the triangles
\[
 \Sigma^{a-1,a-1} X_1\longrightarrow X_a\longrightarrow X_{a-1}\qquad(a\ge2)
\]
to conclude.

Both maps remain pro-isomorphisms on the diagonal $m=a$. For the left arrow, at a prescribed index $i$ any transition from $(N,N)$ factors through $(i,N)$ and then $(i,i)$. The latter transition kills kernel and cokernel for $N$ large by the fixed-$m$ argument. For the right arrow factor instead through $(N,i)$. More explicitly, for any of the level maps $f$ its kernel on $\pi_{u,w}$ is a quotient of $\pi_{u,w}\fib(f)$ and its cokernel is a subgroup of $\pi_{u-1,w}\fib(f)$. For fixed $a$, the vanishing of the fiber systems in both degrees follows from the pro-isomorphism in all degrees, using the long exact sequence also in the next higher degree. Subsection~\ref{sec:quant} gives a direct bound for these transitions. The resulting zigzag is compatible with the maps from $X$ and proves \eqref{eq:protowers}.
\end{proof}

\subsubsection{The torsion calculation}
For $a\ge1$ put
\[
 T_a^{u,w}(X)=\ker(\eta^a:\pi_{u-a,w-a}X\to\pi_{u,w}X).
\]
The long exact sequence of the cofiber gives an exact sequence of towers
\begin{equation}\label{eq:torsionses}
 0\longrightarrow
 \frac{\pi_{u,w}X}{\eta^a\pi_{u-a,w-a}X}
 \longrightarrow \pi_{u,w}X_a
 \longrightarrow T_a^{u-1,w}(X)\longrightarrow0.
\end{equation}
The left tower is surjective, and the transitions on the right are induced by multiplication by $\eta$. We use coherent shifts by $S^{1,1}$ in writing these maps.

\begin{proof}[Proof of Theorem~\ref{thm:nonsep}, convergence criteria]
By \eqref{eq:strongtest} and its proof, infinite filtration in degree $(u,w)$ is $\lim^1_m\pi_{u+1,w}P_m(X)$. Proposition~\ref{prop:pro} and \eqref{eq:torsionses} give
\[
 \lim\nolimits^1_m\pi_{u+1,w}P_m(X)
 \cong\lim\nolimits^1_a\pi_{u+1,w}X_a
 \cong\lim\nolimits^1_a T_a^{u,w}(X).
\]
These are natural identifications of the obstruction groups. The image of any later middle term in \eqref{eq:torsionses} is the full preimage of the corresponding image on the right, by surjectivity on the left. Thus the Mittag--Leffler condition passes from the right to the middle. Proposition~\ref{prop:pro} and Lemma~\ref{lem:strong} give strong convergence in all bidegrees.

For the converse in the countable case, a tower $H$ of countable abelian groups with $\lim^1 H=0$ is Mittag--Leffler. Here is a proof. If images fail to stabilize at some level, pass to a subsequence starting there such that the images $D_j$ in $H_0$ decrease strictly. Write $f_{i,j}:H_j\to H_i$ for the transitions. Enumerate $H_0$ as $\{z_0,z_1,\ldots\}$. Recursively choose $y_j\in H_j$ so that
\[
 z_j\notin\sum_{l=0}^j f_{0,l}(y_l)+D_{j+1}.
\]
This is possible since $D_{j+1}\subsetneq D_j$. If $y_j=x_j-f_{j,j+1}(x_{j+1})$, telescoping would force $x_0$ to belong to every one of these cosets, a contradiction. The product description of $\lim^1$ proves the assertion, using invariance under cofinal subsequences. Strong convergence implies separation, so \eqref{eq:intro-lim} proves necessity in this case.
\end{proof}

\begin{corollary}[Bounded Hopf torsion]\label{cor:torsion}
Suppose $X/\eta$ is homotopy-bounded below. Assume that for each $h$ there is $N(h)$ such that $\eta^{N(h)}$ kills all $\eta$-power torsion in $\bigoplus_v\pi_{h+v,v}X$. Then both spectral sequences converge strongly to $\pi_{*,*}(X^\wedge_\eta)$. In particular this applies to every $X/\eta^a$ for fixed $a\ge1$ under the same lower bound on $X/\eta$.
\end{corollary}
\begin{proof}
Every string of $N(u-w)$ transitions in $T^{u,w}$ is zero. For the last assertion, $X_a$ is homotopy-bounded below by its finite filtration by shifted copies of $X_1$. Also $\eta^{2a}$ acts trivially on $X_a$. Indeed $\eta^a$ on the cofiber factors through its bottom term because the composite with the boundary is zero. A second power kills that factorization by the defining cofiber sequence.
\end{proof}

\subsubsection{A connective example with nonzero infinite filtration}
\begin{proof}[Proof of Theorem~\ref{thm:nonsep}, the example]
Let $k$ have characteristic different from $2$ and let $X_*$ be as in the theorem. Its $i$th summand is the cofiber of
\[
 \mathbf1\xrightarrow{\eta^i}\Sigma^{-i,-i}\mathbf1 .
\]
Both terms are homotopy connective. The second term has Chow lower bound $i$, and the suspension of the first has Chow lower bound $1$. Thus $X_*$ has the two asserted lower bounds.

Put $K^{MW}_j=K^{MW}_j(k)[1/e]$. By Morel's diagonal theorem \cite{Mor}, in the form of \cite[Theorem 3.10]{RSsurvey}, $\pi_{l,l}\mathbf1=K^{MW}_{-l}$ with the indicated localization. Compactness of the spheres and vanishing below homotopy degree zero yield
\begin{equation}\label{eq:badmw}
 \pi_{-a,-a} X_*=\bigoplus_{i\ge1}
 K^{MW}_{a-i}/\eta^i K^{MW}_a\qquad(a\ge0).
\end{equation}
At $a=0$ this is zero since $K^{MW}_{-i}=\eta^i K^{MW}_0$. Thus $T_a^{0,0}(X_*)=\pi_{-a,-a}X_*$ for $a\ge1$. Moreover $\pi_{0,0}(X_*/\eta^a)=0$ by connectivity. Proposition~\ref{prop:pro} shows that the inverse limit of the degree-$(0,0)$ groups in either upper tower vanishes. The Milnor sequence now identifies the entire $\pi_{0,0}C(X_*)$ with \eqref{eq:intro-lim}.

There is a graded ring map
\[
 K^{MW}_*\longrightarrow\mathbb F_2[z],\qquad
 |z|=-1,\qquad \eta\longmapsto z,\qquad [v]\longmapsto0\quad(v\in k^\times).
\]
All four defining relations are respected, and $e$ is odd. At level $a\ge1$, apply this map to each summand of \eqref{eq:badmw}, taking the coefficient of $z^{i-a}$ for $i\ge a$ and zero otherwise. The denominator maps to zero because $K^{MW}_a$ has positive degree. This gives a levelwise surjection of towers
\[
 T_a^{0,0}(X_*)\longrightarrow D_a=\bigoplus_{i\ge a}\mathbb F_2
\]
where the $D_a$ have inclusion transitions. Indeed the generator $\eta^{i-a}$ maps to $1$ in the $i$th component and multiplication by $\eta$ on the next level gives exactly the inclusion. Taking $\lim^1$ preserves surjections of sequential systems, by the product formula. The exact sequence $D_a\to\bigoplus_{i\ge1}\mathbb F_2\to\bigoplus_{i<a}\mathbb F_2$ gives
\[
 \pi_{0,0}C(X_*)\ \twoheadrightarrow\
 \lim\nolimits^1_aD_a\cong
 \frac{\prod_{i\ge1}\mathbb F_2}{\bigoplus_{i\ge1}\mathbb F_2}\ne0.
\]
This proves failure of separation. Finally $X_*\to C(X_*)$ is an $A$-equivalence by Theorem~\ref{thm:range}. It induces equivalences on all Adams partial totalizations and on all Chow upper truncations by \eqref{eq:acyclic}. Proposition~\ref{prop:idemp} shows that $C(X_*)$ itself is fixed by completion. Both filtrations on its homotopy still fail to be separated.
\end{proof}

\subsection{Two tests beyond the homotopy lower bound}\label{sec:tests}

We now test the criteria against the fixed-prime coefficients of Subsection~\ref{sec:cyclic}. The examples apply to any field and any $p\nmid e$. For a cellular input, the upper towers of homotopy groups can be computed intrinsically by \cite[Lemma 4.22]{BKWX}, since the spheres are cellular.

\begin{proposition}\label{prop:splitgood}
For the spectrum $W$ of Theorem~\ref{thm:bad} the two sequences converge strongly to the homotopy of $C(W)$, with infinitely many nonzero filtration quotients in bidegree $(0,0)$.
\end{proposition}
\begin{proof}
The intrinsic upper towers are finite partial sums of the $V_j$ with projection maps. They are surjective on all homotopy groups. Apply Lemma~\ref{lem:strong}. The filtration on $\pi_{0,0}C(W)=\prod_j\mathbb F_{q_j}$ is the tail filtration with one nonzero Chow quotient at each $2j$. The map from $\pi_{0,0}W$ is the inclusion of the direct sum.
\end{proof}

\begin{proposition}\label{prop:tails}
There is also a cellular Chow-connective spectrum $Z$ on which $p$ and $\eta$ act trivially and for which both filtrations on $\pi_{-1,0}C(Z)$ have nonzero intersection. In particular the homotopy lower bound in Corollary~\ref{cor:torsion} cannot be replaced by a Chow lower bound.
\end{proposition}
\begin{proof}
Use a single $q>2$, put $E=E(M)$, and let $b:E\to\Sigma^2 E$ be the module map of Subsection~\ref{sec:examples}. Define
\[
 Z_i=\fib(b^i:E\to\Sigma^{2i}E),\qquad Z=\bigoplus_{i\ge1} Z_i ,
\]
where the iterate uses the successive suspensions of $b$. These are modules over $E$, so Lemma~\ref{lem:scalars} applies. The triangle
$\Sigma^{2i-1}E\to Z_i\to E$ gives the intrinsic Chow degrees $2i-1$ and $0$ and the asserted ambient lower bound. The map $\pi_{0,0} Z_i\to\pi_{0,0}E$ is zero by \eqref{eq:dimshift}. At each $n\ge0$ the intrinsic upper truncation of $Z$ is the sum of the $Z_i$ for $2i-1\le n$ and copies of $E$ for $2i-1>n$. This follows by truncating the displayed triangles and using closure of the coconnective part under filtered colimits. Hence the degree-$(0,0)$ tower splits as the sum of two towers
\[
 \bigoplus_{2i-1\le n}\pi_{0,0}Z_i
 \qquad\text{and}\qquad
 \bigoplus_{2i-1>n}\mathbb F_q .
\]
The first has projections and the second has inclusions. In particular the transition at a crossing has zero component from $\pi_{0,0}Z_i$ to $\pi_{0,0}E$. The derived limit is $(\prod_i\mathbb F_q)/(\bigoplus_i\mathbb F_q)$ by the preceding tail calculation. This is precisely the intersection of the filtrations in degree $(-1,0)$ by Proposition~\ref{prop:diag} and the Milnor sequence.
\end{proof}

The split tower for $W$ and the towers for $Z$ show separately that an infinite number of nonzero filtration quotients is compatible with strong convergence, and that bounded Hopf torsion alone does not ensure it. For compact inputs over real fields the filtration can also be infinite. We next quantify the relation with the Hopf powers and use real localization to compute the part of the filtration that persists.

\subsection{Quantitative comparison with Hopf powers}\label{sec:quant}

Put $P_{-1}=0$. For $s\ge0$ define exact functors
\[
 \mathcal Q_s(Z)=\fib(C(Z)\to P_{s-1}(Z)),\qquad
 \mathcal L_s(Z)=\fib(P_s(Z)\to P_{s-1}(Z)).
\]
Thus $\mathcal Q_0=C$, $\holim_s\mathcal Q_s=0$ and there are fiber sequences
$\mathcal Q_{s+1}\to\mathcal Q_s\to\mathcal L_s$. We use
$E_1^{s,u+s,w}=\pi_{u,w}\mathcal L_s$ with its normalized cobar differential. In particular $F^s=F_{\AN}^s$ is the image of $\pi_{u,w}\mathcal Q_s$ in $\pi_{u,w}C$. The next observation does not require strong convergence.

\begin{lemma}\label{lem:step}
Fix $(u,w)$ and $s\ge0$. If $E_2^{i,u+i,w}(Z)=0$ for every $i>s$, then
\[
 \pi_{u,w}\mathcal Q_{s+1}(Z)\longrightarrow\pi_{u,w}\mathcal Q_s(Z)
 \quad\text{is zero}.
\]
If $E_1^{i,u+i,w}(Z)=0$ for all $i\ge s$, then $\pi_{u,w}\mathcal Q_s(Z)=0$.
In particular the latter conclusion holds for $s>u-B$ when $A_{p,q}Z=0$ for $p<B$ independently of $q$.
\end{lemma}
\begin{proof}
Suppress the input $Z$. For $i\ge s$ the image of $x\in\pi_{u,w}\mathcal Q_{i+1}$ in $\pi_{u,w}\mathcal L_{i+1}$ is a $d_1$-cycle. Write it as $d_1 y$ with $y\in\pi_{u+1,w}\mathcal L_i$. Subtracting the connecting image of $y$ in $\pi_{u,w}\mathcal Q_{i+1}$ leaves the image in $\pi_{u,w}\mathcal Q_i$ unchanged and makes $x$ lift one step farther. Hence the images of one-step transitions form a surjective tower. Its inverse limit injects into $\lim_i\pi_{u,w}\mathcal Q_i=0$ by the Milnor sequence for $\holim_i\mathcal Q_i=0$. Each image is therefore zero. Under the $E_1$ condition the whole tower starting at $s$ is surjective, so the same argument applies to it. For the last assertion the normalized summands have first degree at most $u-i$ by the calculation in Theorem~\ref{thm:line}.
\end{proof}

\begin{theorem}[Uniform comparison of filtrations]\label{thm:sandwich}
Suppose $X/\eta$ is homotopy $d$-connective. Set $h=u-w$, $\ell_h=\max(0,h-d)$, and
\[
 H^a(X)=\eta^a\pi_{u-a,w-a}C(X)\subseteq\pi_{u,w}C(X).
\]
For every $a\ge0$ one has
\begin{equation}\label{eq:sandwich}
 F^{a+\ell_h}\subseteq H^a(X)\subseteq F^a.
\end{equation}
In particular the two filtrations define the same topology, even if it is nonseparated. For $h=d$ they agree term by term.
\end{theorem}
\begin{proof}
By \eqref{eq:Kline} and Lemma~\ref{lem:step}, the one-step transition into $\mathcal Q_i(X_1)$ is zero on $\pi_{u,w}$ for $i\ge\ell_h$. This holds with the same bound after any shift $\Sigma^{j,j}$ of the input. For $a\ge1$ it follows inductively that
\begin{equation}\label{eq:length}
 \pi_{u,w}\mathcal Q_{i+a}(X_a)\longrightarrow
 \pi_{u,w}\mathcal Q_i(X_a)
 \quad\text{vanishes for }i\ge\ell_h .
\end{equation}
Indeed, project to $X_{a-1}$ in the triangle of Proposition~\ref{prop:pro}. After $a-1$ steps the projection vanishes, so we can lift from $\Sigma^{a-1,a-1} X_1$ and use the final step there.

The restriction of $F^{a+\ell_h}$ to $\pi_{u,w}C(X_a)$ thus vanishes. Exactness of $C$ and compatibility with sphere shifts identify the kernel of this restriction with $H^a(X)$. Conversely $P_{a-1}(X)$ is annihilated by $\eta^a$ by the proof of Proposition~\ref{prop:pro}, which gives the second inclusion. The case $a=0$ is immediate.
\end{proof}

\begin{remark}[A bound on the diagonal]\label{rem:diagbound}
For $i\ge1$ the transition from $(N,N)$ to $(i,i)$ in Proposition~\ref{prop:pro} kills both kernels and cokernels on $\pi_{u,w}$ as soon as $N\ge2i+\ell_h+2$. For the left arrow $N-i\ge i+1$ suffices by the description of its cofiber. For the right arrow $X_i\simeq C(X_i)$ by Theorem~\ref{thm:range} and nilpotence of $\eta$ on $X_i$. Its comparison fiber at $(m,i)$ is $\mathcal Q_{m+1}(X_i)$. Apply \eqref{eq:length} at the two stems $u,u-1$ through $m=\max(i,\ell_h)$ and use $\ell_{h-1}\le\ell_h$. This bound is only sufficient.
\end{remark}

Proposition~\ref{prop:diag} and Lemma~\ref{lem:strong} establish the first assertions of Theorem~\ref{thm:positive}. The common vanishing-line estimate and the geometric input prove the two sufficient ranges. The Hopf torsion calculation gives the additional obstruction for infinite inputs.

\section{Proof of Theorem D: compact spectra and real localization}\label{sec:proofD}

\subsection{Compact spectra over fields of finite virtual dimension}\label{sec:virtual}

For the results of this section assume $\operatorname{char}k\ne2$ and
\[
 c=\operatorname{vcd}_2(k)=\operatorname{cd}_2(k(\sqrt{-1}))<\infty .
\]
We retain the convention of inverting the exponential characteristic. Use $\rho=-[-1]\in\pi_{-1,-1}\mathbf1$ as in \cite{Bac}. In Milnor--Witt notation
\begin{equation}\label{eq:mwrelation}
 \eta(2-\eta\rho)=0,\qquad \rho(2-\eta\rho)=0.
\end{equation}
The first identity is the hyperbolic relation and the second follows by expanding $[(-1)^2]=[1]=0$. We write $Z/\rho$ for the cofiber of $\Sigma^{-1,-1}Z\to Z$ and put
\[
 \mathcal R Z=Z[\rho^{-1}]=\operatorname*{colim}_{j\ge0}\Sigma^{j,j}Z,
 \qquad \mathcal D Z=\fib(Z\to\mathcal R Z).
\]
On $\mathcal R Z$ the action of $\eta$ is that of $2$ after identifying the twists by $\rho$.

\subsubsection{The estimate modulo two and the real class}
\begin{lemma}\label{lem:virtualbound}
For every compact $X$ there exists an integer $B$ such that, with $Z=X/(2,\rho)$,
\begin{equation}\label{eq:rhoB}
 \pi_{p,q}(A\wedge Z)=\pi_{p,q} Z=0
 \qquad(p<B,\ \text{all }q).
\end{equation}
One can take $B=2r-c$ on the Thom generators of Proposition~\ref{prop:geom} of rank $r$.
\end{lemma}
\begin{proof}
Write $H=H\mathbb F_2$ and let $F$ be a field of virtual dimension at most $t$. We first show
\begin{equation}\label{eq:fieldrho}
 (H/\rho)^{a,b}(F)=0\qquad(a>t).
\end{equation}
In Galois cohomology the exact sequence of permutation modules for the degree-two \'etale algebra $F[x]/(x^2+1)$ has end terms $\mathbb F_2$ and middle term the functions on its two geometric points. The constant inclusion and the sum map give its two arrows. Its extension class is the character of $-1$, as is seen by lifting $1$ to the characteristic function of one point. By Shapiro's lemma the middle term has zero cohomology above $t$, including in the split case. Thus cup product with $[-1]$ is surjective into degree $a>t$ and injective out of degree $a>t$. We only use isomorphisms with source degree strictly greater than $t$.

The two maps needed in motivic cohomology are
\[
 H^{a-1,b-1}(F)\xrightarrow{\rho} H^{a,b}(F),\qquad
 H^{a,b-1}(F)\xrightarrow{\rho} H^{a+1,b}(F).
\]
The first is surjective and the second injective. For a nonzero target of the first or a nonzero source of the second, both groups of that map lie in the norm residue comparison range by the field dimension bound. Use \cite[Theorem 6.17]{Voe}, with the canonical mod-$2$ twists, and the preceding cup product calculation. Exactness gives \eqref{eq:fieldrho}.

A point of codimension $i$ on a smooth $m$-fold has residue field of virtual dimension at most $c+m-i$, by adjoining $\sqrt{-1}$ first. Since $H/\rho$ is an $H$-module, the same purity and continuity argument as in Lemma~\ref{lem:motcd} gives
\[
 (H/\rho)^{a,b}(Y)=0\qquad (a>c+2m).
\]
The reduction to a perfect field there applies as well. For $X=\Th(\xi)$ use the effective covers of $A$ as in Proposition~\ref{prop:geom}, applying $(-)\wedge X/(2,\rho)$, where the cofibers act on $X$. Taking either cofiber preserves a homotopy lower bound because the source shifts have homotopy degree zero. The resulting slice groups are sums of
\[
 (H/\rho)^{2l-p+2(m+r),\,l-q+m+r}(Y),\qquad l\ge0 .
\]
They vanish for $p<2r-c$. The covers have homotopy connectivity tending to infinity, giving the first bound of \eqref{eq:rhoB}. As in Subsection~\ref{sec:geom} the existence of some such bound is thick.

For the second bound apply Lemma~\ref{lem:step} at $s=0$ to get $\pi_{p,q}C(Z)=0$ for $p<B$. To identify the input, the $2$-completed sphere is $\eta$-complete by \cite[Theorem 5.1]{BH}. Its reduction modulo $2$ is $\mathbf1/2$, since the fiber of $2$-completion has $2$ invertible. This reasoning is unchanged after inverting $e$. The spectrum $X/\rho$ is dualizable, so tensoring with it preserves the limit computing $\eta$-completion. Therefore $Z$ is $\eta$-complete. It is homotopy-bounded below, and Theorem~\ref{thm:range} gives $Z\simeq C(Z)$.
\end{proof}

\begin{proposition}[The fiber of real localization]\label{prop:real-fiber}
Let $X$ be compact and homotopy $d$-connective. Put $D=\mathcal D X$, $R=\mathcal R X$ and choose $B$ as in Lemma~\ref{lem:virtualbound}. Then $D$ is homotopy $(d-1)$-connective and
\begin{align}
 \pi_{p,q}(D/2)&=\pi_{p,q}(A\wedge D/2)=0 &&(p<B),\label{eq:Dtwo}\\
 \eta\cdot\pi_{p,q}D&=0 &&(p+2<B).\label{eq:Deta}
\end{align}
The natural square
\begin{equation}\label{eq:real-square}
 \begin{matrix}
 X&\longrightarrow&C(X)\\
 \big\downarrow&&\big\downarrow\\
 R&\longrightarrow&R^\wedge_2
 \end{matrix}
\end{equation}
is cartesian, where the right vertical map is induced by $X\to R$.
\end{proposition}
\begin{proof}
The colimit defining $R$ preserves the lower bound $d$. For $j\ge1$ the cofiber of $X\to\Sigma^{j,j}X$ is a finite extension of $\Sigma^{i,i}(X/\rho)$ for $1\le i\le j$. Desuspend by $\Sigma^{-1,0}$ and take the filtered colimit to get $D$. After reduction modulo $2$ the shifts in the first index are $i-1\ge0$. This proves both estimates in \eqref{eq:Dtwo} by \eqref{eq:rhoB} and compactness of the spheres.

Each $z\in\pi_{p,q}D$ is killed by some $\rho^m$ since $\mathcal R D=0$. Hence $2^m\eta z=\eta^{m+1}\rho^m z=0$ by \eqref{eq:mwrelation}. Multiplication by $2$ is injective on $\pi_{p+1,q+1}D$ if $p+2<B$, by \eqref{eq:Dtwo}. This proves \eqref{eq:Deta}.

To see completeness as a spectrum, test $\holim_j\Sigma^{j,j}D$ with transition $\eta$ against any smooth proper Thom generator $T$. Writing $T^\vee$ for its dual, one has
$T^\vee\wedge D=\mathcal D(T^\vee\wedge X)$. The estimate \eqref{eq:Deta} for the compact input $T^\vee\wedge X$ has a bound possibly depending on $T$. In each bidegree the first index of the group before suspension tends to $-\infty$, so consecutive maps in the tested tower vanish eventually. Milnor's sequence gives zero in all degrees. The generators detect zero, and this limit is the fiber of $D\to D^\wedge_\eta$. Thus $D\simeq C(D)$. On $R$, the towers for $\eta$ and $2$ agree using $\rho$, giving $C(R)\simeq R^\wedge_2$ by Theorem~\ref{thm:range}. Exactness of $C$ now proves \eqref{eq:real-square}.
\end{proof}

\subsubsection{Uniform torsion at the orderings}
Let $\Omega=\operatorname{Sper}k$ be the space of orderings with the Harrison topology. It is a compact Hausdorff space with a basis of clopen sets, possibly empty. Real \'etale rigidity \cite{Bac,BacEt} identifies $\SH(k)[\rho^{-1}]$ with sheaves of spectra on $\Omega$. Here the nonempty case has characteristic zero. In this category $S^{u,w}$ is identified with the constant sphere of degree $u-w$ by the choice of $\rho$.

\begin{lemma}\label{lem:stone}
For compact $X$ there is a finite clopen partition $\Omega=\coprod_i\Omega_i$ on which $R=\mathcal R X$ is given by finite classical spectra $Y_i$. Set $G_{i,h}=\pi_h Y_i$ and $G_h=\pi_{u,w}R$ for $h=u-w$. With $\widehat{(-)}$ denoting ordinary $2$-adic completion of groups,
\begin{align}
 G_h&=\bigoplus_i C_{\rm lc}(\Omega_i,G_{i,h}),\nonumber\\
 \pi_{u,w}(R^\wedge_2)&=\widehat G_h=
 \bigoplus_i C_{\rm cts}(\Omega_i,\widehat G_{i,h}).\label{eq:stone}
\end{align}
There exists $N_h\ge0$ such that $2^{N_h}$ kills the $2$-primary torsion of both groups.
\end{lemma}
\begin{proof}
The inclusion of the $\rho$-local category preserves filtered colimits, so $R$ is compact there. On the clopen basis every cover refines to a finite disjoint partition. Sheaves on that basis are characterized by sending finite disjoint unions to products. Evaluation thus commutes with filtered colimits, and the units extended by zero from clopens form compact generators. On a clopen $U$ the sections of a constant sheaf with value $Y$ are the filtered colimit over finite clopen partitions of $U$ of the products of copies of $Y$. This formula follows by sheafifying the constant presheaf on the basis. In particular homotopy classes of maps between constant finite spectra are locally constant functions with values in the corresponding classical homotopy classes. Refining the partition makes every such map constant on each piece. Finite cofibers and retracts therefore preserve the asserted form, since idempotents of finite spectra split. This proves the first assertion by thick generation, as well as the formula for $G_h$.

Each $G_{i,h}$ is finitely generated by the classical finiteness theorem for the sphere and a finite cell induction. Take the maximum of the exponents needed for its $2$-primary torsion over all pieces, taking zero for the empty partition. In the tower $R/2^a$ the kernel terms analogous to \eqref{eq:torsionses} are pro-zero, because the transitions on them are multiplication by $2$ and such a bound holds in every fixed degree. The quotient terms have surjective transitions. Milnor's sequence thus gives the ordinary completion of $G_h$. Locally constant functions into $G_{i,h}/2^a$ lift to locally constant functions into $G_{i,h}$ by lifting their finitely many values. Taking the inverse limit gives exactly the continuous functions in \eqref{eq:stone}. The same torsion bound holds there pointwise. This argument takes sections before completion and does not interchange stalks with inverse limits.
\end{proof}

\begin{theorem}[Vanishing of the torsion systems]\label{thm:virtual}
For compact $X$, all the towers $T_a^{u,w}(X)$ of Subsection~\ref{sec:torsion} are pro-zero. The Chow and motivic Adams--Novikov spectral sequences converge strongly to
\begin{equation}\label{eq:adic}
 \pi_{u,w}C(X)\cong\pi_{u,w}(X^\wedge_\eta)
 \cong\lim_{a\ge1}\frac{\pi_{u,w}X}{\eta^a\pi_{u-a,w-a}X}.
\end{equation}
\end{theorem}
\begin{proof}
Fix $b\ge1$. Choose $a\ge b+N_h+1$ so large that $u-a+N_h+2<B$. For $x\in T_a^{u,w}(X)$ the image in $G_h$ is killed by $2^a$. Hence $\eta^{N_h}x$ lifts to $\pi_{u-a+N_h,w-a+N_h}\mathcal D X$. By \eqref{eq:Deta} one further multiplication by $\eta$ annihilates this lift. Thus the transition to $T_b^{u,w}(X)$ vanishes. Theorem~\ref{thm:nonsep} proves strong convergence. Apply \eqref{eq:torsionses} in the given and adjacent degrees and use Milnor's sequence for the last isomorphism of \eqref{eq:adic}. The first one is Theorem~\ref{thm:range}.
\end{proof}

\subsubsection{A criterion for direct sums}
The virtual dimension argument also separates two kinds of infinite sums. Only the estimates on the individual compact summands need to be uniform. No commutation of $C$ with direct sums is assumed.

\begin{theorem}[Uniform real torsion]\label{thm:sum}
Let $X=\bigoplus_{\lambda\in\Lambda}X_\lambda$ be a direct sum of compact spectra with a common homotopy lower bound $d$ and a common $B$ in \eqref{eq:rhoB}. Then the following conditions are equivalent.
\begin{enumerate}
\item The two spectral sequences of $X$ converge strongly to the homotopy of $C(X)$ in every bidegree.
\item For every $h$ there is $N_h$ such that $2^{N_h}$ annihilates the $2$-primary torsion in $\pi_h((X_\lambda)_\sigma)$ for every $\lambda$ and every ordering $\sigma$ of $k$.
\end{enumerate}
When these conditions hold, \eqref{eq:adic} remains valid. If the second fails in degree $h$, the infinite-filtration subgroup in $\pi_{u,w}C(X)$ is nonzero whenever $u-w=h$ and $u+1<B$.
\end{theorem}
\begin{proof}
Both $\mathcal R$ and $\mathcal D$ commute with direct sums, as do the bigraded homotopy groups. Therefore \eqref{eq:Dtwo} and \eqref{eq:Deta} hold for $D=\mathcal D X$ with the common bound $B$. Each $\mathcal R X_\lambda$ has its own finite partition as in Lemma~\ref{lem:stone}. The uniform real torsion hypothesis bounds the torsion of $G_h=\pi_{u,w}\mathcal R X$ by the same exponent. The proof of Theorem~\ref{thm:virtual} now gives pro-zero torsion towers. The common lower bound lets us apply Theorems~\ref{thm:range} and \ref{thm:nonsep}, proving sufficiency and the completion formula.

Suppose the real torsion exponents are unbounded in degree $h$. Each individual summand has bounded exponent, so we can choose distinct summands $\lambda_j$ and orderings $\sigma_j$ for $j\ge1$ with cyclic direct factors $\mathbb Z/2^{n_j}$ of $\pi_h((X_{\lambda_j})_{\sigma_j})$ and $n_j$ strictly increasing. Evaluation on the corresponding clopen piece is split surjective by constant functions on that piece, extended by zero. Thus we get a split quotient
\[
 G_h\twoheadrightarrow U=\bigoplus_{j\ge1}\mathbb Z/2^{n_j}.
\]
Use the same projections in every twist via $\rho$. Fix $u-w=h$ with $u+1<B$. Write $V_a$ for the image of $T_a^{u,w}(X)$ in $U$. These countable groups have transitions given by multiplication by $2$. We claim that
\begin{equation}\label{eq:squeeze}
 U[2^{a-1}]\subseteq V_a\subseteq U[2^a]\qquad(a\ge1),
\end{equation}
where $U[m]$ denotes the subgroup killed by $m$. The upper inclusion is immediate. For the other, lift an element of $U[2^{a-1}]$ by the splitting to $\pi_{u-a,w-a}\mathcal R X$. It lifts further to $x\in\pi_{u-a,w-a}X$, since the obstruction lies in $\pi_{u-a-1,w-a}D$, on which $2$ is injective by \eqref{eq:Dtwo}. Now $\eta^{a-1}x$ comes from $\pi_{u-1,w-1}D$ and is killed by $\eta$ by \eqref{eq:Deta}. Thus $x\in T_a^{u,w}(X)$, proving \eqref{eq:squeeze}.

To see that the images in $V_2$ from all $a\ge2$ are nonzero, choose in $U$ an element of order $2^{a-1}$ supported on one sufficiently large cyclic factor and apply $2^{a-2}$. Yet the intersection of these images is zero, since each fixed coordinate eventually vanishes. The tower $(V_a)$ is not Mittag--Leffler. Countability and the argument in Subsection~\ref{sec:torsion} give $\lim^1 V_a\ne0$. The levelwise surjection $T_a^{u,w}(X)\to V_a$ induces a surjection on $\lim^1$ by the cokernel description on products. Theorem~\ref{thm:nonsep} proves the last assertion and necessity.
\end{proof}

\begin{remark}[Moore spectra]
Over a formally real field in our range, any sum of copies of $\mathbf1$ satisfies Theorem~\ref{thm:sum}(2). In contrast,
\[
 X=\bigoplus_{j\ge1}\mathbf1/2^j
\]
fails strong convergence at $u=w\le-c-2$. All summands have $d=0$ and $B=-c$ by the cofiber sequences, but the real degree-zero groups are $\mathbb Z/2^j$. The same sum over a field in our range without orderings satisfies the criterion vacuously. Thus a common bound for the real torsion has content even for two-cell summands in a fixed range of cell degrees.
\end{remark}

\subsection{Real comparison in high filtration}\label{sec:high}

Keep $X,d,B,R,D$ as in Proposition~\ref{prop:real-fiber} and the notation of Lemma~\ref{lem:stone}. We compare the finite pages and the filtrations on their targets separately. The estimates below have different proofs.

\subsubsection{Comparison on finite pages}
For $0\le i<j$ let
\[
 W_{i,j}(Z)=\operatorname{cofib}\bigl(\mathcal Q_j(Z)\to\mathcal Q_i(Z)\bigr).
\]
Its successive layers are $\mathcal L_b(Z)$ for $i\le b<j$. We use two overlapping segments of the tower to control the dependence on the page number.

\begin{lemma}[Two finite segments]\label{lem:segments}
If $r\ge1$ and $s\ge r-1$, the group $E_r^{s,u+s,w}(Z)$ is naturally the image of
\begin{equation}\label{eq:segments}
 \pi_{u,w}W_{s,s+r}(Z)\longrightarrow
 \pi_{u,w}W_{s-r+1,s+1}(Z).
\end{equation}
\end{lemma}
\begin{proof}
The arrow factors through $\pi_{u,w}\mathcal L_s(Z)$. By the exact couple, the $r$-cycles on this first page are the classes whose boundary in $\pi_{u-1,w}\mathcal Q_{s+1}$ lifts from $\pi_{u-1,w}\mathcal Q_{s+r}$. Equivalently they lift to the source of \eqref{eq:segments}. The boundaries up to page $r-1$ are the images in the layer of the kernel of $\pi_{u,w}\mathcal Q_s\to\pi_{u,w}\mathcal Q_{s-r+1}$. These descriptions follow by deriving the couple $r-1$ times, which replaces its tower groups by the images of composites of $r-1$ transitions. The boundary subgroup is exactly the kernel of the map from the layer to the target of \eqref{eq:segments}, by the triangle with third term $W_{s-r+1,s}$ (interpreted as zero if $r=1$). The asserted image is the resulting quotient.
\end{proof}

\begin{proposition}[A linear range for finite pages]\label{prop:page-real}
For $r\ge2$ the map $X\to R$ gives an isomorphism
\begin{equation}\label{eq:pagebound}
 E_r^{s,u+s,w}(X)\longrightarrow E_r^{s,u+s,w}(R)
 \quad\text{if}\quad s>\max\{h-d+1,u-B+r,r-2\}.
\end{equation}
The same comparison holds on the corresponding Chow page $C_{r-1}$.
\end{proposition}
\begin{proof}
Take either segment $W=W_{i,j}$ in \eqref{eq:segments}. All layer indices $b$ satisfy $b\ge s-r+1>u+1-B$. Hence \eqref{eq:Dtwo} and the normalized degree estimate give
$\pi_{u,w}W(D/2)=\pi_{u+1,w}W(D/2)=0$, by induction on the length. In particular multiplication by $2$ is injective on $\pi_{v,w}W(D)$ for $v=u-1,u$. On the other hand $2$ annihilates each layer of $R$ since $\rho$ is invertible there and $\eta$ annihilates every layer. Thus $2^r$ kills the homotopy groups of $W(R)$. Both relevant connecting maps are zero, so exactness gives natural short exact sequences
\[
 0\longrightarrow\pi_{u,w}W(D)\longrightarrow\pi_{u,w}W(X)
 \longrightarrow\pi_{u,w}W(R)\longrightarrow0.
\]
Write $f_Z$ for \eqref{eq:segments}. By \eqref{eq:twobounds} for $D$, which has lower bound $d-1$, we have $E_2^{s,u+s,w}(D)=0$, so $f_D=0$. The sequence on sources gives surjectivity on images. If $f_X(x)$ maps to zero for $R$, it comes from the target for $D$, a group without $2$-torsion. Yet $2^r x$ comes from the source for $D$, so $2^r f_X(x)=0$. This gives injectivity. Now use \eqref{eq:page}.
\end{proof}

\subsubsection{Comparison on the targets}
\begin{theorem}\label{thm:high}
Let $N_h$ be as in Lemma~\ref{lem:stone} and $\ell_h=\max(0,h-d)$. For every
\begin{equation}\label{eq:S}
 s\ge S(u,w):=\ell_h+N_h+\max(1,u-B+3)
\end{equation}
the map of completed groups induces an isomorphism
\begin{equation}\label{eq:high}
 F^s\pi_{u,w}C(X)\xrightarrow{\ \simeq\ }F^s\pi_{u,w}C(R).
\end{equation}
The corresponding Chow filtrations are identified at $n=u-2w+s$.
\end{theorem}
\begin{proof}
For injectivity let $x$ on the left map to zero and put $a=s-\ell_h$. By \eqref{eq:sandwich}, $x=\eta^a y$ for $y\in\pi_{u-a,w-a}C(X)$. The image of $y$ in $\widehat G_h$ is killed by $2^a$. Hence $\eta^{N_h}y$ lifts to $\pi_{u-a+N_h,w-a+N_h}D$ by \eqref{eq:real-square}. Since $a\ge N_h+1$ and $u-a+N_h+2<B$, \eqref{eq:Deta} kills the lift after one further step. This proves $x=0$.

For surjectivity take $z\in\pi_{u,w}\mathcal Q_s(R)$. Its obstruction to lifting to $\pi_{u,w}\mathcal Q_s(X)$ is a class
\[
 \partial_s z\in\pi_{u-1,w}\mathcal Q_s(D).
\]
As $2$ kills $\mathcal L_s(R)$ on homotopy, $2z$ comes from $\pi_{u,w}\mathcal Q_{s+1}(R)$. The transition from $s+1$ to $s$ on the obstruction group is zero by Lemma~\ref{lem:step} and \eqref{eq:twobounds}, since $s\ge\max(h-d,u-1-B)$. Naturality gives $2\partial_s z=0$. But $\pi_{u,w}\mathcal Q_s(D/2)=0$ by \eqref{eq:Dtwo}, Lemma~\ref{lem:step} and $s>u-B$. Exactness of $\mathcal Q_s$ makes multiplication by $2$ injective on the obstruction group. Thus $z$ lifts. Passing to images in the completed groups gives surjectivity. The Chow assertion follows from \eqref{eq:targetfil}.
\end{proof}

\subsubsection{The classical groups}
For a finite classical spectrum $Y$ let $D_s^h(Y)$ denote its usual mod-$2$ Adams filtration on $\pi_h(Y^\wedge_2)=\widehat{\pi_hY}$. We use the kernel of the map from the completed input to stage $s-1$ of the $H\mathbb F_2$ resolution, with $D_0^h$ the whole group.

\begin{proposition}\label{prop:classical}
Under \eqref{eq:stone} one has for every $s\ge0$
\begin{equation}\label{eq:classical}
 F^s\pi_{u,w} C(R)=
 \bigoplus_i C_{\rm cts}(\Omega_i,D_s^h(Y_i)).
\end{equation}
The group $E_2^{s,u+s,w}(R)$ is the direct sum over $i$ of locally constant functions on $\Omega_i$ with values in the classical $\mathrm{MO}$-based $E_2^{s,h+s}(Y_i)$.
\end{proposition}
\begin{proof}
There is nothing to check when $\Omega$ is empty. Otherwise $k$ has characteristic zero. In real \'etale spectra $A[\rho^{-1}]$ is the constant algebra $\mathrm{MO}$. Indeed $A$ is pulled back from $\mathbb Q$. Both $\mathbb Q$ and $\mathbb R$ have a one-point space of orderings, and pullback between their real local categories is the identity of spectra under rigidity. Over $\mathbb R$ the localization agrees with real realization by \cite[Proposition 36]{Bac}, and \cite[Theorem B]{Ban} identifies the realized algebra. Pullback from $\mathbb Q$ to $k$ sends spectra to constant sheaves.

Consequently on $\Omega_i$ the cosimplicial terms are constant with values $\mathrm{MO}^{\wedge(j+1)}\wedge Y_i$. Taking locally constant functions on a clopen is exact on groups by the finite partition description in Lemma~\ref{lem:stone}. This computes $E_2$. Finite totalizations also give constant sheaves on these pieces, by exactness of the constant sheaf functor and the finite construction of partial totalizations. Write $P_{s-1}^{\mathrm{MO}}(Y_i)$ for their classical values. These stages are annihilated by $2^s$, by the layer argument of Proposition~\ref{prop:pro}. The maps to their homotopy groups from $\widehat G_h$ are determined by the maps from $G_h$, since $G_h\to\widehat G_h/2^s$ is onto. Indeed the target of this last map consists of locally constant functions into the finite quotients, by \eqref{eq:stone} and finite generation. On $G_h$ the stage maps are pointwise. They therefore remain pointwise after completion. For each $Y_i$ replacing $Y_i$ by $(Y_i)^\wedge_2$ does not change these stages, since $\mathrm{MO}$ annihilates the fiber on which $2$ is invertible.

Finally, Thom's additive splitting \cite{Thom} expresses $\mathrm{MO}$ as a wedge of suspensions of $H\mathbb F_2$ with just one degree-zero summand. Inclusion and projection give maps of spectra in both directions under the sphere, as can be checked on $\pi_0$. For a unital algebra $U$ write $I_U=\fib(\mathbf S\to U)$ for the fiber of the unit of classical spectra. By \cite[Proposition 2.14]{MNN} the fiber of the stage $s-1$ augmentation on a spectrum $V$ is $I_U^{\wedge s}\wedge V$, mapping to $V$ by the tensor power of the fiber inclusion. The two maps under the sphere therefore yield both inclusions between the filtration images for $\mathrm{MO}$ and $H\mathbb F_2$. This identifies the kernels and proves \eqref{eq:classical}. No algebra map in the reverse direction is required.
\end{proof}

\begin{theorem}[Eventual doubling]\label{thm:double}
Fix $(u,w)$ and set $r_{i,h}=\dim_{\mathbb Q}H_h(Y_i;\mathbb Q)$. For all sufficiently large $s$ one has
\begin{align}
 F^{s+1}\pi_{u,w} C(X)&=2F^s\pi_{u,w} C(X),\label{eq:double}\\
 E_\infty^{s,u+s,w}(X)&\cong
 \bigoplus_i C_{\rm lc}(\Omega_i,\mathbb F_2^{\,r_{i,h}}).\label{eq:rational}
\end{align}
The second isomorphism uses choices of bases. In particular the filtration is finite in this bidegree exactly when the real rational homology in degree $h$ is zero at every ordering.
\end{theorem}
\begin{proof}
On a nonempty piece put $M=\widehat G_{i,h}$, $D_s=D_s^h(Y_i)$ and $\bar M=M/M_{\rm tors}$. By applying Theorem~\ref{thm:sandwich} to $R$ and testing constant functions in \eqref{eq:classical}, one obtains
\[
 2^s M\subseteq D_s\subseteq 2^{s-\ell_h}M\quad (s\ge\ell_h),
 \qquad 2D_s\subseteq D_{s+1}.
\]
The last inclusion uses the layer annihilation by $2$. Each $D_s$ is open and closed, since it contains $2^sM$, and is a $\mathbb Z_2$-submodule. For $s\ge\ell_h+N_h$, projection to $\bar M$ is injective on $D_s$, since $2^{N_h}M$ has no torsion. Denote the projected submodule by $\bar D_s$. In $\bar M\otimes\mathbb Q_2$ the lattices
\[
 \bar M\ \subseteq\ 2^{-s}\bar D_s\ \subseteq\
 2^{-s-1}\bar D_{s+1}\ \subseteq\ 2^{-\ell_h}\bar M
\]
eventually stabilize because the outer quotient is finite. Indeed every strict increase enlarges the subgroup in the finite outer quotient. Equality of the projected lattices gives $D_{s+1}=2D_s$ for all sufficiently large $s$ by injectivity on $D_s$. These subgroups are free of rank $r_{i,h}$ by rational stable homotopy theory. There are finitely many pieces, so a common index works. The argument does not assert stabilization at the explicit comparison threshold \eqref{eq:S}.

Multiplication by $2$ on the torsion-free lattices is a homeomorphism onto its image. Reduction to the finite quotient $D_s/2D_s$ is onto on continuous functions by lifting finitely many values. Now use \eqref{eq:classical}, Theorem~\ref{thm:high} and strong convergence from Theorem~\ref{thm:virtual}. If all the ranks vanish, the high subgroups themselves vanish. If any rank is positive, the corresponding constant functions give nonzero classes at every sufficiently large filtration.
\end{proof}

\subsubsection{A single comparison range for all pages}
We first remove the page dependence in \eqref{eq:pagebound} by a finiteness argument. Subsection~\ref{sec:effective} then provides an explicit bound. The following argument uses the $\mathrm{MO}$ resolution itself. Equality of two filtrations on the target alone would give no information about lengths of differentials.

\begin{lemma}\label{lem:classical-stationary}
For every $h$ there is $q_h\ge2$ such that in the spectral sequence of $R$ all differentials entering or leaving stem $h=u-w$ vanish on pages $r\ge q_h$, simultaneously for all $s$ and $w$.
\end{lemma}
\begin{proof}
For $\Omega=\varnothing$ the claim is immediate. Otherwise work on a nonempty piece with finite spectrum $Y=Y_i$. The classical $\mathrm{MO}$ resolution computes the pages there by exactness of locally constant functions and induction on the page. Denote the classical normalized cochain groups in internal degree $t$ by $N_t^\bullet(Y)$. Since $2$ kills the terms after smashing with $\mathrm{MO}$, the Moore cofiber sequence gives a short exact sequence of complexes
\[
 0\longrightarrow N_t^\bullet(Y)\longrightarrow N_t^\bullet(Y/2)
 \longrightarrow N_{t-1}^\bullet(Y)\longrightarrow0.
\]
Here normalization is exact. The connecting homomorphism
$E_2^{s,t-1}(Y)\to E_2^{s+1,t}(Y)$ is multiplication by a fixed class
$\beta\in E_2^{1,1}(\mathbf S)$. Indeed take the connecting image of the unit for the classical sphere $\mathbf S$. A lift of its unit cochain to the Moore term, multiplied by a cocycle for $Y$ via the Alexander--Whitney pairing, lifts that cocycle in the displayed sequence. The Leibniz rule computes the boundary as the product with $\beta$. The class acts on all pages since it has no incoming higher differential and its outgoing targets have negative stem. The latter vanish already on the first page by connectivity of $\mathrm{MO}$ and of the reduced factors, each of which is at least $1$-connective.

In the real category $R/\eta$ identifies with $R/2$. Apply \eqref{eq:Kline} to $R$ and restrict the resulting vanishing to each piece, using constant functions. This gives
$E_2^{j,h+j}(Y/2)=0$ for $j>h-d$.
Consequently multiplication by $\beta$ from filtration $s$ to $s+1$ in stem $h$ is onto for $s+1>h-d$. Each group on this page is finite dimensional over $\mathbb F_2$, since $\mathrm{MO}$ is connective of finite type by Thom's splitting and $Y$ is finite. Thus
\[
 \bigoplus_{s\ge0} E_2^{s,h+s}(Y)
\]
is a finitely generated module over $\mathbb F_2[\beta]$, where the variable acts by the indicated product.

The subgroups of accumulated boundaries pulled back to this second page form an ascending chain of submodules. Indeed the differentials commute with the action of $\beta$ and the cycle and boundary subgroups are stable under it, inductively on the page. Noetherianity makes the chain stationary, so sufficiently late incoming differentials vanish in the entire stem. Apply this also to stem $h-1$ to control outgoing differentials. Taking the maximum over the finitely many pieces and applying locally constant functions proves the assertion.
\end{proof}

\begin{theorem}[Uniform comparison and stationarity]\label{thm:allpages}
Fix $(u,w)$. With $q_h$ as above put
\[
 L(u,w)=\max\{S(u,w),h-d+2,u-B+q_h+1,q_h-1\}.
\]
For $s\ge L(u,w)$ the map $X\to R$ induces isomorphisms at $(s,u+s,w)$ on every Adams page $r\ge2$, including the infinite page. In this range the terms have stabilized by page $q_h$. For all $s\ge0$ simultaneously, a sufficient page of stabilization for $X$ is
\[
 \max\{q_h,q_{h-1},L(u,w),L(u-1,w)\}.
\]
The Chow assertions follow by shifting the page number by one.
\end{theorem}
\begin{proof}
For $s\ge L(u,w)$ use \eqref{eq:pagebound} up to and including $q_h$. The comparison at infinity is an isomorphism by Theorem~\ref{thm:high} in filtrations $s,s+1$ and strong convergence. For $R$ this convergence also follows directly from \eqref{eq:stone} and Theorem~\ref{thm:nonsep}, since $\eta$ acts as $2$ up to the twist and the torsion exponents are bounded in each stem.

On page $q_h$ the map is injective and all later boundaries at this entry of $R$ vanish. Every later boundary of $X$, viewed in the $q_h$ page, thus vanishes by naturality. Its infinite page is now the subgroup of permanent cycles in that page. It maps onto the entire $q_h$ entry of $R$ by the comparison at infinity. Injectivity forces this subgroup to be the entire entry of $X$. This proves the first assertion without taking a limit of the ranges in \eqref{eq:pagebound}.

For $s<L(u,w)$ a differential of length $r\ge L(u,w)$ has no incoming source. An outgoing differential of length $r\ge L(u-1,w)$ lands in the high range of stem $h-1$ and is zero for $r\ge q_{h-1}$. These bounds and the first assertion give the stated common page.
\end{proof}

\subsubsection{Effective stabilization in the bottom stem}

\begin{proposition}\label{prop:bottompage}
Suppose $h=d$ and $u+1<B$. Write $M_i=\pi_dY_i$ for nonempty pieces of the real partition. For every $s\ge2$ and $r\ge2$, put $m=\min(s,r-1)$. Then
\begin{equation}\label{eq:bottompage}
 E_r^{s,u+s,w}(X)\cong
 \bigoplus_i C_{\rm lc}\bigl(\Omega_i,2^mM_i/2^{m+1}M_i\bigr).
\end{equation}
In this range page $\max(2,N_d+1)$ suffices for stabilization, with $N_d$ as in Lemma~\ref{lem:stone}.
\end{proposition}
\begin{proof}
For $2\le r\le s+1$ the hypotheses imply \eqref{eq:pagebound}. For $r>s+1$ no incoming differential is possible, and all outgoing targets are zero even on the first page by the lower bound. Indeed each normalized summand in stem $h'$ has coefficient in homotopy degree at most $h'$. The same applies to $R$. We may therefore compute in the real resolution for all these pages.

Each $Y_i$ is $d$-connective by the lower bound on $R$ and the constant sections in \eqref{eq:stone}. Write $Y=Y_i$ and $J=\fib(\mathbf S\to\mathrm{MO})$ in classical spectra. The spectrum $J$ is connective with $\pi_0J=2\mathbb Z\subset\mathbb Z$. Indeed the unit is reduction modulo two in degree zero and $\pi_1\mathrm{MO}=0$ since every closed one-manifold bounds. By \cite[Proposition 2.14]{MNN} the uncompleted fibers are $J^{\wedge b}\wedge Y$ with transitions induced by $J\to\mathbf S$. Taking cofibers between two fibers gives the same finite segments as for the completed input, since both compute the fiber between the two partial totalizations. All uncompleted fibers are $d$-connective. Their degree-$d$ groups identify with $M_i$ using the generator $2$ of $\pi_0J$ and the tensor product formula in the lowest degree. Each transition becomes multiplication by $2$.

Thus for $0\le a<b$ the group $\pi_d W_{a,b}(Y)$ in the classical tower is $M_i/2^{b-a}M_i$. For $r\le s+1$ the map of Lemma~\ref{lem:segments} is multiplication by $2^{r-1}$ between copies of $M_i/2^rM_i$. Taking its image gives \eqref{eq:bottompage}. For $r>s+1$ the group has already stabilized. Once $m\ge N_d$, multiplication by $2$ induces isomorphisms on consecutive quotients. More explicitly, on bottom classes the passage from $r$ to $r+1$ for $r\le s$ is the quotient map sending $2^{r-1}x$ to $2^r x$, by the segment formula. Thus no more boundaries occur for $r\ge N_d+1$. Taking locally constant functions on each piece preserves these calculations.
\end{proof}

\begin{corollary}[Moore differentials of arbitrary length]\label{cor:moore}
Suppose $k$ is formally real with $c=\operatorname{vcd}_2(k)<\infty$. Let $j\ge2$, $X=\mathbf1/2^j$ and $u=w\le-c-2$. In every filtration $s\ge j$ the differential
\[
 d_j:E_j^{s-j,u+s-j+1,w}(X)\longrightarrow
 E_j^{s,u+s,w}(X)\cong C_{\rm lc}(\Omega,\mathbb F_2)
\]
is onto and nonzero. On the Chow side this is a $d_{j-1}^C$. The first common stable Adams page on this diagonal in filtrations $s\ge2$ is $j+1$.
\end{corollary}
\begin{proof}
We have $B=-c$, $d=0$ and $M=\mathbb Z/2^j$ on the entire space of orderings. At $s\ge j$ the quotient in \eqref{eq:bottompage} is $\mathbb F_2$ on page $j$ and zero on page $j+1$. There are no outgoing differentials, so the entire group must be hit. The space of orderings is nonempty. The upper bound on the stable page follows from Proposition~\ref{prop:bottompage}.
\end{proof}

In particular the common page of Theorem~\ref{thm:allpages} cannot be bounded in terms of $d,B,u,w$ and the number of cells alone. These examples keep all those data fixed. The same exponents that delay stabilization here obstruct separatedness for the direct sum in Theorem~\ref{thm:sum}.

\subsection{The sphere on the diagonal and arithmetic examples}\label{sec:diagonal}

In this subsection take $\operatorname{char} k=0$ and $c=\operatorname{vcd}_2(k)<\infty$. Write $I$ for the fundamental ideal in $W(k)$, with $I^j=W(k)$ for $j\le0$. Regard $I^j$, $j\ge1$, also as a subgroup of $\operatorname{GW}(k)$ via its rank-zero copy. Put $K_j^M(k)=0$ for $j<0$.

\begin{theorem}[The Milnor--Witt diagonal]\label{thm:bottom}
For the sphere, all terms with $u=w$ survive from the second Adams page. More precisely,
\begin{equation}\label{eq:bottom}
 C_1^{s-w,w,w}(\mathbf1)=E_2^{s,w+s,w}(\mathbf1)
 \cong E_\infty^{s,w+s,w}(\mathbf1)
 \cong
 \begin{cases}
 K_{-w}^M(k),&s=0,\\
 K_{s-w}^M(k)/2,&s\ge1 .
 \end{cases}
\end{equation}
The equalities of pages here mean the natural reindexing and the absence of all higher differentials on these entries. In particular
\begin{align}
 \pi_{0,0}C(\mathbf1)&\cong\lim_{a\ge1}\operatorname{GW}(k)/I^a,\label{eq:GW}\\
 F^s\pi_{0,0}C(\mathbf1)&=\ker\bigl(\pi_{0,0}C(\mathbf1)\to
       \operatorname{GW}(k)/I^s\bigr)\qquad(s\ge1).\nonumber
\end{align}
\end{theorem}
\begin{proof}
First compute the associated graded on the target. For $w$ fixed put $M_w=\pi_{w,w}\mathbf1=K_{-w}^{MW}(k)$ and $J_w^s=\eta^s M_{w-s}$ by Morel's theorem \cite{Mor,RSsurvey}. The pullback description of Milnor--Witt theory \cite{GSZ} uses the maps to $K^M_j$ and $I^j$ over $K^M_j/2\simeq I^j/I^{j+1}$ \cite{OVV}. In negative indices only the Witt component remains. Multiplication by $\eta$ kills the Milnor component and includes the Witt component into the preceding power. In particular
\[
 M_w/J_w^1=K_{-w}^M(k),\qquad
 J_w^s\simeq I^{s-w}\quad(s\ge1),
\]
with consecutive inclusions the ordinary ones. The quotient towers of \eqref{eq:adic} are surjective. Thus the associated graded of their limit, filtered by kernels of projection, is $J_w^s/J_w^{s+1}$. These kernels are exactly $F^s$: by Theorem~\ref{thm:sandwich} for $d=h=0$ they are the images of $\eta^s$ on the completion, since $C(\mathbf1/\eta^s)=\mathbf1/\eta^s$ and the quotient embeds into its cofiber group by \eqref{eq:torsionses}. This proves \eqref{eq:GW} and gives the last groups of \eqref{eq:bottom} by strong convergence.

We check the maps from cycles to these groups. In the normalized complex for $(s,w+s,w)$ every one of the $s$ reduced factors has half-degree at least one. A total half-degree $j$ in these factors leaves the coefficient in $\pi_{w+s-2j,w-j}A$, of homotopy degree $s-j$. Connectivity forces $j=s$. Also $\pi_{v,v} A=K^M_{-v}(k)$ via $A\to s_0A=H\mathbb Z$, since $f_1A$ is homotopy $1$-connective. Thus
\[
 E_1^{s,w+s,w}(\mathbf1)=K^M_{s-w}(k)\,[b_1|\cdots|b_1].
\]
The empty bar is used at $s=0$. Every outgoing differential has zero target by the same connectivity estimate in degree $u-w=-1$. The $s=0$ term is realized by the unit on $K^{MW}_{-w}\to K^M_{-w}$, which is the usual quotient by $\eta$ since the unit to motivic cohomology carries symbols to symbols.

At $(s,t,w)=(1,2,1)$ the first page is cyclic generated by $[b_1]$ and its second page is killed by $2$ by \eqref{eq:2line}. The target graded group is $W/I=\mathbb F_2$, generated by the image of $\eta$. Therefore $[b_1]$ detects $\eta$. For $s\ge1$ put $j=s-w$. The second page in \eqref{eq:bottom} is a quotient of $K^M_j/2$ by \eqref{eq:2line}. The map to it takes a symbol to its filtration-zero class times $[b_1]^s$. Indeed the Alexander--Whitney product concatenates the $s$ degree-one bars and the scalar is the image under the unit in the coefficient slot. Equivalently one may lift the scalar to a sphere class and use naturality in the input. All other normalized monomials vanish by the degree calculation.

The composite from $K^M_j/2$ to the second page and then to the target graded group sends a symbol to the class of $\eta^s$ times any Milnor--Witt lift, by the product comparison of Subsection~\ref{sec:fil}. This is precisely the isomorphism to $I^j/I^{j+1}$ of the Milnor conjecture, with immaterial signs modulo two. For $j<0$ both groups vanish. Thus both surjections in the composite are isomorphisms, excluding incoming higher differentials as well. This argument identifies the maps even when the groups are infinite.
\end{proof}

\begin{corollary}[Signatures]\label{cor:sig}
The completed total signature restricts to an isomorphism
\begin{equation}\label{eq:signature}
 F^s\pi_{0,0}C(\mathbf1)\ \xrightarrow{\ \simeq\ }\
 2^s C_{\rm cts}(\Omega,\mathbb Z_2)\qquad(s\ge c+1).
\end{equation}
\end{corollary}
\begin{proof}
The localization $\operatorname{GW}(k)\to C_{\rm lc}(\Omega,\mathbb Z)$ is total signature. At each real closure a positive element is a square and a negative one is $-1$ times a square. The images of $\langle1\rangle$ and $\langle-1\rangle=1-\eta\rho$ are $1,-1$ by \eqref{eq:mwrelation}. This determines the map on forms. Each $I^s$ has signatures divisible by $2^s$, so the map extends to \eqref{eq:GW} and agrees there with the map to $\pi_{0,0}C(\mathcal R\mathbf1)$ by density and the filtration comparison. By Theorems~\ref{thm:sandwich} and \ref{thm:high} the assertion holds for all sufficiently large $s$, since $h=d=0$ and $\eta$ corresponds to $2$ on the real group.

On the positive filtration quotients of \eqref{eq:GW}, multiplication by $2$ is the map $I^s/I^{s+1}\to I^{s+1}/I^{s+2}$ induced by the form $\langle1,1\rangle$. Under the Milnor isomorphism it is cup product with $[-1]$. It is an isomorphism for $s>c$ by the Galois cohomology calculation of Lemma~\ref{lem:virtualbound}. On the signature side doubling is an isomorphism of successive graded groups at every step. Descending from a sufficiently high index first gives isomorphisms on the graded groups down to $c+1$, and the short exact sequences of consecutive filtration groups then give \eqref{eq:signature} by finite descending induction.
\end{proof}

\begin{remark}[Two test fields and the remaining stems]
For a real closed field $c=0$ and the rank and signature identify $\operatorname{GW}(k)$ with $\mathbb Z\times_{\mathbb F_2}\mathbb Z$. Hence
\[
 \pi_{0,0}C(\mathbf1)=\mathbb Z\times_{\mathbb F_2}\mathbb Z_2,
 \qquad F^s=0\times 2^s\mathbb Z_2\quad(s\ge1).
\]
The filtration is separated and has a nonzero quotient in every positive degree. The map from the original sphere is not an isomorphism on this group. The distinction between infinite length and a nonzero intersection is essential here. For a number field with $r_1$ real embeddings, $c=2$ by the global field dimension theorem \cite[Chapter II]{Ser}. Formula \eqref{eq:signature} gives $F^s\cong (2^s\mathbb Z_2)^{r_1}$ for $s\ge3$, including zero for totally imaginary fields. More generally the real image of the sphere is the classical sphere at every ordering, so Theorem~\ref{thm:double} gives finite filtration for $u-w\ne0$. At $u=w$ infinite filtration length occurs precisely when there is an ordering. In every case the intersection of the filtration subgroups is zero.
\end{remark}

\subsection{Infinite attachments and reduced real torsion}\label{sec:attached}

Let $\operatorname{char} k\ne2$ and $\operatorname{vcd}_2(k)<\infty$ as in Subsection~\ref{sec:virtual}. In this subsection $X$ need only be homotopy-bounded below and satisfy
\begin{equation}\label{eq:generalB}
 \pi_{p,q}\bigl(X/(2,\rho)\bigr)=0\qquad(p<B,\ \text{all }q)
\end{equation}
for some integer $B$. For example, take any filtered homotopy colimit of compact inputs with uniform lower bounds $d,B$ as in Lemma~\ref{lem:virtualbound}. This includes arbitrary cellular attachments in a fixed lower range of both cell indices $p-q$ and $p$. Indeed a cell $S^{p,q}$ has bounds $p-q$ and $p-c$, and extensions and filtered homotopy colimits preserve common bounds. The inclusions of the cells need not split.

\subsubsection{The homotopy groups at real localization}
Set $R=\mathcal R X$, $D=\mathcal D X$. For $h=u-w$ let
\[
 G_h=\pi_{u,w}R,\qquad P_h=G_h[2^\infty],\qquad
 V_h=(P_h)_{\rm div},\qquad A_h=P_h/V_h .
\]
Here $V_h$ is the largest divisible subgroup and $A_h$ is reduced. We identify twists using $\rho$ and use global groups, without a finite partition hypothesis on $R$. Give $A_h$ the topology of the subgroups $2^nA_h$, and all its subgroups the induced topology.

Fix $u,w$ and choose $m\ge2$ with $u-m+2<B$. For $g\in P_h$ choose a lift $x\in\pi_{u-m,w-m}X$ and set
\begin{equation}\label{eq:attachK}
 \phi_m(g)=\eta^m x,\qquad
 K_m=\ker\bigl(\phi_m:P_h\longrightarrow\pi_{u,w}X\bigr),\qquad
 \bar K_m=\operatorname{im}(K_m\to A_h).
\end{equation}
The lift exists and the value is well defined. Indeed the proof of Proposition~\ref{prop:real-fiber} gives
\[
 \pi_{p,q}(D/2)=0\quad(p<B),\qquad
 \eta\pi_{p,q}D=0\quad(p+2<B)
\]
using just \eqref{eq:generalB}. The obstruction is $2$-power torsion in a group $\pi_{u-m-1,w-m}D$ without $2$-torsion. A difference of lifts comes from $D$ and is killed by $\eta$. The recipe is additive and $K_m\subseteq P_h[2^m]$ by restriction to $R$.

\begin{lemma}\label{lem:attach}
After dropping the first $m-1$ levels the tower $T^{u,w}$ of Subsection~\ref{sec:torsion} maps onto
\[
 B_n=\{g\in P_h:2^n g\in K_m\},\qquad n\ge0,
 \qquad B_{n+1}\xrightarrow{2}B_n .
\]
The kernel has zero one-step transitions. In particular these towers are pro-isomorphic.
\end{lemma}
\begin{proof}
At level $m+n$ project the class to $G_h$. It belongs to $P_h$ and $\phi_m(2^ng)=0$. Conversely every such $g$ lifts in degree $(u-m-n,w-m-n)$ by the preceding argument. Applying $\eta^n$ to this lift gives a lift of $2^ng$, so applying $\eta^{m+n}$ gives zero. The kernel comes from $D$ in the indicated low degree. The estimate for the action of $\eta$ proves the assertion.
\end{proof}

\subsubsection{A completeness criterion}
For any inverse sequence $H$ call the two conditions in \eqref{eq:strongtest} the convergence conditions for $H$. They are invariant under pro-isomorphism. For $\lim^1$ this follows by cofinal reindexing and interleaving as in Proposition~\ref{prop:pro}. For $I=J$, any representative of a pro-map at a fixed target level sends elements admitting arbitrarily long lifts to elements with the same property. This follows by comparison with a representative at each later target level sufficiently far out in the source. It also sends compatible lifts to compatible lifts. Factoring a transition through an inverse pro-map proves invariance.

The convergence conditions for all the $T^{u,w}$ are equivalent to strong convergence in all bidegrees. Indeed, in \eqref{eq:torsionses} the left tower is surjective, so the two right towers have equal $\lim^1$. The inverse image description of the finite-stage images in Subsection~\ref{sec:torsion} holds also for the images of inverse limits, since the left tower is surjective and its $\lim^1$ vanishes. Apply Proposition~\ref{prop:pro} and Lemma~\ref{lem:strong}.

\begin{theorem}[Criterion with arbitrary attachments]\label{thm:attached}
Under \eqref{eq:generalB} and the homotopy lower bound, strong convergence of both spectral sequences to $C(X)$ in every bidegree is equivalent to the following conditions.
\begin{enumerate}
\item For every $h$, $\bigcap_{j\ge0}2^jA_h=0$ and $A_h[2]$ is complete in the induced topology.
\item In every bidegree $\bar K_m$ is closed in $A_h$, for one admissible $m$ in \eqref{eq:attachK}, equivalently for every such $m$.
\end{enumerate}
If $A_h[2]$ is countable for every $h$, this reduces to bounded exponent of each $A_h$. The exponent may depend on $h$.
\end{theorem}
\begin{proof}
Fix a bidegree and suppress $h$. In $B_n$ the images from $n+j$ are precisely $B_n\cap 2^j P$. The image of the inverse limit is $B_n\cap V$. Indeed a compatible string of roots generates a divisible $2$-primary subgroup, and any element of $V$ has such a string inside $V$. Thus $I=J$ at all levels is equivalent to $\bigcap_j 2^jP=V$, since $\bigcup_n B_n=P$. As $V\subseteq2^jP$ for every $j$, the latter condition says exactly that $A$ is Hausdorff.

The kernel of $B_n\to A$ is $B_n\cap V$, with surjective transitions. Its image is
\[
 U_n=\{a\in A:2^na\in\bar K_m\}.
\]
Indeed a lift may be adjusted by a $2^n$-th root in $V$ of the discrepancy in $V$. We have $\lim^1 B_n=\lim^1 U_n$, and the images at level $n$ are $U_n\cap 2^j A$ from level $n+j$. Assume henceforth that $A$ is Hausdorff.

For a tower with zero intersection of the images at each level, vanishing of $\lim^1$ is equivalent to completeness at every level for the topology of those images. Here is a direct proof. Write $f_{n,l}$ for the transitions. If all levels are complete, the convergent sums $x_n=\sum_{l\ge n}f_{n,l}y_l$ solve the difference equations for any sequence $y$. Conversely a coherent family of residue classes at level $n$ can be represented by partial sums of this form. To do so, choose the initial term and lift each successive difference from the appropriate later level. A solution of the difference equations represents the prescribed family by telescoping. This proves the equivalence.

Necessity follows because $U_0=\bar K_m$ is then complete and hence closed, while $A[2]$ is a closed subgroup of the complete group $U_1$. For sufficiency, completeness of $A[2]$ implies completeness of every $A[2^b]$ in the induced topology. Induct on $b$. Given a Cauchy sequence $x_i$ killed by $2^b$, the elements $2x_i$ converge in $A[2^{b-1}]$ to $y$. The open subgroup $2A$ is closed, so $y=2x$ with $x\in A[2^b]$. Choose $z_i\to0$ with $2z_i=2x_i-y$, by taking roots in $2^jA$ whenever the difference lies in $2^{j+1}A$ and letting $j$ tend to infinity. Then $x_i-x-z_i$ is Cauchy in $A[2]$, proving the induction. Each $U_n$ is closed in $A[2^{m+n}]$ by the second condition. Thus every $U_n$ is complete. Lemma~\ref{lem:attach} gives the claim, including independence of the choice of $m$.

Finally a countable complete Hausdorff group with this countable neighborhood basis is discrete by the Baire category theorem, applied to the complete translation-invariant metric defined by the basis. Thus $A[2]\cap 2^jA=0$ for some $j$. A nonzero $2$-primary group has a nonzero element of order two, so $2^jA=0$. Conversely bounded exponent makes all the induced topologies discrete.
\end{proof}

\begin{corollary}[The difference between two completions]\label{cor:divisible}
Under the strong convergence conditions of Theorem~\ref{thm:attached} there is an exact sequence
\[
 0\to\lim_a\frac{\pi_{u,w}X}{\eta^a\pi_{u-a,w-a}X}\to
 \pi_{u,w}C(X)\to\lim_a T_a^{u-1,w}(X)\to 0
\]
in which the last term vanishes exactly when $V_{u-1-w}=0$.
\end{corollary}
\begin{proof}
Use Milnor's sequence, vanishing of the relevant $\lim^1$ and \eqref{eq:torsionses}. Lemma~\ref{lem:attach} identifies the last term with $\lim B_n$ for the shifted bidegree. Its image in $B_n$ is $B_n\cap V_{u-1-w}$. These images exhaust the divisible subgroup as $n$ increases.
\end{proof}

\begin{remark}[A telescope of Moore spectra]\label{ex:prufer}
Let $k$ have at least one ordering and put
\[
 X=\operatorname{cofib}(\mathbf1\longrightarrow\mathbf1[1/2])
   \simeq\operatorname*{colim}_{j\ge1}\mathbf1/2^j .
\]
Use the maps of cofibers induced by the identity on the source of $2^j$ and multiplication by two on its target. The telescope is connective with $B=-c$. On the real side its degree-zero group is
$C_{\rm lc}(\Omega,\mathbb Z[1/2]/\mathbb Z)$, which is divisible by lifting the finitely many values. In degree one the group is zero, and in degrees $h>1$ it consists of locally constant functions with values in the $2$-primary subgroup of $\pi_{h-1}\mathbf S$, by the cofiber sequence and classical finiteness. Negative groups vanish. Thus each reduced torsion group has bounded exponent. Strong convergence follows, although the group in degree zero has elements of arbitrarily large order. In bidegree $(1,0)$ the last term of Corollary~\ref{cor:divisible} is nonzero. Even the constant functions supply a copy of $\mathbb Z_2$ in this term, by using the compatible roots in the tower $(\mathbb Z[1/2]/\mathbb Z)[2^n]\subset B_n$. Compare the failure of convergence for the direct sum of the same Moore spectra in Subsection~\ref{sec:virtual}.
\end{remark}

\subsection{An effective bound on lengths of differentials}\label{sec:effective}

We return to the compact inputs of Subsection~\ref{sec:high}. We give a second proof of Lemma~\ref{lem:classical-stationary} with an explicit page. We also obtain a sufficient starting filtration for doubling. The estimates use the exponents of the real homotopy groups and allow arbitrary attaching maps. Throughout, $2^{N_h}$ kills the $2$-primary torsion of every $\pi_h Y_i$, with $N_h=0$ allowed in the absence of that torsion. Set
\[
 n_h=\max(0,h-d),\qquad b_h=N_h+4n_h .
\]

\subsubsection{Torsion in the classical Adams tower}
Let $J=\fib(\mathbf S\to\mathrm{MO})$ as in Proposition~\ref{prop:bottompage}. Choose $\lambda:\mathbf S\to J$ lifting $2$ and let $U=\operatorname{cofib}(\lambda)$. Write $T_s(Y)=J^{\wedge s}\wedge Y$ for the uncompleted Adams tower in this subsection only.

\begin{lemma}\label{lem:power}
The spectrum $U$ is $1$-connective and $8\,\mathrm{id}_U=0$. If $Y$ is a $d$-connective finite classical spectrum and $2^{N_h}$ kills the $2$-primary torsion in $\pi_hY$, then the $2$-primary torsion in every $\pi_hT_s(Y)$ is killed by $2^{N_h+3n_h}$.
\end{lemma}
\begin{proof}
The isomorphism on $\pi_0$ for $\lambda$ proves the connectivity. The cofiber sequence
\[
 U\longrightarrow\mathbf S/2\longrightarrow\mathrm{MO}
\]
is the octahedron for the factorization of $2$. The middle term is killed by four by the two-step cofiber argument of Corollary~\ref{cor:torsion}. The right term is killed by two, since it is a unital ring spectrum with $\pi_0=\mathbb F_2$. Thus multiplication by four on $U$ factors through $\Omega\mathrm{MO}$, and multiplication by eight is null.

Filter the $s$-fold smash of $\lambda$ by the number of copies of $J$ in the cube with vertices built from $\mathbf S$ and $J$. After smashing with $Y$ the initial term is $Y$, and the $i$th successive cofiber is a sum of $\binom{s}{i}$ copies of $U^{\wedge i}\wedge Y$. This follows by taking the total cofiber on each new $i$-face. For $i>0$ these terms are killed by eight and are $(d+i)$-connective. In passing across such a cofiber the kernel on $\pi_h$ is also killed by eight, as it comes from $\pi_{h+1}$ of that cofiber. Consequently an element of $2$-power order in the image lifts to one of $2$-power order, since a power of two applied to a lift is in the kernel. For $i\le n_h$ each step therefore costs at most a factor of eight, and for $i>n_h$ the map on $\pi_h$ is onto with bounded $2$-primary kernel, costing nothing. This proves the claimed bound.
\end{proof}

\begin{lemma}\label{lem:deep}
For a $d$-connective classical spectrum $V$ of finite type with finitely generated homotopy groups,
\[
 \operatorname{im}\bigl(\pi_h T_l(V)\to\pi_hV\bigr)
 \subseteq 2^{l-n_h}\pi_h V\qquad(l\ge n_h).
\]
\end{lemma}
\begin{proof}
Work over $\mathbb R$ and send $V$ to the $\rho$-local motivic category by tensoring the localized unit with $V$. This preserves the lower bound by a connective cell presentation, since the $\rho$-local unit is connective. The ordinary $\mathrm{MO}$ tower is the resulting tower by the identification of Subsection~\ref{sec:high}. Its completed target is $V^\wedge_2$, and the image from $T_l(V)$ lies in $F^l$ after completion by naturality of the augmentation. Theorem~\ref{thm:sandwich} bounds this subgroup by $2^{l-n_h}\pi_h(V^\wedge_2)$. Finite generation in adjacent degrees identifies the completed group with ordinary completion as in Lemma~\ref{lem:stone}. Reduction modulo any power of two is unchanged by completion, proving the assertion before completion. The hypotheses apply in particular to $T_s(Y)$ by connectivity, finite type of $\mathrm{MO}$ and finite generation for finite spectra.
\end{proof}

\begin{theorem}[Effective stationarity]\label{thm:effective}
For $\mathcal R X$ every nonzero differential entering stem $h$ has length at most $b_h$. Consequently one may use
\begin{equation}\label{eq:qeff}
 q_h=\max\{2,1+b_h,1+b_{h-1}\}
\end{equation}
in Theorem~\ref{thm:allpages}. Substituting these integers in that theorem gives a bound for $X$ in all filtrations of each bidegree.
\end{theorem}
\begin{proof}
Work on one piece and write $Y=Y_i$. Inverting two makes $J\to\mathbf S$ an equivalence, so the kernel of $\pi_hT_s(Y)\to\pi_hY$ is $2$-primary torsion. For $l\ge b_h$ consider an element in this kernel that comes from $\pi_hT_{s+l}(Y)$. By Lemma~\ref{lem:deep} it is $2^{l-n_h}z$ in $\pi_hT_s(Y)$. Necessarily $z$ is also $2$-primary torsion. Since $l-n_h\ge N_h+3n_h$, Lemma~\ref{lem:power} makes the element zero.

For a putative incoming differential of length $r$ into filtration $a$ we have $a\ge r$. The boundary of a representative in the source layer lifts to $y\in\pi_hT_a(Y)$ by the cycle criterion in the exact couple. Its projection to $T_{a-r}(Y)$ is zero. Its image in $T_{a-r+1}(Y)$ thus belongs to the kernel just considered, and has come down $r-1$ steps. If $r-1\ge b_h$, the image is zero. The layer class of $y$ is then already an earlier boundary by the boundary description in Lemma~\ref{lem:segments}. The uncompleted fibers compute the same finite segments, so the argument applies to the spectral sequence in question. Take locally constant functions and use the incoming estimate in stem $h-1$ for outgoing differentials. This gives \eqref{eq:qeff}.
\end{proof}

At $h=d$ the incoming bound is $N_d$ and is attained by the Moore spectra of Corollary~\ref{cor:moore}. No optimality is asserted for the coefficient four in higher degrees.

\subsubsection{When doubling begins}
Let
\[
 p_h(r)=\max\{0,h-d+2\}+\sum_{j=2}^{r-1}(j+1).
\]
\begin{corollary}\label{cor:double-effective}
One has $F^{s+1}\pi_{u,w}C(X)=2F^s\pi_{u,w}C(X)$ for
\[
 s\ge\max\{S(u,w),p_h(q_h)\}
\]
with $S$ from \eqref{eq:S} and $q_h$ from \eqref{eq:qeff}.
\end{corollary}
\begin{proof}
On a classical piece use $\beta$ from Lemma~\ref{lem:classical-stationary}. In the sphere resolution it detects $2$. Indeed the degree-one filtration quotient in stem zero is $\mathbb F_2$ by the classical calculation in Proposition~\ref{prop:bottompage}, and the connecting map onto it on page two is surjective by \eqref{eq:Kline}. The unit multiple is consequently its generator. Thus multiplication by $\beta$ acts on the associated graded as multiplication by two with one filtration shift.

Multiplication by $\beta$ from filtration $s$ to $s+1$ in stem $h$ is an isomorphism on $E_2$ for $s\ge p_h(2)$. In the short exact sequence of complexes used in Lemma~\ref{lem:classical-stationary}, the two possible obstruction groups for $Y/2$ have indices $(s,h+s+1)$ and $(s+1,h+s+1)$, and both vanish by \eqref{eq:Kline}. Inductively the same is true on $E_r$ for $s\ge p_h(r)$. On page $j$ the incoming source shifts to $(s-j,h+1)$ and the outgoing target to $(s+j,h-1)$ in filtration and stem. The increase by $j+1$ suffices for all three terms. The assertion at $r=q_h$ gives surjectivity on successive graded groups at every filtration above the bound.

For $z\in D_{s+1}^h(Y)$ successively subtract doubles of elements of $D_s^h(Y),D_{s+1}^h(Y),\ldots$ to raise the filtration of the remainder at each step. The sum of the elements chosen converges in $D_s^h(Y)$ by the two inclusions in the proof of Theorem~\ref{thm:double}. Thus $z$ is twice an element of $D_s^h(Y)$. For continuous functions, the surjection of finitely generated $\mathbb Z_2$-modules given by doubling admits a continuous set-theoretic section by splitting the free target and lifting the finitely many torsion values. Proposition~\ref{prop:classical} and Theorem~\ref{thm:high} transfer the conclusion to $X$.
\end{proof}

Theorem~\ref{thm:virtual} proves convergence and identifies the completed groups in Theorem~\ref{thm:introvirtual}. The comparison on the targets and Theorems~\ref{thm:double} and~\ref{thm:allpages} give the high-filtration statements. Theorem~\ref{thm:bottom} gives the diagonal for the sphere.

\section{Proof of Theorem E: uniform bounds for the sphere}\label{sec:proofE}
We begin with the filtration in the first two positive Milnor--Witt stems. These calculations also supply the reductions needed in the proof of the sharp rational page. We then prove the torsion estimate and derive stationarity in arbitrary stems without a bound on the virtual dimension.

\subsection{The first two Milnor--Witt stems}\label{sec:low}

In the first three subsections of this section, assume that $k$ has characteristic zero and finite virtual $2$-cohomological dimension. Set
\[
 M_w=\pi_{w+1,w}\mathbf1,\quad P_w=\pi_{w+2,w}\mathbf1,\quad
 K_j=K^M_j(k),\quad k_j=K_j/2,\quad
 \mathcal E_r^s(h,w)=E_r^{s,w+h+s,w}(\mathbf1).
\]
Here $M_w$ replaces the diagonal notation of Subsection~\ref{sec:diagonal}. Negative Milnor indices give zero. Products by the Milnor--Witt ring are understood with the corresponding weight changes. Write $t=\eta_{\rm top}\in M_0$, $\nu\in M_2$ for the topological and second motivic Hopf maps, and $\alpha=[b_1]\in\mathcal E_2^1(0,1)$ for the class detecting $\eta$.

We use the calculations of R\"ondigs, Spitzweck and {\O}stv{\ae}r \cite{RSOlow}, in particular Theorems 1.1, 1.2, 4.1, 5.7 and 5.8, and R\"ondigs \cite[Theorem 3.3]{RPlane}. These determine the underlying groups or exact sequences. Our concern is the $\MGL$-based filtration and its differentials. We use $f_j$ for effective covers only, keeping their indices distinct from Adams filtration. The comparison with $\eta$-completion on both stems is an isomorphism by \cite[\S4 and Theorem 5.7]{RSOlow}. It also follows below from the nilpotence bounds and \eqref{eq:adic}.

\subsubsection{Propagation by the Hopf class}
For the Hopf cofiber the connecting homomorphism in cobar cohomology from \eqref{eq:hopfext} and \eqref{eq:hopfkun} is product with $\alpha$, up to sign. Indeed lift the top generator to $b_1$ in the two-cell comodule. Its reduced coaction is the one-bar cocycle $[b_1]$ times the bottom generator. Multiplying this lift by a cocycle and taking its differential computes the connecting map. In particular there is an exact sequence
\begin{equation}\label{eq:etaLES}
 E_2^{s,w+h+s+2,w+1}(\mathbf1/\eta)\longrightarrow
 \mathcal E_2^s(h,w)\xrightarrow{\alpha}
 \mathcal E_2^{s+1}(h,w+1)\longrightarrow
 E_2^{s+1,w+h+s+2,w+1}(\mathbf1/\eta).
\end{equation}
By \eqref{eq:Kline} the product is surjective for $s\ge h$ and injective for $s\ge h+2$.

\begin{lemma}\label{lem:propagate}
For every $r\ge2$ multiplication by $\alpha$ has the following properties.
\begin{enumerate}
\item On stem one it is surjective for $s\ge1$ and injective for $s\ge r+1$.
\item On stem two it is surjective for $s\ge2$.
\end{enumerate}
\end{lemma}
\begin{proof}
The base is \eqref{eq:etaLES}. To fix the shifts, the last cofiber term there is in stem $h$ and the first in stem $h+1$. Thus the strict inequality in \eqref{eq:Kline} gives the stated endpoints. All outgoing differentials on stem one vanish by Theorem~\ref{thm:bottom}, so surjectivity there passes to every page. For injectivity on page $r+1$ take $s\ge r+2$. If $\alpha x=d_r y$ in filtration $s+1$, then $y$ is on stem two in filtration $s+1-r$. The induction hypothesis lifts it through $\alpha$ from filtration $s-r\ge2$. The Leibniz rule and injectivity in filtration $s$ on page $r$ show that $x$ is already a boundary. On stem two lift a cycle in filtration $s+1$ on page $r$ through $\alpha$ with $s\ge2$. The differential of a lift is annihilated by $\alpha$ in stem one in filtration $s+r\ge r+1$, where the latter is injective. Hence the lift is a cycle. This proves both induction steps.
\end{proof}

\begin{theorem}[Filtrations and stable pages in stems one and two]\label{thm:low}
Write $N_w=\nu(K_{2-w}/24)\subset M_w$. With powers and subgroups in the indicated weights, one has
\begin{align}
 F^1M_w&=\eta M_{w-1}+N_w,&
 F^1M_w/\eta M_{w-1}&\cong K_{2-w}/12,\label{eq:onefirst}\\
 F^s M_w&=\eta^s M_{w-s} \quad(s\ge2),&
 F^4 M_w&=0,\label{eq:onehigher}\\
 F^s P_w&=\eta^{s-2}F^2P_{w-s+2}\quad(s\ge2),&
 F^6 P_w&=0.\label{eq:twohigher}
\end{align}
Uniformly in both filtration and weight,
\[
 \mathcal E_5^s(1,w)=\mathcal E_\infty^s(1,w),\qquad
 \mathcal E_7^s(2,w)=\mathcal E_\infty^s(2,w).
\]
These bounds correspond to Chow pages $C_4$ and $C_6$, respectively.
\end{theorem}
\begin{proof}
The presentations in \cite[equation (3.1) and Lemma 3.19]{RSOlow} imply
$\eta^3\pi_1 f_1\mathbf1=0$ and $\eta^2\pi_2 f_2\mathbf1=0$ in Milnor--Witt grading. For the former use $2t=0$, $\eta\nu=0$ and $\eta^2 t=12\nu$. For the latter the outer terms in that lemma are Milnor modules, on which $\eta$ acts trivially. The map $\eta^j$ factors through $f_j\mathbf1$ for $j=1,2$ since its source is $j$-effective. Thus $\eta^4$ annihilates each of the two stems. This proves the claimed identification with completion by Theorem~\ref{thm:virtual}. Theorem~\ref{thm:sandwich} already implies $F^5M_w=0$ and $F^6P_w=0$.

For the first filtration take the kernel of the unit to $A$. The map to algebraic $K$-theory factors through $A$ by the orientation and hence through $A\to\mathrm{kgl}=f_0\mathrm{KGL}$ by effectivity. The unit to $\mathrm{kgl}$ also factors through $\mathrm{kq}$. The Wood sequence \cite[Theorem 2.1]{RSOlow} identifies the kernel of the forgetful map on $\pi_1\mathrm{kq}$ with the image of $\eta$. Since $M\to\pi_1\mathrm{kq}$ is onto with kernel $N$, we obtain $F^1 M\subseteq\eta M+N$. Conversely $\eta$ vanishes on $A$ and $\pi_{3,2}A=0$ by the slices, since an index $l$ could contribute only if $l\ge2$ and $l\le1$. This gives equality. Modulo $\eta$ the kernel is $K_{2-w}/12$ by \cite[Theorem 3.3]{RPlane}. Equivalently $N_w\cap\eta M_{w-1}=12N_w$.

Strong convergence and Lemma~\ref{lem:propagate} give surjectivity on the associated graded from filtration one on the first stem and two on the second. For each pair one may take the larger of the two finite stationarity indices in Theorem~\ref{thm:allpages}. No uniformity in weight is invoked here. Finite length, already proved above, upgrades this to surjectivity onto the next filtration subgroup. To see this, successively lift the graded class of a remainder one filtration higher, always in the same source weight. Thus $F^sM=\eta^{s-1}F^1M$ for $s\ge1$ and $F^sP=\eta^{s-2}F^2P$ for $s\ge2$. Now $\eta N=0$ proves \eqref{eq:onehigher}.

Finally the first stem has no outgoing differentials. In filtration four it has none entering after $d_4$, so $\mathcal E_5^4(1,w)=0$ for every $w$. Surjectivity in Lemma~\ref{lem:propagate} propagates zero to all larger filtrations. In lower filtration no later differential can enter. On stem two all outgoing differentials of length at least five now have zero target. In filtration six, $\mathcal E_7^6(2,w)=0$ by \eqref{eq:twohigher} and the absence of later incoming differentials. Propagation and the same lower-filtration argument finish the proof.
\end{proof}

\begin{corollary}[The total incoming boundary subgroup]\label{cor:incoming}
Let $\bar x$ denote the filtration-zero image of $x\in M_{w-s}$. For $s\ge2$ every class of $\mathcal E_2^s(1,w)$ is $\alpha^s\bar x$. Such a class is an incoming boundary on some page if and only if
\begin{equation}\label{eq:boundarytest}
 \eta^s x\in\eta^{s+1} M_{w-s-1}.
\end{equation}
The possible lengths are $2\le r\le\min(s,4)$. In particular \eqref{eq:boundarytest} determines the entire image of $d_2$ in filtration two.
\end{corollary}
\begin{proof}
Filtration one has no incoming or outgoing differential on this stem, and is generated by the classes of $\eta M$ and of $N$. The product of $\alpha$ with the class of $\nu$ vanishes already on page two. In filtration two and weight three the only possible incoming source has $\pi_{5,3}A=0$ by the same slice degree test, and $M_3=0$ by \cite[Theorem 4.1]{RSOlow}. Products with Milnor symbols give the same conclusion for $N$. Use Lemma~\ref{lem:propagate} and then identify the product in the target graded group by \eqref{eq:onehigher}. This also proves independence of the lift $x$.
\end{proof}

\subsection{Two differentials and arithmetic calculations}\label{sec:arithmetic}

Keep the hypotheses and notation of Subsection~\ref{sec:low}. We write $\rho$ also for the filtration-zero class of $-[-1]$, and $\bar t$ for the filtration-zero class of $t$. We use additive notation for Milnor groups, including $K_1$.

\subsubsection{Detection in small Chow degrees}
Write $a=a_{11}$, $b=a_{12}$ and $c'=a_{22}$ for coefficients of the universal formal group law. In this subsection $c'$ is unrelated to virtual dimension. We denote the two cobar units by $l,r$ and choose the arrow convention $r(a)=a+2b_1$.

\begin{lemma}\label{lem:lowcoeff}
For $n=0,1,2$ there is an isomorphism of graded comodules
\[
 \pi_{2i+n,i} A=L_{2(i+n)}\otimes_{\mathbb Z} K_n
\]
in weight $i$, with the symbols in the coefficient slot. Under this identification $\bar t=a\rho$. If $k$ has an ordering, the following classes are nonzero on $E_2$ for every $j\ge0$.
\[
 \alpha^j\bar t,\qquad \alpha^j\rho\bar t,\qquad
 \alpha^j\bar t^{\,2}.
\]
\end{lemma}
\begin{proof}
For the $l$th slice the relevant group is $H^{2(l-i)-n,l-i}(k,\mathbb Z)\otimes L_{2l}$. For $l-i>n$ or $l-i<0$ it vanishes by the field dimension or weight bound. For $0\le l-i<n$ both this group and the corresponding group one stem higher are zero, using $\mathbb Z(0)$ and $\mathbb Z(1)=\mathbb G_m[-1]$. Thus the only contribution is $l=i+n\ge0$, with no incoming ambiguity. The same increasing connectivity of the covers as in Proposition~\ref{prop:geom} applies. Under the multiplicative slice identification the product of a Lazard coefficient and a sphere lift of a Milnor symbol maps to the indicated generator. This gives the asserted isomorphism, compatible with the coaction by the two units on Lazard coefficients and the primitivity of sphere classes.

By \cite[Lemma 2.30 and Theorem 2.32]{RSOlow}, the class of $t$ in $\pi_{1,0}\mathrm{kq}$ is nonzero modulo $\eta$. In weight $-1$ the degree-one classes of $\mathrm{kq}$ are generated over Milnor--Witt theory by $t$, and $\eta$ times these is in the positive $\eta$-part. The Wood sequence therefore detects $t$ in $\mathrm{kgl}$ and hence in $A$. The unique nonzero element of order two in $L_2\otimes k^\times$ is $a\rho$, up to the immaterial sign.

For detection reduce the symbol coefficient modulo two and apply a functional $k_n\to\mathbb F_2$ taking $\{-1\}^n$ to one for $n=1,2$. Such functionals exist by passing to a real closure. Forget internal grading and evaluate the cobar complex on the multiplicative formal group $x+y+xy$ in characteristic two and the group of order two acting by inversion. Inversion is the strict arrow $x/(1+x)$, and $a$ evaluates to one. The one-bar $b_1$ takes value one on the nonidentity element. This gives the polynomial generator of $H^*(C_2,\mathbb F_2)$, as is also seen directly on the normalized group complex. Its $j$th powers are nonzero. The three listed products all map to these powers.
\end{proof}

Define
\[
 \zeta=\left[\frac{r(a^3)-l(a^3)}{2}\right]\in\mathcal E_2^1(2,3),
 \qquad
 \gamma=a^2\rho\in\mathcal E_2^0(2,1).
\]
The first formula denotes the integral cocycle obtained by division in the torsion-free cooperation ring. In the second, the coefficient $\rho$ has order two on this page in filtration zero.

\begin{lemma}\label{lem:sources}
The group $\mathcal E_2^1(2,3)$ is cyclic of order two generated by $\zeta$. The group $\mathcal E_2^0(2,1)$ is isomorphic to $\mu_{12}(k)$ and its unique element of order two is $\gamma$.
\end{lemma}
\begin{proof}
For the first group Lemma~\ref{lem:lowcoeff} gives the ordinary Lazard cobar complex in internal degree six. Rationally this complex has zero positive cohomology and only degree-zero invariants, since the logarithm gives a unique strict isomorphism between any two rational laws. Hence the group is the invariants of $(L\otimes\mathbb Q)/L$ in degree six by the coefficient sequence. An invariant of $\ell$-primary order is annihilated by $m^3-1$ for every $m$ prime to $\ell$. Indeed over $\mathbb Z[1/m]$ the strict arrow $[m]_F(x)/m$ identifies $F$ with $F(mx,my)/m$, and the latter scales half-degree three by $m^3$. For odd $\ell$ choose $m$ with $m^3\ne1$ modulo $\ell$, and for $\ell=2$ take $m=3$. This leaves just the invariants of $L_6/2$.

For clarity, $a$ and $b$ generate the first two polynomial degrees over $\mathbb Z$ by the Lazard indecomposable formula (in degrees two and three the coefficients of the primitive symmetric cocycles are one). In the next half-degree $L_6/2$ has basis $a^3,ab,c'$. Indeed for an arrow $x+v x^2+z x^3+\cdots$ comparison through degree three gives
\[
 r(a)=a+2v,\qquad r(b)=b+av-2v^2+3z.
\]
Comparison of the two series $[2](x)$ in characteristic two also gives
$r(c')=c'+a^2v+av^2$, by extracting the coefficient of $x^4$. These changes first show independence of the three elements, since only $ab$ contributes $az$ and only $c'$ then contributes $a^2v$. Their number is the rank of the degree-six group of the polynomial Lazard ring. The same calculation makes $a^3$ the only invariant generator. Its connecting class is $\zeta$.

For the other group use Lemma~\ref{lem:lowcoeff} with $n=1$. The invariants $a^2x+by$ with $x,y\in K_1$ satisfy
\[
 4x+y=0,\qquad 4x-2y=0,\qquad 3y=0 .
\]
They are given by $12x=0,\ y=-4x$. This proves the claim.
\end{proof}

\begin{theorem}[Two families of incoming differentials]\label{thm:d2}
Under the hypotheses of Subsection~\ref{sec:low} one has
\begin{equation}\label{eq:d2low}
 \boxed{\quad d_2\zeta=\alpha^3\bar t,\qquad
              d_2\gamma=\alpha^2\rho\bar t.\quad}
\end{equation}
Over a field with an ordering both targets and all their multiples by $\alpha^j$ for $j\ge0$ are nonzero on page two. In particular these give nonzero Chow differentials $d_1^C$. One also has
\begin{equation}\label{eq:rhorelation}
 \alpha^2\rho^2\bar t=0\qquad\text{on }E_2 .
\end{equation}
\end{theorem}
\begin{proof}
It suffices to calculate over $\mathbb Q$ and then use base change on the cobar towers. Field extension takes the universal coefficients, the symbol $\rho$, the Hopf maps and the specified integral cocycle to their namesakes. The nonvanishing assertion over ordered fields will be tested separately. In weight three the first target is nonzero by Lemma~\ref{lem:lowcoeff}, whereas $M_3=0$. The only possible sources are in filtrations one and zero. The filtration-zero source is zero because $\pi_{5,3}A=0$. Thus $d_2$ hits this class and Lemma~\ref{lem:sources} identifies its source. In weight one the second target is nonzero by the same test. Its target graded class is $\eta^2\rho t=12\rho\nu=0$, since $\rho\nu$ has order dividing two by the Milnor module structure. It must be hit in filtration two, so $d_2$ is the only possibility. Now $\mu_{12}(\mathbb Q)=\{\pm1\}$, giving the second identification. Multiplication by $\alpha$ gives the families by the Leibniz rule and Lemma~\ref{lem:lowcoeff}. Finally $\rho\gamma=\bar t^{\,2}$ is a product of permanent cycles. Applying $d_2$ proves \eqref{eq:rhorelation}.
\end{proof}

\subsubsection{The complete first stem over a real closed field}
Put $H_w=H^{-w-1,-w}(k,\mathbb Z)$. Write $M_w^{(1)}$ for the image of the first effective cover. We use
\begin{equation}\label{eq:positive1}
 M_w/M_w^{(1)}=H_w,\qquad
 M^{(1)}\ \text{is generated over }K^{MW}\text{ by }t,\nu .
\end{equation}
Indeed surjectivity onto $H_w$ follows from the unit to $\mathrm{kq}$ by \cite[Theorem 4.1 and the sequence after Lemma 2.31]{RSOlow}, since the map on zeroth slices is the identity. The assertion on generators follows from equation (3.1) there. We will not require a splitting over $H_w$.

\begin{theorem}\label{thm:rc}
Suppose $k$ is real closed. Then on the first stem $\mathcal E_3=\mathcal E_\infty$ in all weights. For $s\ge2$ its second page is
\begin{equation}\label{eq:realE2}
 \mathcal E_2^s(1,w)=
 \begin{cases}
  \mathbb F_2\{\alpha^s\bar t\},& w=s,\\
  \mathbb F_2\{\alpha^s\rho\bar t\},& w=s-1,\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
Only the entry $(s,w)=(2,2)$ in this display survives. For the target the filtration is as follows, where the symbol in brackets indicates the specified generator:
\[
\begin{array}{c|c|c|c}
 w & M_w/F^1 & F^1 & F^2\\ \hline
 w>2 &0&0&0\\
 2 &0&\mathbb Z/24\{\nu\}&\mathbb Z/2\{12\nu\}\\
 1 &0&\mathbb F_2\{\rho\nu,\eta t\}&0\\
 0 &\mathbb F_2\{t\}&\mathbb F_2\{\rho^2\nu,\rho\eta t\}&0\\
 w<0 &\pi_{w+1,w}\mathrm{kq}&\mathbb F_2\{\rho^{2-w}\nu\}&0
\end{array}
\]
The row $w=2$ gives the nonsplit extension of $\mathbb Z/12$ by $\mathbb Z/2$. In all other rows the Adams filtration splits as a filtration of abelian groups. No splitting of the internal slice filtration of $\pi_1\mathrm{kq}$ is asserted.
\end{theorem}
\begin{proof}
For $j\ge1$, $K_j/24$ is generated by $\{-1\}^j$ and has order two. Indeed every positive element has a $24$th root and nonvanishing is detected modulo two by the ordering. Also $H_w$ is $2$-divisible. To see this for $n=-w\ge1$, reduction of $H^{n-1,n}$ lands in $\tau k_{n-1}$, where $\tau$ generates mod-two cohomology in bidegree $(0,1)$. The integral Bockstein of $\tau$ is $\{-1\}$, and the symbols lift integrally, so the Bockstein on $\tau k_{n-1}$ is injective by reduction modulo two. Hence the reduction is zero. For $n\le0$ the group vanishes.

For $s\ge2$ the group $\mathcal E_2^s(1,w)$ is killed by two, by \eqref{eq:2line}. Corollary~\ref{cor:incoming}, divisibility and \eqref{eq:positive1} therefore reduce its generators to $\alpha^s$ times filtration-zero images of $M^{(1)}$. Only $t$ times Milnor symbols can contribute. A change in a symbol lift adds an $\eta$-multiple and hence has zero filtration-zero image. By \eqref{eq:rhorelation} no power $\rho^j$ with $j\ge2$ contributes. Lemma~\ref{lem:lowcoeff} gives \eqref{eq:realE2}, and Theorem~\ref{thm:d2} eliminates all the stated entries except $\alpha^2\bar t$. In weight two and filtration at least three, the only possible class in \eqref{eq:realE2} is $\alpha^3\rho\bar t$, hit by $d_2(\alpha\gamma)$ up to sign. Thus strong convergence and finite length imply $F^3M_2=0$. Now $\eta^2 t=12\nu\ne0$ proves that $\alpha^2\bar t$ survives. This does not assume survival in order to determine $F^3M_2$. Filtrations zero and one cannot receive a higher differential.

To identify $F^1$, every class of $\eta M$ comes from $\eta M^{(1)}$. Indeed we may subtract a multiple of eight in $M$ before applying $\eta$, by divisibility and \eqref{eq:positive1}, and $8\eta=\rho^3\eta^4$ annihilates $M$. Use $\eta\nu=0$, $\eta^2t=12\nu$ and $\rho^2\eta t=2\rho t=0$. The remaining classes $\eta t,\rho\eta t$ are independent of $N$ by their images in $\mathrm{kq}$, using \cite[Theorem 2.32]{RSOlow}. This gives all the entries since $H_w=0$ for $w\ge0$. At weight zero $t$ supplies an additive section of the quotient. In negative weights real localization splits off $N_w$ because $\nu$ realizes to the classical Hopf element in degree one and $\rho$ is invertible. For this last assertion, the representative of $\nu$ is the Hopf construction on $\mathrm{SL}_2$ as recalled in \cite[\S4]{RSOlow}. Over $\mathbb R$ the inclusion $\mathrm{SO}(2)\to\mathrm{SL}_2(\mathbb R)$ is a homotopy equivalence of topological groups in the sense that it is a group map and an equivalence on underlying spaces. The Hopf construction on circle multiplication is the classical Hopf map. The class descends from $\mathbb Q$, so the calculation is valid at every ordering by real rigidity, as in Proposition~\ref{prop:classical}.
\end{proof}

\subsubsection{The rational field and a hidden extension}
\begin{proposition}\label{prop:Qone}
Over $\mathbb Q$ the two rows $w\ge2$ of the preceding table remain valid. In weight one,
\begin{align*}
 M_1=F^1M_1&\cong(\mathbb Q^\times/(\mathbb Q^\times)^{24})\{\nu\}
                      \oplus\mathbb Z/2\{\eta t\},\\
 F^2M_1&=12N_1,\qquad F^3M_1=0.
\end{align*}
In particular $F^2M_1$ is a direct sum of groups of order two indexed by the rational primes, generated by $12[p]\nu$. Each prime supplies an extension
$0\to\mathbb Z/2\to\mathbb Z/24\to\mathbb Z/12\to0$ with the inclusion sending $1$ to $12$. The sign summand stays in filtration one.
\end{proposition}
\begin{proof}
For $v\ge-1$ the groups $H_v$ are zero, so \eqref{eq:positive1} suffices to compute these powers. The image of $\eta t$ generates $\pi_{2,1}\mathrm{kq}=\mathbb Z/2$, and the element itself has order two. The identities $\eta\nu=0$, $\eta^2t=12\nu$ and $\eta^3t=0$ give the filtrations. Use the sign and prime factorization of $\mathbb Q^\times$ for the last assertion. In weight two the nonsplit extension is again $12\nu=\eta^2t$.
\end{proof}

A description in weight zero uses integral motivic cohomology. For $j=1,2$ put
\[
 D_j=\ker\bigl(k_j\xrightarrow{\{-1\}\cdot}K_{j+1}\bigr).
\]
Here the target is integral. By the coefficient sequence $D_j$ is the image of $H^{j,j+1}(k,\mathbb Z)$ under reduction followed by division by $\tau$. The definitions make sense over all fields of this subsection.

\begin{proposition}\label{prop:zeroone}
In weight zero $M_0/F^1=\mathbb F_2\{t\}$. There is an additive choice of lifts $e:k_1\to M_0$ of the classes $[a]\eta t$ in $\pi_{1,0}\mathrm{kq}$ for which
\begin{align*}
 F^1 M_0 &= N_0\oplus e(k_1),\\
 F^2 M_0 &= 12 N_0\oplus e(D_1),\\
 F^3 M_0 &= 12\nu D_2,\qquad F^4M_0=0 .
\end{align*}
The notation $12\nu D_2$ uses the well-defined map $k_2\to K_2/24$ sending $x$ to $12\tilde x$ for any lift. In particular over $\mathbb Q$ the symbol of $2$ belongs to $D_1$, so $[2]\eta t$ gives a nonzero class of filtration two modulo $N_0$.
\end{proposition}
\begin{proof}
The first row follows from \eqref{eq:onefirst}, $H_{-1}=0$ and \cite[Theorem 2.32]{RSOlow}. Choose an $\mathbb F_2$-basis of $k_1$ adapted to $D_1$ and lift each basis symbol by $[a]\eta t$, an element of order dividing two. These lifts split its projection to the $k_1$ subgroup of $\pi_{1,0}\mathrm{kq}$. The class $t$ likewise splits the remaining quotient.

For $x\in M_{-j-1}$, $j=1,2$, the product $\eta x$ has a lift to $\pi_1 f_1\mathbf1$. Under projection to the first slice its coefficient of $t$ is precisely the reduction of the zeroth slice of $x$ divided by $\tau$. Indeed the first slice of the sphere is $\Sigma^{1,1}H\mathbb F_2$, the slice of $\eta$ is the unit in this summand, and $t$ has coefficient $\tau$ by \cite[\S\S2--3]{RSOlow}. Multiplicativity gives the formula for the indicated lift. These coefficients run through $D_j$ by \eqref{eq:positive1}. Subtracting a Milnor--Witt lift of this coefficient times $t$ leaves terms generated by $\eta t$ and $\nu$ by the presentation of $\pi_1 f_1\mathbf1$. For $j=1$ another multiplication by $\eta$ therefore gives exactly $e(D_1)$ modulo $12N_0$. Changing lifts of symbols or adding their lifts produces only $12N_0$ errors by $\eta^2t=12\nu$. All of $12N_0$ already occurs. For $j=2$ two further multiplications by $\eta$ kill the remainder and give $12\nu D_2$. Now apply \eqref{eq:onehigher}. The example follows from the Steinberg relation $\{-1,2\}=0$ and the nonsquareness of $2$ in $\mathbb Q$.
\end{proof}

\subsubsection{The second stem in positive weights}

\begin{theorem}\label{thm:positivetwo}
Let $k$ be real closed or $\mathbb Q$. In positive weights the complete target filtration on the second stem is
\[
\begin{array}{c|c|c|c}
 w&P_w=F^1P_w& F^2P_w& F^3P_w\\ \hline
 w\ge5 &0&0&0\\
 2\le w\le4 & k_{4-w}\nu^2& k_{4-w}\nu^2&0\\
 1 & k_3\nu^2\oplus\mathbb F_2\{\eta t^2\}& k_3\nu^2&0 .
\end{array}
\]
In weight zero $t^2$ is detected in filtration zero. One has a hidden product in the indicated filtration on the second stem.
\[
 t\nu=\rho^2\nu^2\in F^2 P_2\setminus F^3P_2,
 \qquad \bar t\,[\nu]=0\quad\text{in }\mathcal E_\infty^1(2,2).
\]
Here $[\nu]$ denotes the filtration-one class of $\nu$, so the product has jumped one filtration.
\end{theorem}
\begin{proof}
The groups in the table are the specializations of \cite[Theorem 1.2, Theorem 5.8 and the discussion of (5.1)]{RSOlow}. In weight two the map to the torsion-free symplectic rank group is zero, in weights three and four the very effective hermitian group vanishes, and in weight one the root-of-unity factor $\mu_{24}(k)=\{\pm1\}$ is generated by $\eta t^2$. The same reference gives $\eta^2t^2=0$ and $t\nu=\rho^2\nu^2$.

Since $\nu\in F^1$, every symbol multiple of $\nu^2$ belongs to $F^2$. Also $\eta t^2\in F^1$. By \eqref{eq:twohigher},
$F^3P_w=\eta F^2P_{w-1}$. For $w\ge2$ already $\eta P_{w-1}=0$ by the displayed groups and the Hopf relations. In weight one the class $\alpha\bar t^{\,2}$ is nonzero on $E_2$ by Lemma~\ref{lem:lowcoeff}. It is a product of permanent cycles and cannot be hit in filtration one. Hence $\eta t^2$ has filtration exactly one, proving the assertion about $F^2P_1$. The same argument in filtration zero detects $t^2$.

For $w=1$ the only remaining possibility for $F^3$ is inside $k_3\nu^2$. For both fields restriction to the real ordering detects $k_3$ by Corollary~\ref{cor:sig} and Theorem~\ref{thm:bottom} applied in weight zero and filtration three. The nonzero symbol $\{-1\}^3$ times $\nu^2$ realizes to the square of the classical Hopf element, which is nonzero in $\pi_2\mathbf S=\mathbb Z/2$. Yet every element of $\eta P_0$ maps to zero there because $\eta$ realizes to $2$ up to the twist. Thus $F^3P_1=0$. Finally $\rho^2\nu^2$ is nonzero by the ordering, proving the hidden product.
\end{proof}

\subsubsection{The second stem in weight zero}
Write $B_{24}=H^{1,2}(k,\mathbb Z/24)$, with integral connecting map $\partial:B_{24}\to K_2$. Here $K_2$ retains the Milnor convention.

\begin{proposition}\label{prop:twoweightzero}
Over $\mathbb Q$ or a real closed field one has
\begin{align*}
 P_0&=k_4\nu^2\oplus B_{24}\oplus\mathbb F_2\{t^2\},\\
 F^1P_0&=k_4\nu^2\oplus\ker(2\partial:B_{24}\to K_2),\\
 P_0/F^1P_0 &\cong 2(K_2[24])\oplus\mathbb F_2\{\{-1,-1\}\}.
\end{align*}
Over a real closed field $P_0$ is elementary abelian of rank three. The classes $t^2,\rho\eta t^2,\rho^4\nu^2$ form a basis adapted to the filtration and have exact filtrations $0,1,2$ respectively.
\end{proposition}
\begin{proof}
In weight zero passage from $f_2\mathbf1$ to $\mathbf1$ induces an isomorphism on the second stem, since the groups in that stem and the next of slices zero and one vanish. Thus \cite[Lemma 3.19]{RSOlow} applies with no denominator in $B_{24}$ in this weight. The order-two lift $t^2$ gives the additive splitting. In the corresponding description for $\mathrm{kq}$ from \cite[Lemma 2.33]{RSOlow}, the group is $K_2\oplus\mathbb F_2\{t^2\}$. By the diagram in the proof of \cite[Theorem 5.8]{RSOlow}, the first two summands of $P_0$ map to $K_2$ by zero and $\partial$, respectively. The forgetful map on this Milnor summand is multiplication by two up to sign, since it is generated over Milnor theory by the symplectic unit in weight two, of underlying rank two. The image of $t^2$ is $\{-1,-1\}$ by the multiplicative orientation.

To check that this detects the full filtration-zero image, the primitives of $\pi_{2,0}A=L_4\otimes K_2$ are
\[
 a^2 x+b(-4x),\qquad 12x=0,
\]
by the same calculation as in Lemma~\ref{lem:sources}. The orientation to $\mathrm{KGL}$ sends $a$ to a signed Bott generator and $b$ to zero by the multiplicative formal group law \cite[\S2]{PPR}. On the symbol coefficient it is the ordinary symbol map to algebraic $K_2$, an isomorphism by Matsumoto's theorem. Hence this map is injective on the primitives. A sphere class always maps to a primitive. This proves that $F^1P_0$ is the kernel of the map to algebraic $K_2$. Now $\partial B_{24}=K_2[24]$ and $\{-1,-1\}$ is nonzero modulo two by the ordering, proving the formulas.

Over a real closed field $B_{24}=\mathbb Z/2$ by the norm residue comparison in degree one, using the cyclic Galois group of order two and trivial square twist. Equivalently one can use the prime-power coefficient sequences and the mod-prime comparison. The element $\rho\eta t^2$ maps to the nonzero symbol $\{-1,-1\}$ in the Milnor summand of $\pi_{2,0}\mathrm{kq}$ by \cite[Lemma 2.33]{RSOlow}. It therefore gives the second generator modulo $k_4\nu^2$. We check that it is outside $F^2$.

Let $I_A=\fib(\mathbf1\to A)$. The map $I_A\to\mathbf1\to\mathrm{kq}$ lifts through $\eta:\Sigma^{1,1}\mathrm{kq}\to\mathrm{kq}$ by the Wood sequence, since the composite into $\mathrm{kgl}$ factors through $A$. Multiplying two lifts in $\mathrm{kq}$ shows that the image of $F^2P_0$ in $\pi_{2,0}\mathrm{kq}$ is contained in $\eta^2\pi_{0,-2}\mathrm{kq}$. Here we use the uncompleted fibers from \cite[Proposition 2.14]{MNN} and the completion isomorphism on this stem. In weight $-2$ the map $\pi_2 f_2\mathrm{kq}\to\pi_2\mathrm{kq}$ is onto over a real closed field. Indeed $H^{0,2}(k,\mathbb Z)=0$ and the remaining possible quotient is the kernel of $\rho^2:k_1\to k_3$, zero by the ordering, by \cite[Lemmas 2.36--2.37 and Theorem 2.38]{RSOlow}. Lemma 2.33 there implies that $\eta^2$ kills $\pi_2 f_2\mathrm{kq}$, an extension of Milnor modules. Thus $F^2P_0=k_4\nu^2$. This group maps injectively to the real classical stem two, whereas $F^3P_0\subseteq\eta P_{-1}$ maps to zero. This proves the claimed filtration.
\end{proof}

\subsection{The second filtration subgroup in all weights}\label{sec:negative}

In this subsection $k=\mathbb Q$ or $k$ is real closed. We retain the notation of Subsection~\ref{sec:low}. For $m\ge0$ set
\[
 P=P_{-m},\quad D(m)=k_{m+4}\nu^2,\quad
 S^i_m=\operatorname{im}\bigl(\pi_{2-m,-m} f_i\mathbf1\longrightarrow P\bigr).
\]
Here $S^i_m$ is the effective slice filtration. We reserve $F^i$ for the Adams filtration. Products such as $\eta^aP$ always start in weight $-m-a$. Write
\[
 k_j^+=\ker(k_j\longrightarrow k_j(k_{\rm rc})),\qquad
 V_i=\ker(\rho^2:k_{i-1}\longrightarrow k_{i+1})\quad(i\ge1)
\]
for the real closure at the unique ordering. Then $V_1=0$, $V_2=k_1^+$, $V_3=k_2^+$, and $V_i=0$ for $i\ge4$. This follows from the isomorphism with the real group in degrees at least three, and detection of $\rho^2$ by the ordering. In particular $k_1^+$ for $\mathbb Q$ is the group of positive square classes.

\subsubsection{Two slice calculations}

For $l\ge2$ write $U_l\subset k_{l-2}$ for the image of
\[
 \ker\bigl(\mathrm{Sq}^2\operatorname{pr}_2:
 H^{l-2,l}(k,\mathbb Z)\to H^{l,l+1}(k,\mathbb Z/2)\bigr)
 \xrightarrow{\ \operatorname{pr}_2\ } \tau^2 k_{l-2}
\]
after removing $\tau^2$. Thus $U_l\subset V_{l-1}$, since $\mathrm{Sq}^2(\tau^2 x)=\tau\rho^2 x$ on symbols. We put $U_1=0$.

\begin{lemma}\label{lem:arithmeticU}
Over $\mathbb Q$ the only possibly nonzero groups are
\[
 U_3=\mathbb F_2\{\{2\}\},\qquad U_4=k_2^+.
\]
Over a real closed field all $U_l$ vanish. For both fields, $H^{m+1,m+2}(k,\mathbb Z)/24=0$ for $m\ge2$.
\end{lemma}
\begin{proof}
Over a real closed field use the description of $V$ and the divisibility proof of Theorem~\ref{thm:rc} at two. Modulo three the positive cohomological degrees vanish by the norm residue theorem and the order of the Galois group. Over $\mathbb Q$ we use localization for motivic cohomology and the integral groups of $\mathbb Z$ recorded in \cite[Theorem 10.1]{KRO}. For a finite prime $p$ and $b>0$, $H^{a,b}(\mathbb F_p,\mathbb Z)$ vanishes for $a\ne1$, and in degree one it is cyclic of order $p^b-1$. Recall that rational vanishing follows from \cite{Quillen} and the rational Adams decomposition. For prime-to-$p$ coefficients use the norm residue theorem \cite{Voe} and the cyclic Galois calculation, and for mod-$p$ coefficients use \cite{GL} and perfection. The coefficient sequence gives the integral assertion. In particular the localization sequence
\[
 \bigoplus_p H^{i-2,j-1}(\mathbb F_p,\mathbb Z)\to H^{i,j}(\mathbb Z,\mathbb Z)
 \to H^{i,j}(\mathbb Q,\mathbb Z)\to
 \bigoplus_p H^{i-1,j-1}(\mathbb F_p,\mathbb Z)
\]
gives $H^{m+1,m+2}(\mathbb Q,\mathbb Z)=0$ for $m\ge2$, including $H^{3,4}=0$. This last vanishing makes reduction onto $\tau^2 k_2$ surjective in bidegree $(2,4)$.

In bidegree $(1,3)$ localization gives $\mathbb Z\oplus\mathbb Z/2$. Its reduction has dimension two. At every odd prime the residue of an integral class vanishes in $H^{0,2}(\mathbb F_p,\mathbb Z)$. Modulo two the corresponding residue of $\tau^2\{x\}$ is $\tau^2 v_p(x)$ by compatibility of residues. Thus the image is spanned by the classes of $-1$ and $2$. Taking the kernel of $\rho^2$ leaves precisely the second one. Here $\mathrm{Sq}^2$ on the reduced classes is computed in the field, so no Steenrod operation over $\mathbb Z$ is needed. The same localization calculation gives $H^{-1,2}(\mathbb Q,\mathbb Z)=H^{0,2}(\mathbb Q,\mathbb Z)=0$ for later use.
\end{proof}

Set $J_m=\ker(P_{-m}\to \pi_{2-m,-m}\mathrm{kq})$ and $H(m)=H^{m+1,m+2}(k,\mathbb Z)$. In the following formulas $\eta t^2 k_j$ denotes the subgroup obtained by lifting symbols to Milnor--Witt theory. This product is independent of the lifts since $\eta^2t^2=0$.

\begin{lemma}\label{lem:sliceP}
For $m\ge0$ one has the following descriptions.
\begin{enumerate}
\item The unit to $\mathrm{kq}$ induces isomorphisms on the first two slice quotients (indices zero and one). For $m\ge1$, $S^1_m/S^2_m=V_m$, with coordinate $\tau^2 x$ on the first slice. The image of $\eta P_{-m-1}$ there is $U_{m+1}$. In weight zero $P_0=S^2_0$.
\item One has
\[
 S^4_m=D(m),\quad S^3_m=D(m)\oplus \eta t^2 k_{m+1},
 \qquad
 \eta t^2 k_{m+1}\simeq k_{m+1}/\rho^2 k_{m-1}.
\]
On the second slice the coordinate in $\tau^2 k_m$ induces a surjection
\[
 \lambda_m:S^2_m\longrightarrow k_m/\rho^2 k_{m-2}.
\]
For $m\ge2$ its kernel is $S^3_m=D(m)$. For $m\ge3$ we have $S^2_m=D(m)$.
\item $J_m\subseteq S^2_m$. Its image in $S^2_m/S^3_m$ is $H(m)/12$ in the $\mathbb Z/12$ coordinate. It is generated there by $\nu x$, for $x\in M_{-m-2}$ lifting a class in $H(m)$, and the coordinate is that class modulo $12$ up to a unit.
\end{enumerate}
\end{lemma}
\begin{proof}
We detail how the slice input is used. The second-stem calculation in \cite[Theorem 3.9, Corollaries 3.23--3.26, Lemma 3.28 and Theorem 5.7]{RSOlow} identifies the slice quotients and their maps to $\mathrm{kq}$. The first two maps are isomorphisms. Multiplying the zeroth slice by the generator detecting $\eta$ is reduction modulo two. This gives (1). In (2) use \cite[Lemma 3.19 and the proof of Lemma 3.20]{RSOlow}. In the indicated degrees the image from the third cover in the second is generated by $\nu^2$ and $\eta t^2$ with the displayed symbol coefficients. In passing to the first cover the possible relation from $\pi_3s_1$ has $\tau^2\rho^2$ as its coordinate on the second slice. More explicitly the third quotient is
$h^{m+1,m+3}/\mathrm{Sq}^2 h^{m-1,m+2}$, where $h^{i,j}=H^{i,j}(k,\mathbb Z/2)$. This is $\tau^2(k_{m+1}/\rho^2 k_{m-1})$. The fourth quotient is $k_{m+4}\nu^2$, and the filtration stops there. The ordering detects $D(m)$, while $\eta t^2$ maps to zero under real realization since $\eta$ acts by $2$ up to sign. This also separates the two subgroups.

For the coordinate $\lambda_m$ use \cite[Lemma 3.6]{RSOlow}. Symbol multiples of $t^2$ project onto this coordinate. The other summand is the image of
$H^{m+1,m+2}(k,\mathbb Z/24)\to H^{m+1,m+2}(k,\mathbb Z/12)$.
For $m\ge2$ this image vanishes. Indeed reduction of integral classes contributes zero by Lemma~\ref{lem:arithmeticU}. On integral connecting images the map is multiplication by two on $K_{m+2}[24]$. This latter group has exponent two. Over $\mathbb Q$ use localization as in the preceding lemma, which gives $K_j=\mathbb Z/2$ for $j\ge3$. Over a real closed field $K_j[2]$ is generated by $\{-1\}^j$ by the integral Bockstein, and this class is nonzero modulo two, excluding order four. The odd part at three vanishes by the norm residue theorem in degree $j-1>0$. Thus the assertion follows from the coefficient sequence. The remaining simplifications follow from the description of $V_i$.

Finally the kernel on the second quotient is precisely the reduction of $H(m)$ modulo $12$ by \cite[Corollary 3.26]{RSOlow}. Every such class lifts to the kernel on the groups. In fact the zeroth slice of $M_{-m-2}$ surjects onto $H(m)$ by \eqref{eq:positive1}. The class $\nu$ maps to zero in $\mathrm{kq}$ and to a generator in the $\mathbb Z/12$ component of the second slice, as follows in weight two from \cite[Theorems 3.9 and 4.1]{RSOlow}. Multiplication by the zeroth slice gives reduction of the chosen integral class. This proves (3).
\end{proof}

\subsubsection{Detection of the first Adams quotient}

\begin{lemma}\label{lem:nuH}
Suppose $m=0$ or $1$ and $k=\mathbb Q$. If $x\in M_{-m-2}$ has zeroth slice $y\in H(m)$, then the filtration-one class of $\nu x$ maps to a unit times $y$ modulo $12$ under a homomorphism
\[
 \gr_F^1 P_{-m}\longrightarrow H(m)/12.
\]
\end{lemma}
\begin{proof}
We construct the map on the Adams second page. Put $n=m+3$ and $B_i=\pi_{2i+n,i}A$. The slice filtration gives a comodule quotient
\begin{equation}\label{eq:coefficientproj}
 B_i\twoheadrightarrow L_{2(i+m+2)}\otimes H(m).
\end{equation}
To verify it, write $\delta=l-i$ for slice $l$. The contribution is $L_{2l}\otimes H^{2\delta-n,\delta}$. Only $\delta=m+2,m+3$ can contribute. Below them use $\mathbb Z(0),\mathbb Z(1)$ and, when $m=1$, the vanishings in weight two in Lemma~\ref{lem:arithmeticU}. The same lower groups one stem higher vanish. Above them use the field dimension bound. No boundary out of $\delta=m+2$ reaches a group one stem lower in a higher slice. The increasing connectivity of the covers of $A$ now gives the projection, with zero target for negative Lazard indices.

For compatibility with cooperations, the kernel is generated by Lazard coefficients times sphere symbols in $K_{m+3}$, with any incoming relations imposed. The quotient is generated by Lazard coefficients times unit images of lifts of $H(m)$ from \eqref{eq:positive1}. These lifts are primitive, and the slice of their products with the Lazard coefficients is the ordinary product. Thus both the stability of the kernel and the usual coaction on the quotient follow from the two units. In particular no splitting of the coefficient extension is needed.

For the filtration-one entry $(s,t,w)=(1,3-m,-m)$ the quotient cobar complex is the integral Lazard complex in internal degree four tensored with $H(m)$. Its first cohomology contains
\[
 \Ext^{1,4}_\Gamma(L,L)\otimes H(m)=(\mathbb Z/12)\otimes H(m)
\]
by the universal coefficient injection for the degreewise free complex. The factor $\mathbb Z/12$ is generated by $[\nu]$. This follows also from Theorems~\ref{thm:low} and~\ref{thm:bottom} in weight two, since that first-filtration entry has no incoming or outgoing differential and its coefficient complex is the ordinary one by Lemma~\ref{lem:lowcoeff}. The product $[\nu]\bar x$ maps to $[\nu]\otimes y$. Filtration one has no incoming differentials from page two onwards, so its infinite page is a subgroup of its second page. Compose the inclusion of that subgroup with the map on cobar cohomology and a retraction of the universal coefficient injection. Such a retraction exists since the degree-four complex is bounded finite free over $\mathbb Z$, hence a direct sum of one-term and two-term complexes after changes of basis. The retraction need not be natural. Only injectivity on the tensor summand will be used.
\end{proof}

\subsubsection{The filtration and its arithmetic form}

\begin{theorem}\label{thm:Psecond}
For both fields and every $m\ge0$ one has
\begin{align}
 F^1P_{-m}&=\eta P_{-m-1}+J_m,\\
 F^2P_{-m}&=\eta^2 P_{-m-2}\oplus D(m),\label{eq:psecond}\\
 F^3P_{-m}&=\eta^3 P_{-m-3},\qquad F^4P_{-m}=0.
\end{align}
In particular $E_5$ (Chow $C_4$) is a common bound for the second stem in all weights over these fields. Theorem~\ref{thm:real4} gives the optimal bound over a real closed field.
\end{theorem}
\begin{proof}
Put $Q_w=\pi_{w+2,w}\mathrm{kq}$ temporarily and write $j:P_w\to Q_w$ for the unit. We claim
\begin{equation}\label{eq:woodincl}
 j(F^iP_w)\subseteq\eta^i Q_{w-i}=\eta^i j(P_{w-i})\qquad (i=1,2,\ w\le0).
\end{equation}
The lift $I_A\to\Sigma^{1,1}\mathrm{kq}$ in the proof of Proposition~\ref{prop:twoweightzero} gives the inclusion for one and two factors. To see the equality, lift a given $\mathrm{kq}$-class first modulo its first slice filtration and then modulo its second, by Lemma~\ref{lem:sliceP}(1). The difference comes from $\pi_2 f_2\mathrm{kq}$. By \cite[Lemma 2.33]{RSOlow} its image after multiplying by $\eta$ is generated by symbol multiples of $\eta t^2$, which lift as $\eta$ times sphere classes. A second multiplication kills this difference. This proves \eqref{eq:woodincl}.

We have $S^3_m\subseteq F^1$ by the generators in Lemma~\ref{lem:sliceP}(2). Part (3) and $\nu\in F^1$ therefore imply $J_m\subseteq F^1$. This proves the first equality of the theorem by \eqref{eq:woodincl}. For $F^2$, subtract an element of $\eta^2P_{-m-2}$ by the same argument. The remaining element $v$ belongs to $J_m\cap F^2$.

We show first that $v\in S^3_m$. If $H(m)/12=0$ this follows from Lemma~\ref{lem:sliceP}(3). In the remaining cases $k=\mathbb Q$ and $m=0,1$. Subtract $\nu x$ with the same second slice as $v$, giving an element of $J_m\cap S^3_m$. Every element of this intersection belongs to $F^2$. Indeed for $m=1$ the whole summand $\eta t^2 k_2$ is represented by $k_2^+$, since $\rho^2$ spans the real quotient. For $m=0$ only positive square classes can occur in the $\eta t^2$ summand of the intersection, since $j(\eta t^2[a])$ is $\{-1,a\}$ and its restriction to a real closure detects the sign. In both cases $\eta t^2 V_{m+2}$ lies in $\eta^2 P_{-m-2}+D(m)$. To verify this choose a first-slice lift of $\tau^2 z$ for $z\in V_{m+2}$ and multiply it by $\eta^2$. Its third slice agrees with that of $\eta t^2 z$. Indeed the first-slice classes of $\eta,t$ have coefficients $1,\tau$, and the ordinary product on three copies of the $\alpha_1$ summand gives $\alpha_1^3$ by \cite[Theorem 2.20 and Corollary 2.22]{RSOfirst}. Equivalently multiply first by $\eta$, project to the $\alpha_1^2$ coordinate and then multiply by $\eta$ again. On the second cover the complementary Milnor submodule in \cite[Lemma 3.19]{RSOlow} is killed by $\eta$. The difference thus lies in $D(m)$, which is already in $F^2$.

Consequently $\nu x$ belongs to $F^2$. Lemma~\ref{lem:nuH} forces the zeroth slice of $x$ to vanish modulo $12$. The second slice of $\nu x$ is therefore zero. This proves $v\in S^3_m$. The same intersection argument now puts $v$ in $\eta^2 P_{-m-2}+D(m)$ for $m=0,1$. Over a real closed field the $\eta t^2$ summand in the intersection vanishes, by the sign test for $m=0$ and by $k_2=\langle\rho^2\rangle$ for $m=1$. For $m\ge2$ use $S^3_m=D(m)$. The reverse inclusion follows by multiplicativity. Real realization detects $D(m)$ and kills every $\eta$-multiple on the second stem, so the sum is direct.

Equation \eqref{eq:twohigher} and $\eta\nu=0$ give the last row of the theorem. To check the page bound use Theorem~\ref{thm:positivetwo} also in positive weights. No differential of length at least five leaves the second stem by Theorem~\ref{thm:low}. In filtration four no such differential enters either, so that entry is zero on $E_5$. Lemma~\ref{lem:propagate} propagates zero upward. Below filtration four no further differential can enter.
\end{proof}

For the statements below let $T_m=\eta t^2 k_{m+1}$ and $T_m(B)=\eta t^2 B$ for a subgroup $B\subseteq k_{m+1}$. Let $p_m:S^1_m\to V_m$ be the first-slice coordinate. When a preimage under $\lambda_m$ or $p_m$ occurs, its domain is the indicated slice subgroup. This avoids choosing additive splittings of the full homotopy groups.

\begin{corollary}[The rational field]\label{cor:qtable}
Over $\mathbb Q$, in the notation of Proposition~\ref{prop:twoweightzero},
\begin{align*}
 F^2P_0&=k_4\nu^2\oplus T_0(k_1^+),&
 F^3P_0&=\mathbb F_2\{\eta t^2[2]\}.
\end{align*}
The second summand of $F^2P_0$ is a direct sum of copies of $\mathbb F_2$ indexed by the rational primes, with generators $\eta t^2[p]$. Equivalently the subgroup of the $B_{24}$ coordinate is the group of quadratic characters trivial at the real place. In negative weights the subgroups are given by
\[
\begin{array}{c|c|c|c}
 m& F^1 P_{-m}& F^2 P_{-m}& F^3 P_{-m}\\[2pt] \hline
 1\rule{0pt}{13pt} &\lambda_1^{-1}(k_1^+)& S^3_1+\mathbb F_2\{t^2[2]\}&T_1\\[2pt]
 2 &p_2^{-1}(\mathbb F_2\{\{2\}\})& S^2_2&0\\[2pt]
 3 & S^1_3 &D(3)&0\\
 m\ge4 &D(m)&D(m)&0
\end{array}
\]
Here $S^3_1=D(1)\oplus T_1$, $T_1\simeq k_2/\langle\rho^2\rangle$, and
$S^2_2/D(2)\simeq k_2/\langle\rho^2\rangle$. In the row $m=1$ a change of Milnor--Witt lift in $t^2[2]$ changes the result only by $T_1$. Over a real closed field one has $F^1P_{-m}=F^2P_{-m}=D(m)$ and $F^3P_{-m}=0$ for every $m\ge1$.
\end{corollary}
\begin{proof}
The image of $\eta S^1_{m+1}$ under $\lambda_m$ is $V_{m+1}$ modulo $\rho^2$, by multiplication on the first slice. The image of $\eta^2P_{-m-2}$ under $\lambda_m$ is $U_{m+2}$ modulo $\rho^2$, by multiplication on the zeroth slice. Similarly the third coordinate of $\eta^3P_{-m-3}$ is $U_{m+3}$ modulo $\rho^2$. This last group lifts as $T_m(U_{m+3})$ without a correction in $D(m)$, by the real detection used in the theorem. Also $\eta^2 S^1_{m+2}$ gives $T_m(V_{m+2})$ by the same argument.

In weight zero $U_2=0$, so all of $\eta^2P_{-2}$ comes from $\eta^2 S^1_2$, as $H^{0,2}=0$. This gives the two asserted subgroups by Lemma~\ref{lem:arithmeticU}. By \cite[Lemma 3.19]{RSOlow} the class $\eta t^2$ is the inclusion of the element $-1$ of order two in $\mu_{24}$. Thus its symbol multiples in $B_{24}$ are induced by $\mathbb Z/2\hookrightarrow\mathbb Z/24$ on quadratic characters. The square twist is trivial modulo $24$ since every unit has square one. The norm residue identification in degree one and prime factorization give the description of generators. The use of $D(0)$ as a direct summand makes the subgroup independent of any choice of complement.

For $m=1$ the first-slice quotient is zero. In the $\mathrm{kq}$ slice calculation the coordinate $\lambda_1$ is the $k_1$ component, so $J_1$ has zero coordinate there. Conversely $\ker\lambda_1=S^3_1+J_1$. Indeed the remaining second-slice coordinate maps to $2K_3$ by the integral Bockstein of \cite[Lemma 2.9 and (3.2)]{RSOlow}. Its image is killed by $12$ and $2K_3$ has no such torsion over either field. Thus Lemma~\ref{lem:sliceP}(3) applies. This proves the first entry. The second subgroup contains $S^3_1$ by the theorem and $V_3=k_2^+$. Modulo $S^3_1$ it is generated by $\eta^2 z$ for a zeroth-slice lift $z$ with reduction $\tau^2\{2\}$. Such a lift exists by Lemma~\ref{lem:arithmeticU} and Lemma~\ref{lem:sliceP}(1).

We verify the representative $t^2[2]$ here, since the $\mathbb Z/12$ coordinate of a product cannot in general be discarded. On the second slice $\eta^2 z$ has pair $(\tau^2\{2\},0)$ in the $\alpha_1^2$ and $\mathbb Z/12$ coordinates. For the product of two first-slice classes the projection to the second of these coordinates is induced, after shifts, by a map
\[
 \mathbb Z/2\otimes^{\mathbf L}\mathbb Z/2\longrightarrow
 (\mathbb Z/12)[1]
\]
in the integral derived category by \cite[Theorem 2.20]{RSOfirst}. The maps are generated by the Bockstein of the ordinary product reduced modulo $12$, and by applying the integral Bockstein in the first factor, multiplying modulo two and including into $\mathbb Z/12$. Indeed precomposition with the unit in the first slot detects the first generator and kills the second, while the latter is nonzero on the degree-one Tor term by the two-term resolution of $\mathbb Z/2$. These account for the two groups of order two in the split derived tensor. On $(\tau,\tau)$ the first operation vanishes since $\tau^2$ lifts modulo $24$ by the trivial square twist. The second gives the inclusion of $\rho\tau$ up to sign. Its product with $\{2\}$ vanishes by $\{-1,2\}=0$. Hence $t^2[2]$ gives the same pair, establishing the representative.

For $m=2$, $U_4$ surjects onto $k_2/\langle\rho^2\rangle$ and $U_3$ gives the stated first-slice coordinate. For $m=3$ the first-slice coordinate is all of $V_3$ and $S^2_3=D(3)$. For larger $m$ even $V_m=0$. This proves the remaining rows. For real closed $k$ use $U_l=V_l=0$, Lemma~\ref{lem:arithmeticU} and the vanishing of $H(1)/24$ by the same divisibility argument. The third quotient $T_m$ vanishes for $m\ge1$ in this case.
\end{proof}

\begin{remark}[An independent check in weight zero]
For $a>0$ rational, $\{-1,-1,a\}=0$ in integral $K_3$. Indeed $K_3(\mathbb Q)=\mathbb Z/2$ by the localization calculation, and the ordering detects its generator. It follows directly from $\bar t=a_{11}\rho$ that $[a]t^2$ has zero cobordism Hurewicz image, whence $\eta t^2[a]\in F^2$. Restriction to a real closure excludes the sign class by Proposition~\ref{prop:twoweightzero}. The Hurewicz calculation requires this integral vanishing.
\end{remark}

\begin{corollary}[A two-step hidden extension]\label{cor:hidden12}
Let $k=\mathbb Q$. If $x\in M_{-2}$ lifts a generator of $H(0)/12$ on the zeroth slice, then $\nu x$ has order $24$ and exact Adams filtration one. One has
\begin{equation}\label{eq:hidden12}
 \boxed{\quad 12(\nu x)=\eta t^2[2]\in F^3P_0\setminus F^4P_0.\quad}
\end{equation}
In nonpositive weights the first graded groups are
\[
 \gr_F^1 P_{-m}\simeq
 \begin{cases}
  \mathbb Z/12\{\nu x\}\oplus\mathbb F_2\{\rho\eta t^2\},&m=0,\\
  H(1)/12\oplus (k_1^+/\langle\{2\}\rangle),&m=1,\\
  \mathbb F_2,&m=2,\\
  k_2^+,&m=3,\\
  0,&m\ge4 .
 \end{cases}
\]
Here $H(1)/12\simeq\bigoplus_p\mathbb Z/\gcd(12,p^2-1)$ noncanonically, over finite primes $p$.
\end{corollary}
\begin{proof}
Localization as in Lemma~\ref{lem:arithmeticU} gives $H(0)=H^{1,2}(\mathbb Z,\mathbb Z)$, a finite cyclic group by \cite[Theorem 10.1]{KRO}. Its subgroup killed by $24$ is $\mathbb Z/24$ by the coefficient sequence, since $H^{0,2}(\mathbb Q,\mathbb Z)=0$ and the square twist modulo $24$ is trivial. Thus $H(0)/24$ and $H(0)/12$ are cyclic of the indicated orders. By \cite[Theorem 5.8]{RSOlow} and Lemma~\ref{lem:sliceP}(3),
\[
 J_0/D(0)\simeq H(0)/24,\qquad
 J_0/(J_0\cap S^3_0)\simeq H(0)/12 .
\]
The element $\nu x$ maps to a generator in the second quotient, so it has order $24$ already modulo $D(0)$. Its order divides $24$ by $24\nu=0$. Lemma~\ref{lem:nuH} gives its exact filtration.

The kernel of the surjection between these cyclic quotients has order two. Its nonzero class is represented by $\eta t^2[2]$, since $\{-1,2\}=0$ gives membership in $J_0$ and Corollary~\ref{cor:qtable} detects it modulo $D(0)$. Thus \eqref{eq:hidden12} holds modulo $D(0)$. Both sides map to zero under real realization, which detects $D(0)$, so equality holds in $P_0$. In particular $F^2$ and $F^3$ have the same intersection with the cyclic summand generated by $\nu x$.

For $m=0$, $\eta P_{-1}=T_0$ by the presentation of the second cover in \cite[Lemma 3.19]{RSOlow}, since $P_{-1}=S^2_1$. Its image modulo $F^2$ is the sign class, independent of $J_0$ by restriction to a real closure and projection to $\mathrm{kq}$. For $m=1$ the projection $\lambda_1$ gives the quotient $k_1^+/\langle\{2\}\rangle$, with kernel $H(1)/12$ by the proof of Corollary~\ref{cor:qtable}. Multiplication by $t^2$ on symbol lifts gives an additive section, since changing lifts or adding symbols produces only elements of $T_1\subset F^2$. The remaining cases follow directly from the table.

Finally $H^{2,3}(\mathbb Z,\mathbb Z)=0$ and $H^{3,3}(\mathbb Z,\mathbb Z)\to K_3(\mathbb Q)$ is injective by the same localization sequence. Thus $H(1)$ is the direct sum of $H^{1,2}(\mathbb F_p,\mathbb Z)$ over finite primes. Reduction modulo $12$ gives the displayed groups.
\end{proof}

\subsection{Hopf torsion of the sphere in all weights}\label{sec:unif}

For the rest of this section let $k$ be \emph{any} field of characteristic zero. In particular we drop the hypothesis on virtual dimension. Write
\[
 G_h(Z)_w=\pi_{h+w,w}Z,\qquad G_h(Z)=\bigoplus_{w\in\mathbb Z}G_h(Z)_w,
 \qquad E=\mathbf1[\eta^{-1}].
\]
The goal is to bound the kernel of $G_h(\mathbf1)\to G_h(E)$ simultaneously in all weights. The range in the effective tower will depend only on $h$. A separate Witt ring argument will control the kernel that remains after applying an effective cover to $E$.

\subsubsection{Effective covers and the telescope}

\begin{lemma}\label{lem:highslice}
Put $K=\mathbf1/\eta$. For $h\ge0$ one has
\[
 G_i(f_j K)=0\quad(i\le h,\ j>2h).
\]
Consequently the canonical map
\begin{equation}\label{eq:coveriso}
 G_h(f_j\mathbf1)\longrightarrow G_h(f_j E)
\end{equation}
is an isomorphism for $j\ge2h+2$.
\end{lemma}
\begin{proof}
Write $D_q$ for the integral normalized classical Lazard cobar complex in internal degree $2q$, with cohomological grading. For $q>0$ the slice $s_q K$ is $\Sigma^{2q,q}H\mathbb Z$ tensored with a complex
\[
 B_q=\operatorname{cofib}\bigl(D_{q-1}[-1]\xrightarrow{\alpha_1}D_q\bigr)
 \quad\text{in }D(\mathbb Z).
\]
Indeed the source of the map on slices is $\Sigma^{1,1}s_{q-1}\mathbf1$. Under \cite[Theorems 2.12 and 2.20 and the discussion preceding Corollary 2.22]{RSOfirst}, its map is multiplication by the class of $\eta$, the one-bar class $[b_1]$. This is a statement about the map on slices, including its derived coefficient operation.

The cohomology exact sequence of this cone compares with that of \eqref{eq:hopfext}. More precisely, it has outer groups
\[
 \operatorname{coker}\bigl(H^{s-1}(D_{q-1})\xrightarrow{\alpha_1}H^s(D_q)\bigr),\qquad
 \ker\bigl(H^s(D_{q-1})\xrightarrow{\alpha_1}H^{s+1}(D_q)\bigr).
\]
These are also the outer groups in the cobar cohomology exact sequence for $Q$ in half-degree $q$, with its top cell in half-degree one. Proposition~\ref{prop:extline} with $M=L$, $a=0$, thus kills both when $q<2s$. This argument uses the complex-level multiplication, not a splitting of the integral cohomology of the slices. Thus $H^s(B_q)=0$ for $s>\lfloor q/2\rfloor$. These are bounded complexes of finite free groups before taking cohomology. The finite Postnikov filtration of $B_q$ gives pieces
$\Sigma^{2q-s,q}H(H^s B_q)$, of homotopy connectivity at least $q-s$. Hence $G_i(s_q K)=0$ for $i<\lceil q/2\rceil$.

We justify passage from slices to covers. The spectrum $K$ has a finite cell presentation, is killed by $\eta^2$, and is slice complete by \cite[Proposition 3.49 and Theorem 3.50]{RSOfirst}. These results apply over every characteristic-zero field. Thus $f_j K$ is the limit over $b>j$ of $f_j K/f_b K$, where the slash denotes a cofiber. For $j>2h$ every finite segment has zero groups through stem $h$. The Milnor exact sequence for the limit requires in addition control in stem $h+1$. For a fixed bidegree the transition has fiber $s_bK$, which is at least $\lceil b/2\rceil$-connective; hence the transitions in stem $h+1$ are isomorphisms once $b>2(h+1)$. The adjacent derived limit vanishes. No finite virtual cohomological dimension assumption is used.

Effective covers commute with filtered colimits, as the effective subcategories are generated by compact objects that are compact in the ambient category. Twisting the generators gives
\[
 f_j E\simeq\operatorname*{colim}_{a\ge0}
       \Sigma^{-a,-a}f_{j+a}\mathbf1.
\]
The cofiber of transition $a\to a+1$ is $\Sigma^{-a-1,-a-1} f_{j+a+1}K$ by exactness of the cover. For $j\ge2h+2$ we have $j+a+1>2(h+1)$ for every $a\ge0$, so both stems $h,h+1$ of this cofiber vanish. The adjacent stem is needed for injectivity in stem $h$. Compactness of the test spheres proves \eqref{eq:coveriso}. The formula uses the varying covers $f_{j+a}$ at successive stages. A telescope with $f_j$ held fixed on the untwisted sphere would not justify the assertion.
\end{proof}

\subsubsection{Divisibility inside the fundamental ideal}

Keep the convention $I^b=W(k)$ for $b\le0$.
\begin{lemma}\label{lem:wittint}
For $a\ge0$ and $l\in\mathbb Z$ one has
\begin{equation}\label{eq:wittint}
 I^l\cap 2^a W(k)=2^a I^{l-a}.
\end{equation}
The equality persists under localization at two.
\end{lemma}
\begin{proof}
The cases $a=0$ and $l\le a$ follow from $2\in I$. Suppose $l>a>0$. On $I^b/I^{b+1}=k_b$ multiplication by $2^a$ has leading term multiplication by the symbol $\rho^a$, since $2$ is the one-fold Pfister form for $-1$. We will lift every element of
$\ker(\rho^a:k_b\to k_{b+a})$ to an element of $I^b$ killed by $2^a$.

If $\rho^a=0$, the corresponding $a$-fold Pfister form lies in $I^{a+1}$ and is hyperbolic by the Arason--Pfister dimension theorem. Thus $2^aW(k)=0$. Otherwise the kernel in degree zero is zero. In positive degrees \cite[Theorem 3.3]{OVV} says that the kernel ideal is generated by degree-one elements $\{u\}$ in the kernel. For each such element the Pfister form
$\langle\!\langle -1,\ldots,-1,u\rangle\!\rangle$
has trivial symbol, so the same dimension theorem makes it zero in the Witt ring. Hence $\langle\!\langle u\rangle\!\rangle\in I$ is a lift annihilated by $2^a$. Taking products with arbitrary lifts from $I^{b-1}$ and adding proves the assertion.

If $2^a x\in I^l$ and $x\in I^b$ with $0\le b<l-a$, its leading class lies in this kernel. Subtract a lift as above, keeping $2^a x$ fixed and moving $x$ into $I^{b+1}$. After finitely many steps $x\in I^{l-a}$. The reverse inclusion follows from $2\in I$, and exactness of localization preserves the intersection.
\end{proof}

\subsubsection{The effective cover of the periodic sphere}

Use $2$-local coefficients in this subsection. Let $\mathrm{kw}$ be connective Witt theory with Bott class $\beta$ of stem four and weight zero in the $\eta$-periodic convention. Put $B=f_0\mathrm{kw}$ and $Z=f_0 E_{(2)}$. We use the fiber sequences of \cite[(6.3), Theorems 7.8 and 8.1]{BH},
\begin{equation}\label{eq:kwseq}
 \Sigma^{4,0}\mathrm{kw}\xrightarrow{\beta}\mathrm{kw}\to\mathrm{HW},
 \qquad E_{(2)}\to\mathrm{kw}\xrightarrow{\varphi}\Sigma^{4,0}\mathrm{kw}.
\end{equation}
Here $\mathrm{HW}$ is the homotopy module $W[\eta^{\pm1}]$. In every weight the group in stem $4n\ge0$ of $\mathrm{kw}$ is $W_{(2)}\beta^n$, with the powers of $\eta$ implicit. For $n\ge1$ the map $\varphi$ on this group is multiplication by $9^n-1$, up to a unit, into the preceding Bott degree. Put $a_n=v_2(9^n-1)=3+v_2(n)$.

\begin{lemma}\label{lem:kwB}
The spectrum $B$ is connective. In weight $w$ the map $G_0(B)_w\to G_0(\mathrm{kw})_w$ identifies with $I^{-w}_{(2)}\hookrightarrow W_{(2)}$. For $n\ge0$ and $x\in G_{4n}(B)_w$ one has
\[
 \eta^n x=\beta^n u,\qquad u\in G_0(B)_{w+n}.
\]
In particular $\eta^n$ kills the kernel of $G_{4n}(B)\to G_{4n}(\mathrm{kw})$. In degrees $4n+r$ for $1\le r\le3$, $\eta^{n+1}$ kills the whole group of $B$.
\end{lemma}
\begin{proof}
By \cite[Proposition 4]{BacSlices} the effective cover preserves connectivity. The natural map from the Witt homotopy module $K^W_*$ to $\mathrm{HW}$ is the inclusion $I^{-w}\subset W$ in weight $w$, an isomorphism in weight zero. It gives an equivalence on applying $f_0$, since the effective right adjoint is $t$-exact for the effective homotopy structure and its homotopy sheaves are detected in weight zero. By \cite[Theorem 17]{BacSlices}, $f_0\mathrm{HW}$ therefore has zeroth homotopy module $K^W_*$, and its positive homotopy modules agree with those of $H\mathbb F_2$ by a map of spectra. In particular the positive ones are killed by $\eta$.

Apply $f_0$ to the first sequence of \eqref{eq:kwseq}. It commutes with ordinary suspensions. This proves the assertion in degree zero. Each positive-stem class in $B$ becomes a Bott multiple upon multiplication by $\eta$. Iterate until the remaining stem is zero or negative. In degree $4n$ the residual class is detected in $W_{(2)}$, which proves the kernel assertion since multiplication by $\beta^n$ is an isomorphism from degree zero to degree $4n$ in $\mathrm{kw}$. The maps denoted by $\beta$ on $B$ throughout are applications of $f_0$ to the indicated maps.
\end{proof}

Define an integer $c_h$ for each $h\ge0$ by
\begin{equation}\label{eq:chbound}
 c_{4n}=2n,\qquad c_{4n+1}=c_{4n+2}=2n+1\quad(n\ge0),\qquad
 c_{4n-1}=3n-2+a_n\quad(n\ge1).
\end{equation}

\begin{proposition}\label{prop:periodicbound}
The kernel of $G_h(Z)\to G_h(E_{(2)})$ is killed by $\eta^{c_h}$.
\end{proposition}
\begin{proof}
Applying $f_0$ to the second sequence of \eqref{eq:kwseq} and comparing with the original gives a map of short exact sequences. Its upper row is
\[
 0\longrightarrow\operatorname{coker}\bigl(G_{h+1}(B)\to G_{h-3}(B)\bigr)
 \longrightarrow G_h(Z)\longrightarrow
 \ker\bigl(G_h(B)\to G_{h-4}(B)\bigr)\longrightarrow0 .
\]
The lower row uses $\mathrm{kw}$ and $E_{(2)}$. The exponent for the kernel on the middle term is bounded by the sum of exponents for the two outer kernels, by exactness.

If $h=4n$, the right kernel costs $n$ by Lemma~\ref{lem:kwB}. The left one costs at most $n$ since $h-3=4(n-1)+1$ for $n>0$, and the negative group vanishes when $n=0$. For $h=4n+1,4n+2$ the two costs are at most $n+1$ on the right and $n$ on the left.

For $h=4n-1$ the right cost is $n$. On the left let $y\in G_{4n-4}(B)_w$ represent an element in the kernel on cokernels. Its image in $W_{(2)}$ belongs to $2^{a_n}W_{(2)}$ by the lower row. By Lemma~\ref{lem:kwB},
\[
 \eta^{n-1} y=\beta^{n-1}u,\qquad
 u\in I^l_{(2)}\cap 2^{a_n}W_{(2)},\qquad l=-w-n+1 .
\]
The equality on coefficients uses the identification of the twists via $\eta$ in the periodic theory. By Lemma~\ref{lem:wittint} write $u=(9^n-1)v$ (absorbing a unit in the choice of generator), with $v\in I^{l-a_n}_{(2)}$. This is a class in $G_0(B)_{w+n-1+a_n}$. Subtract the image of $\beta^n v$ under $f_0\varphi$ from $\eta^{n-1+a_n}y$. The result maps to zero in $G_{4n-4}(\mathrm{kw})$, so another $n-1$ powers of $\eta$ kill it. This bounds the left cost by $2n-2+a_n$ and gives \eqref{eq:chbound}. Only the coefficient formula in periodic Witt theory was used for $\varphi$.
\end{proof}

\begin{theorem}[Uniform Hopf torsion]\label{thm:uniftorsion}
Over every characteristic-zero field the $\eta$-power torsion in $G_h(\mathbf1)$ is annihilated by $\eta^{N(h)}$, where one may take
\begin{equation}\label{eq:Nbound}
 N(0)=1,\qquad N(1)=N(2)=4,\qquad
 N(h)=2h+2+c_h\quad (h\ge3).
\end{equation}
In particular the two spectral sequences of the sphere converge strongly to its $\eta$-completion, with the ordinary group completion formula \eqref{eq:adic} in all bidegrees.
\end{theorem}
\begin{proof}
First work at two. Put $j=2h+2$. Multiplication by $\eta^j$ factors through $f_j\mathbf1$ as a map from $\Sigma^{j,j}\mathbf1$. For a class killed by a power of $\eta$, the resulting lift of its $\eta^j$-multiple is itself killed by a power of $\eta$, by linearity of the map of spectra. Under \eqref{eq:coveriso} this lift gives a class in $G_h(f_j E)$ whose image in $G_h(E)$ vanishes. Twisting gives
$f_j E\simeq\Sigma^{j,j}f_0(\Sigma^{-j,-j}E)\simeq\Sigma^{j,j}f_0 E$,
compatibly with the maps into $E$ using periodicity. Proposition~\ref{prop:periodicbound} kills the lift by $\eta^{c_h}$. The same bound on the original multiple follows by projecting back to the sphere. Localization commutes with the covers by compact generation.

For an integral torsion class $x$ with $\eta^b x=0$, $b\ge1$, the element $\eta x$ is killed by $2^{b-1}$ using $\eta(2-\eta\rho)=0$: iterate $2$ on the image of $\eta$ as $\eta\rho$ to obtain $2^{b-1}\eta x=0$. Thus $\eta^m x$ for $m\ge1$ has no odd-primary obstruction to detecting its vanishing by localization at two. This proves the bound $2h+2+c_h$ in every stem. In stem zero the pullback description of Milnor--Witt theory makes every $\eta$-torsion element zero after one multiplication. In stems one and two use only the effective-cover presentations of \cite[(3.1) and Lemma 3.19]{RSOlow}: $\eta^3G_1(f_1\mathbf1)=0$ from the generators $t,\nu$ and their relations, and $\eta^2G_2(f_2\mathbf1)=0$ from the extension of two Milnor modules. Factoring $\eta$ and $\eta^2$ through $f_1\mathbf1$ and $f_2\mathbf1$, respectively, kills the entire two stems by $\eta^4$. This part of the proof does not use any page bound or convergence conclusion for these stems.

The towers of torsion groups in \eqref{eq:torsionses} are thus pro-zero: the transition across $N(h)$ indices is multiplication by $\eta^{N(h)}$ on an $\eta$-power torsion element in the same stem, possibly a different weight. Corollary~\ref{cor:torsion} gives strong convergence. Applying \eqref{eq:torsionses} also in the adjacent degree gives \eqref{eq:adic} by the Milnor sequence, without a bound on virtual dimension.
\end{proof}

\begin{corollary}\label{cor:highweight}
For $h\ge0$ and $w\ge2h+2$ one has
\[
 G_h(\mathbf1)_w\xrightarrow{\ \simeq\ }G_h(E)_w .
\]
\end{corollary}
\begin{proof}
Test \eqref{eq:coveriso} with $j=2h+2$. The sphere $S^{h+w,w}$ is $j$-effective for $w\ge j$, so both cover maps induce isomorphisms on the indicated group by the defining adjunction. This does not claim that $f_j\mathbf1$ becomes periodic without a bound on the stem. For related high-weight comparisons see \cite[Corollary 4.9]{OR} and \cite[\S5]{RSOlow}.
\end{proof}

\subsection{A page bound depending only on the stem}\label{sec:pages}

The main point is to control boundaries at arbitrarily large filtration even when $\eta$ is nonnilpotent. We use $F^s G_h(C(\mathbf1))_w$ with the shifted weights understood. The proof of Theorem~\ref{thm:bottom} now applies over every field in this section. Its convergence and completion inputs are supplied by Theorem~\ref{thm:uniftorsion}, and its remaining ingredients are the diagonal cobar calculation and the Milnor--Witt pullback. In particular $\alpha$ detects $\eta$ and is a permanent cycle. This order of the argument avoids using page stationarity in the torsion estimate.

\begin{lemma}[Propagation on every page]\label{lem:allprop}
For $r\ge2$ and $h\ge0$, the map
\[
 \alpha:\mathcal E_r^s(h,w)\longrightarrow\mathcal E_r^{s+1}(h,w+1)
\]
is onto for $s\ge h$ and injective for $s\ge h+r$.
\end{lemma}
\begin{proof}
The base is \eqref{eq:etaLES}. Suppose the assertions hold on page $r$ for all stems. If $\alpha x$ is a cycle with $x$ in filtration $s\ge h$, then $\alpha d_r x=0$. The target of $d_r x$ is in stem $h-1$, filtration $s+r\ge h-1+r$, where the map is injective. For $h=0$ the target is zero. Thus every lift by $\alpha$ of a cycle in this range is a cycle. This proves surjectivity on page $r+1$.

For injectivity suppose $s\ge h+r+1$ and $\alpha x=d_r y$. The element $y$ in stem $h+1$ lifts by $\alpha$ from filtration $s-r\ge h+1$. Subtract the differential of such a lift from $x$, adjusting the sign by the Leibniz rule. The remainder is killed by $\alpha$ and hence zero on page $r$. This proves injectivity on page $r+1$.
\end{proof}

\begin{lemma}[Torsion and filtered lifting]\label{lem:torsionlift}
In a fixed stem $h$ let $N$ annihilate Hopf torsion in the sense that all $\eta$-power torsion in $G_h(\mathbf1)$ is killed by $\eta^N$. The same assertion holds for $G_h(C(\mathbf1))$. If there are no outgoing differentials on this stem from page $q$ onward, then
\begin{align}
 F^{s+1}G_h(C(\mathbf1))_{w+1}
 &=\eta F^s G_h(C(\mathbf1))_w \qquad(s\ge h),\label{eq:etasat}\\
 \alpha:\mathcal E_\infty^s(h,w)&\longrightarrow
       \mathcal E_\infty^{s+1}(h,w+1)
       \quad\text{is injective for }s\ge h+N.\label{eq:stableinj}
\end{align}
\end{lemma}
\begin{proof}
For the first assertion use the ordinary completion formula of Theorem~\ref{thm:uniftorsion}. Suppose $\eta^b x=0$ in the completed group. Given $l\ge1$ lift the component of $x$ modulo $\eta^{l+b}$ to an element $z$ of the original group. Then $\eta^b z=\eta^{l+b}v$ for some $v$ in weight $w-l$. Thus $z-\eta^l v$ is killed by $\eta^b$ and hence by $\eta^N$. This proves $\eta^N x=0$ modulo $\eta^l$ for every $l$, as required.

In the absence of outgoing differentials the maps from page $q$ to the infinite page on this stem are quotient maps. They commute with $\alpha$, so Lemma~\ref{lem:allprop} implies surjectivity on the associated graded for $s\ge h$. To lift an element of $F^{s+1}$ choose an element of $F^s$ one weight lower whose $\eta$-multiple has the prescribed leading term. Repeat with the error in $F^{s+2}$, choosing a correction in $F^{s+1}$ in that same lower weight. All corrections remain in weight $w$, although their filtration increases. The series converges by completeness. Multiplication by $\eta$ is continuous since it raises filtration, and separation identifies the resulting image with the given element. This proves \eqref{eq:etasat}.

For $s=h+a$, $a\ge N$, write a putative kernel representative as $x=\eta^a y$, with $y\in F^h$. If $\eta x\in F^{s+2}$, then $\eta^{a+1}y=\eta^{a+2}z$ for some $z\in F^h$ one weight lower than $y$. The element $y-\eta z$ is Hopf torsion, so $\eta^a(y-\eta z)=0$. Consequently $x\in F^{s+1}$. This proves \eqref{eq:stableinj}.
\end{proof}

\begin{theorem}[Uniform stationarity for the sphere]\label{thm:stempage}
Let $k$ have characteristic zero. In the notation of \eqref{eq:chbound} set
\begin{align}
 R(0)&=2,\qquad R(1)=5,\qquad R(2)=7,\nonumber\\
 R(h)&=\max\{R(h-1),\,3h+3+c_h\}\qquad(h\ge3).\label{eq:Rh}
\end{align}
For every $h\ge0$, weight $w$ and filtration $s$,
\begin{equation}\label{eq:stableall}
 \mathcal E_{R(h)}^s(h,w)=\mathcal E_\infty^s(h,w).
\end{equation}
The corresponding Chow page is $C_{R(h)-1}$. In particular $R(h)\le4h+4$ for every $h\ge0$. The equality \eqref{eq:etasat} holds in every stem. Over $\mathbb Q$ one may take $R(2)=R(3)=5$, with the latter page optimal. Over a real closed field one may take $R(1)=R(2)=3$ and $R(3)=5$.
\end{theorem}
\begin{proof}
We first prove the uniform bound \eqref{eq:Rh}, independently of the sharper estimates over individual fields. Suppose all entries in stem $h-1$ have stabilized by page $q$, so there are no outgoing differentials on stem $h$ from that page on. Set $m=h+N(h)$ and $p=\max(q,m+1)$. For clarity, fix a Chow degree $n$ when propagating by $\alpha$. Moving from filtration $m+b$ down to $m$ lowers the weight by $b$ and preserves the stem. The induction hypothesis covers every one of these weights. In filtration $m$ or below no differential of length at least $p$ can enter, so page $p$ is already the infinite page there. In filtration $m+b$ with $b>0$, any element on page $p$ is $\alpha^b y$ with $y$ in filtration $m$ by Lemma~\ref{lem:allprop}. Its image on the infinite page is zero only if the image of $y$ is zero, by Lemma~\ref{lem:torsionlift}. Indeed the intervening filtrations start at $h+N(h)$, including the endpoint in \eqref{eq:stableinj}. The image of $y$ identifies with $y$ itself. Thus the quotient from page $p$ is injective in every filtration and is already surjective. No finite generation or prior stationarity at large weights is needed.

The base is the diagonal calculation, whose convergence input has now been proved without the virtual dimension hypothesis. To separate the small-stem improvements from the induction, first apply the argument with $N(1)=N(2)=4$; it yields pages $6,7$. The groups of the completed sphere in stems one and two identify with the uncompleted groups since $\eta^4$ annihilates both, by the ordinary completion formula. The description $F^1 M_w=\eta M_{w-1}+\nu(K_{2-w}/24)$ in Theorem~\ref{thm:low} depends only on the unit to $\MGL$, the low-stem group calculation and the Wood sequence. Hence it holds without the virtual dimension bound. Using Lemma~\ref{lem:torsionlift} for $h=1$ gives $F^4M=\eta^3F^1M=0$, since $\eta\nu=0$. The diagonal has stabilized on page two, so no outgoing differential remains in stem one. No differential of length at least five can enter filtration four. Thus filtration four on page five is already zero, and surjectivity on this finite page kills every higher filtration. This gives $R(1)=5$ as a sufficient bound. The unrefined page seven in stem two suffices here. In higher stems substitution of \eqref{eq:Nbound} gives \eqref{eq:Rh}. For the linear estimate use $c_h\le h+1$: for $h=4n-1$ this is $3n+1+v_2(n)\le 4n$ by $v_2(n)\le n-1$ (including $n=1$); the other three residue classes are immediate. The maximum in \eqref{eq:Rh} thus stays at most $4h+4$ by induction. The improvements over $\mathbb Q$ follow from Theorems~\ref{thm:Psecond} and~\ref{thm:Qsharp}. For real closed fields use Theorem~\ref{thm:rc} in stem one and Theorem~\ref{thm:real4} below in stems two and three. The proof over real closed fields uses Lemma~\ref{lem:allprop} on finite pages and strong convergence from Theorem~\ref{thm:uniftorsion}. It is independent of the present induction.
\end{proof}

\begin{remark}[Numerical bounds and scope]
The sufficient Adams pages in \eqref{eq:Rh} begin as follows.
\[
 \begin{array}{c|rrrrrrrrr}
 h&0&1&2&3&4&5&6&7&8\\ \hline
 R(h)&2&5&7&16&17&21&24&32&32
 \end{array}
\]
The jumps at $4n-1$ reflect division by $9^n-1$ inside the Witt filtration. These are sufficient bounds. The general bound need not be sharp. For instance, the recursion gives $R(3)=16$, whereas page five is optimal over real closed fields and over $\mathbb Q$. The last actual differential into stem three over general fields remains to be determined. Sections~\ref{sec:third}--\ref{sec:proofH} settle its length for these two cases. Other questions include the sharp growth of $R(h)$ and the corresponding bounds for families of inputs with controlled attaching maps. Corollary~\ref{cor:moore} rules out a stem-only bound for arbitrary compact spectra even in a fixed cell range. The characteristic-zero assumption in the argument above enters in particular through the kernel-ideal theorem used in Lemma~\ref{lem:wittint}.
\end{remark}

Theorems~\ref{thm:uniftorsion} and~\ref{thm:stempage} prove Theorem~\ref{thm:intro-uniform}, with the more precise exponent and page bounds in \eqref{eq:Nbound} and \eqref{eq:Rh}.

\section{Proof of Theorem F: optimal pages over real closed fields}\label{sec:third}

We use the integral Adams--Novikov sequence of the sphere. Throughout this section $k$ is real closed. Write $S$ for the filtration-one class of the algebraic Hopf map $\sigma\in\pi_{7,4}\mathbf1$. We retain the notation of Subsection~\ref{sec:arithmetic}, in particular $a=a_{11}$, $\bar t=a\rho$ and $\gamma=a^2\rho$. We number pages as in \eqref{eq:Chow-index} and \eqref{eq:page}.

\begin{theorem}\label{thm:real4}
Let $k$ be real closed. In every weight the second and third stems satisfy
\[
 \mathcal E_3^s(2,w)=\mathcal E_\infty^s(2,w),\qquad
 \mathcal E_5^s(3,w)=\mathcal E_\infty^s(3,w).
\]
Both uniform pages are optimal. For all $j\ge0$ one has the nonzero differentials
\begin{align}
 d_2(\alpha^j\bar t\zeta)&=\alpha^{j+3}\bar t^{\,2},&
 d_2(\alpha^j\rho\bar t\zeta)&=\alpha^{j+3}\rho\bar t^{\,2},\label{eq:out3}\\
 d_4(\alpha^j\zeta^2)&=\alpha^{j+5}\rho^3 S. \label{eq:in3}
\end{align}
In Chow indexing the differentials are $d_1^C$ and $d_3^C$, and the optimal pages are $C_2$ and $C_4$, respectively. For $w\ge8$ the completed group in stem three is cyclic of order eight. Its only nonzero Adams graded pieces are
\begin{equation}\label{eq:3gr}
 \gr_F^{w-3+i}G_3(C(\mathbf1))_w
 =\mathbb F_2\{\alpha^{w-4+i}\rho^i S\},\qquad 0\le i\le2 .
\end{equation}
Here $C(\mathbf1)$ denotes the completed sphere, as in Subsection~\ref{sec:pages}.
\end{theorem}

Guillou and Isaksen \cite{GI} calculated the order of the $\eta$-inverted real motivic stem at two using the motivic Adams spectral sequence. The $\alpha_1$-periodic \emph{slice} sequence of \cite[Theorems 4.2 and 4.5]{OR} organizes differentials from $\alpha_5$ to multiples of $\alpha_4$ by powers of $\rho$. The pattern $\rho^3\alpha_4$ is already suggested by that calculation and by the order eight in \cite[Theorem 8.1]{BH}. Our calculation locates the boundary on the integral $\MGL$-based pages, including the first unlocalized source, and treats all weights for stationarity. We do not identify the slice and Chow towers.

\subsection{The size of the completed group}
\begin{lemma}\label{lem:eight}
For $k$ real closed and $w\ge8$, the map from the sphere to its completion induces an isomorphism on the $2$-primary subgroup in stem three, and the completed group is $\mathbb Z/8$.
\end{lemma}
\begin{proof}
Corollary~\ref{cor:highweight} and \cite[Theorem 8.1]{BH} give $G_3(\mathbf1)_w\simeq\mathbb Z/8\oplus\mathbb Z/3$ in these weights, using $W(k)=\mathbb Z$ and $\pi_3^s=\mathbb Z/24$. In the ordinary completion formula \eqref{eq:adic} the successive quotients are quotients of this finite group. The odd part is in every image of $\eta^l$, since $\eta\rho$ acts by $2$ in these weights and $(\eta\rho)^l$ factors through $\eta^l$.

We must check that the $2$-part survives. For $v\le-4$ the image of $G_3(\mathbf1)_v$ in $G_3(E_{(2)})_v$ factors through $G_3(Z)_v$ by effectivity of $\mathbf1$. After one multiplication by $\eta$ the projection of this lift to $G_3(B)_{v+1}$ vanishes by Lemma~\ref{lem:kwB}. It thus comes from $G_0(B)_{v+1}$ by \eqref{eq:kwseq} after applying $f_0$. Under passage to the periodic sequence its image is the reduction of an element of
\[
 I^{-v-1}_{(2)}=2^{-v-1}\mathbb Z_{(2)}\subset 8\mathbb Z_{(2)}
 \quad\text{in}\quad W_{(2)}/8.
\]
It is zero. Since $\eta$ is invertible there, the image was already zero in weight $v$. Taking $v=w-l\le-4$ shows that the image of $\eta^l$ has zero $2$-part in weight $w$. This proves the assertion, including the claim about completion.
\end{proof}

\subsection{Keeping the Chow degree fixed}
Put $n=s+h-w$ and abbreviate
\[
 D_r^{s}(h,n)=\mathcal E_r^s(h,s+h-n),\qquad
 B_r(h,n)=\operatorname*{colim}_{s,\alpha} D_r^{s}(h,n).
\]
Here $B_r(h,n)$ denotes a group, unrelated to the spectrum $B$ of Subsection~\ref{sec:unif}. The differential has degrees $(r,-1,r-1)$ in $(s,h,n)$. All terms with $n<0$ vanish by the slice description of $\MGL$ over a field. In the colimit we suppress the invertible $\alpha$. The groups have exponent two by \eqref{eq:2line}. Signs in commuting differentials past $\alpha$ have no effect there. Exactness of filtered colimits computes $B_{r+1}$ as the homology of $B_r$. By Lemma~\ref{lem:allprop} the map $D_r^{s}\to B_r$ is an isomorphism for $s\ge h+r$. We will only take this colimit on finite pages.

Write $M_n=\pi_{2*+n,*}A$ in this section and $H^{p,q}=H^{p,q}(k,\mathbb Z)$. For a coefficient comodule $N$ put
\[
 \mathcal H^{s,q}(N)=\Ext_\Gamma^{s,2q}(L,N),\qquad
 D_2^s(h,n)=\mathcal H^{s,w}(M_n),\qquad w=s+h-n.
\]
Thus $q$ is half the internal degree. Removing the shift $\langle-n\rangle$ from a coefficient replaces $w$ by $q=w+n=s+h$. Localized cohomology means cobar cohomology with $\alpha$ inverted and its powers suppressed.

\begin{lemma}\label{lem:lowbands}
Through $n=2$ one has, with $z$ the image of $\zeta$,
\begin{align*}
 B_2(*,0)&=H:=\mathbb F_2[z,S]/(S^2),\qquad |z|=2,\quad |S|=3,\\
 B_2(*,n)&=\rho^n\mathbb F_2[a,S]/(S^2)\quad(n=1,2),\qquad |a|=1,\quad a^2=z .
\end{align*}
In the last formula $a$ denotes a coefficient modulo two. In Chow degree three one has
\[
 B_2(3,3)=\mathbb F_2\{\rho^3 S\},\qquad
 0\ne \rho\bar t^{\,2}\in B_2(2,3).
\]
\end{lemma}
\begin{proof}
The first ring follows from \cite[Corollary 7.3]{AM}, using the $2$-typical presentation of the Lazard Hopf algebroid at two. Lemma~\ref{lem:sources} identifies $\alpha_3$. To fix the class corresponding to $\alpha_4$, take the algebraic Hopf map over $\mathbb Q$. Its orientation image vanishes since $\pi_{7,4}A=0$, so it has a first Adams lift. On Chow degree zero, complex realization identifies the coefficient cobar complex with the classical one by the universal orientation. The realized Hopf map is detected by $\alpha_4$ at two, as recalled in \cite[\S8]{AM}. Hence its first-filtration class is a cycle on every page and maps to the stated generator. Base change from $\mathbb Q$ preserves this class over every field here, since the Chow-degree-zero complex is unchanged. No embedding of $k$ into $\mathbb C$ is needed.

For $L/2$, the coefficient sequence and $2\alpha=0$ give a copy of $H$ and a complementary copy $aH$. Indeed the Bockstein takes $a$ to $\alpha$ by the cobar unit formula, and is linear over the integral cohomology. Reducing the cocycle for $\zeta$ gives $a^2[b_1]$. Consequently the localized ring is $\mathbb F_2[a,S]/(S^2)$. Multiplication by $a$ there is injective, so the sequence for the invariant element $a$ modulo two gives
\begin{equation}\label{eq:height2}
 \alpha^{-1}\Ext_\Gamma(L,L/(2,a))\big|_{\alpha=1}
       =\mathbb F_2[S]/(S^2).
\end{equation}
For $m>0$ the Milnor group $K_m$ is the sum of the order-two subgroup generated by $\rho^m$ and a uniquely $2$-divisible group. Indeed the sign generates reduction modulo two and all $2$-torsion, by the coefficient sequence and the Bockstein on $\tau\rho^{m-1}$. The kernel of reduction is uniquely $2$-divisible. Its localized cohomology is zero. Lemma~\ref{lem:lowcoeff} now proves the assertions in degrees one and two.

Put $J=H^{1,2}$, $U_3=L\langle-3\rangle\otimes K_3$ and $V_3=L\langle-2\rangle\otimes J$ for the two terms in the slice calculation of $M_3$. In this section $U_3$ and $V_3$ denote comodules. In the notation of \eqref{eq:coefficientproj} one obtains an exact sequence
\begin{equation}\label{eq:M3exact}
 0\longrightarrow U_3\longrightarrow M_3\longrightarrow V_3\longrightarrow0 .
\end{equation}
Indeed, the two nonzero slots are the symbol slot $H^{3,3}$ and $H^{1,2}$. The first possible incoming relation on the former has source $H^{0,2}=0$ by \cite[Remark 2.39]{RSOlow}. All other possible sources vanish in weights one and zero. The symbol classes are primitive and the generators of the quotient lift from the sphere by \eqref{eq:positive1}, giving the indicated coactions.

Write $h^{*,*}=\mathbb F_2[\tau,\rho]$ for mod-two motivic cohomology. The group $J$ is $2$-divisible since $\mathrm{Sq}^1(\tau\rho)=\rho^2\ne0$, so no nonzero class of $h^{1,2}$ lifts integrally. Also $J[2]$ is a quotient of $h^{0,2}$ and has dimension at most one. For cohomology of $V_3$ in stem $h$ the unshifted half-degree is $w+2=s+h-1$. After localization the two outer terms in the universal coefficient sequence are
\[
 H_{h-1}\otimes J,\qquad
 \operatorname{Tor}^{\mathbb Z}_1(H_{h-2},J),
\]
where the subscripts on $H$ denote stems. Indeed the integral cobar complexes in fixed half-degree are free over $\mathbb Z$, and the natural universal coefficient sequences pass to the filtered colimit. Both terms vanish for $h=3$. For $h=4$ the tensor term vanishes and the torsion term has dimension at most one.

The long exact sequence of \eqref{eq:M3exact} now gives an injection from the localized cohomology of $U_3$ in stem two and a surjection in stem three. The first map carries $\rho^3a^2$ to the nonzero class $\rho\bar t^{\,2}$. In stem three the two classes in $U_3$ are $\rho^3 S$ and $\rho^3a^3$. The latter maps to zero by multiplying \eqref{eq:rhorelation} by the integral class $\zeta$. It therefore lies in the image of the connecting map from stem four of $V_3$. By the dimension bound this connecting map is injective with image precisely the line spanned by $\rho^3a^3$. Consequently $\rho^3 S$ survives and generates $B_2(3,3)$.
\end{proof}

\begin{remark}
The injection in stem two is essential. The relation $\alpha^2\rho^2\bar t=0$ cannot be multiplied by a free coefficient $a$ on the integral page. Doing so would remove the second target of \eqref{eq:out3} and introduce a spurious cycle in $B_3(3,2)$.
\end{remark}

\subsection{The coefficient groups needed in larger Chow degrees}

\begin{lemma}\label{lem:topM}
Let $n\ge4$. There is a comodule map
\[
 P=(L/(2,a))\langle-n\rangle\longrightarrow M_n,\qquad 1\longmapsto\rho^n .
\]
In weight $i$ put $d=i+n$. The kernel is zero for $d\le2$. The cokernel is uniquely $2$-divisible for $d\le2$ and $2$-divisible for $d=3$.
\end{lemma}
\begin{proof}
It suffices to check these assertions after localization at two, since localization detects both reduction and torsion at two. At slice $l$ put $b=d-l$. The possible slice groups are
\begin{equation}\label{eq:bslots}
 L_{2(d-b)}\otimes H^{n-2b,n-b},\qquad 0\le b\le d,
\end{equation}
where groups in negative weight vanish. A slice differential of length $r$ changes $(n,b)$ to $(n-1,b-r-1)$, keeping $i$ fixed. The increasing connectivity of the covers gives a finite filtration in the degrees in question. All these differentials vanish rationally by the splitting of rational cobordism into shifted zero slices \cite[\S6, Lemma 6.2 and Proposition 6.3]{Spitz}. The splitting is compatible with the slice filtration since the summands are pure slices and effective covers commute with sums.

Let $\partial$ denote the integral connecting map for multiplication by two, and let $r$ be reduction modulo two. For $p\ge1$ and $b$ even, $H^{p,p+b}$ has a split sign summand generated by $\partial(\tau^{b+1}\rho^{p-1})$. Indeed $r\partial=\mathrm{Sq}^1$ and the reduction of this class is $\tau^b\rho^p$. The coefficient sequence accounts for all $2$-torsion, so the complement is uniquely $2$-divisible.

For $b$ odd, $\mathrm{Sq}^1(\tau^b\rho^p)=\tau^{b-1}\rho^{p+1}$ for $p\ge0$. This gives $2$-divisibility. If $p\ge2$ then $r\partial(\tau^{b+1})=0$, so $\partial(\tau^{b+1})$ is twice an integral class by exactness. Multiplying by the integral sign symbol $\rho^{p-1}$ kills this double. The product is the only possible generator of $H^{p,p+b}[2]$, so that group is zero. When $p=1$ we use only divisibility. For $p=0$ and odd $b$ there is no $2$-torsion since $h^{-1,b}=0$, and for $p<0$ both adjacent mod-two groups vanish.

The integral slice differential needed here is
\begin{equation}\label{eq:slicedone}
 d_1^{\rm sl}\bigl(\partial(\tau^3)\bigr)=a\rho^4 .
\end{equation}
Both the source class and its differential are killed by two. We first show that reduction detects the relevant subgroup of the integral target. For every real closed $k$ the coefficient sequence gives a surjection
\[
 h^{3,4}(k)=\mathbb F_2\{\tau\rho^3\}
    \xrightarrow{\ \partial\ } H^{4,4}(k,\mathbb Z)[2]=K_4^M(k)[2].
\]
Since $r\partial(\tau\rho^3)=\rho^4\ne0$, reduction is injective on the $2$-torsion of $L_2\otimes K_4^M(k)$, generated by $a\rho^4$.

Over $\mathbb R$ the mod-two differential of \cite[Theorem 5.4]{Kylling} is $d_1^{\rm sl}(\tau^2)=a\rho^3$ for $\MGL/2$. Here $u=\tau^2$ and the degree-one Lazard generator $x_1$ agrees with $a$ modulo two. By naturality of the slice sequence under reduction,
\[
 r\,d_1^{\rm sl}\bigl(\partial(\tau^3)\bigr)
   =d_1^{\rm sl}(\rho\tau^2)=\rho\,d_1^{\rm sl}(\tau^2)=a\rho^4 .
\]
The middle equality uses the action of the integral sphere symbol $\rho$ on the shifted slice tower. Thus we need no choice of multiplication on $\MGL/2$. The injectivity just proved gives \eqref{eq:slicedone} over $\mathbb R$.

For clarity, the slice comparison used here commutes with extensions of characteristic-zero fields. For smooth $g$ both $g^*$ and $g_\#$ preserve $q$-effective objects, as is seen on smooth generators. Adjunction gives $g^* f_q Y\simeq f_q g^*Y$. Write a field extension as an essentially smooth limit and test the comparison on suspended $q$-effective smooth generators. These descend to smooth stages, and continuity on the two mapping groups gives the assertion by \cite[Lemma A.7(1) and the proof of Lemma 8.9]{Hoy}. Taking cofibers gives compatibility for slices. The sign and the Lazard generators are natural under these maps. The embedding of the real algebraic numbers $\mathbb Q^{\rm rc}\subset\mathbb R$ detects the $2$-torsion of the target by the same sign calculation. Hence \eqref{eq:slicedone} holds over $\mathbb Q^{\rm rc}$, and extension along $\mathbb Q^{\rm rc}\hookrightarrow k$ proves it over $k$.

In the $b=0$ slot the incoming $d_1^{\rm sl}$ has coefficient group $H^{n-3,n-1}$, with $n-3\ge1$. Its image on the sign part consists precisely of the multiples of $a$, by \eqref{eq:slicedone} times $\rho^{n-4}$ and Lazard coefficients. The uniquely $2$-divisible part cannot contribute to this image. In particular $a\rho^n$ is zero in the actual coefficients. Indeed the Lazard class $a$ lifts to slice filtration one and multiplication by the sphere symbols gives a lift of the product to the last possible filtration, $l=d=1$ in this bidegree. Its image in the associated graded is zero. All higher slots vanish, and the covers become arbitrarily connective in fixed bidegree by \cite[Lemma 8.10]{Hoy}. This rules out a hidden higher-filtration class. The relation holds integrally since $2a\rho^n=0$, and primitivity of the symbol gives the asserted comodule map.

For $d\le2$ the only other possible incoming differential to $b=0$ is $d_2^{\rm sl}$ from $b=3$ in Chow degree $n+1$ and slice zero. Its source starts with $H^{n-5,n-2}$, a $2$-divisible group. Its first differential is zero since the target in $b=1$ is torsion-free at two and all differentials vanish rationally. Thus it cannot hit the remaining sign. This proves injectivity through $d=2$. For $d=3$ additional relations on the sign are harmless.

For $b=1$ the groups in \eqref{eq:bslots} are uniquely $2$-divisible. For $b=2$ use $H^{0,2}=0$ if $n=4$. If $n\ge5$, \eqref{eq:slicedone} is injective on the sign summand in this slot by multiplication by $a$ in $L/2$, leaving a uniquely $2$-divisible group. After localizing at two all uniquely $2$-divisible summands are rational vector spaces. No differential can have nonzero image in such a surviving summand. The only other slot is $b=3$, $d=3$, in slice zero. Its group is $2$-divisible, with no possible incoming differential. The first target has $b=1$ and is uniquely $2$-divisible (for $n=4$ the source itself vanishes). The second has $b=0$ and torsion of exponent at most two. Hence both differentials are zero by rational vanishing and divisibility. This accounts for the cokernel in every required slot. The asserted divisibility properties are preserved by extensions.
\end{proof}

\begin{lemma}\label{lem:edge4}
For $n\ge4$ one has
\[
 \begin{aligned}
 D_2^s(2,n)&=0 &&(s\ge3),\\
 D_2^s(3,n)&=\langle\alpha^{s-1}\rho^n S\rangle &&(s\ge4).
 \end{aligned}
\]
The cyclic group in the second line may be zero.
\end{lemma}
\begin{proof}
In both ranges $s>h$. For $w=s+h-n$, a normalized cochain in degree $j$ and weight $w$ involves only coefficient indices with $i+n\le s+h-j$, since each bar has positive half-degree. Let $K$ and $N$ be the kernel and cokernel of the map in Lemma~\ref{lem:topM}. In degree $s$ the cochains of $N$ are $2$-divisible. In degree $s+1$ they have no $2$-torsion. Thus if a cocycle is written as twice a cochain, that cochain is itself a cocycle. On the other hand Proposition~\ref{prop:extline} kills $\mathcal H^{s,w}(N)$ by two since $w<-n+2s$. Hence this group is zero. The cochains of $K$ in degree $s+1$ vanish since $i+n\le h-1\le2$. Factoring the map through its image yields a surjection
\[
 \mathcal H^{s,s+h}(L/(2,a))\longrightarrow D_2^s(h,n).
\]

We compute the source including the two endpoints $(s,h)=(3,2),(4,3)$, each one step before the general injectivity range. Use the $2$-typical presentation of the stack of strict laws \cite[Theorem 34]{Naumann}. The coefficient $a$ modulo two becomes $v_1$, by the quadratic coefficient of the two-series. Thus the relevant normalized complex is the one for $\mathrm{BP}_*/(2,v_1)$. Through excess $q-s\le3$ in half-degree $q$, with one further unit of excess allowed for boundaries, only the primitive coefficient $v_2$ of half-degree three and the arrow variables
\[
 x=t_1,\qquad u=t_2,\qquad |x|=1,\quad |u|=3
\]
occur. The reduced coproducts are $0$ and $x\otimes x^2$, respectively, choosing the order of composition. Indeed modulo $(2,v_1)$ the strict typical arrow through degree four has terms $X+xX^2+uX^4$. The formal sum contributes no correction through that degree since the first possible nonlinear term has total degree four and the second input has order two. Composition gives the asserted formula, and the leading degree-four coefficient of the two-series is invariant. Products give the coproducts needed for higher powers.

The part with a factor $v_2$ in excess three is just $v_2[x|\cdots|x]$ and is not mixed with the pure arrow terms. Filter the pure terms by the total exponent of $u$. In the associated graded both variables are primitive. The resulting cohomology is polynomial on the one-bar powers $[x^{2^i}],[u^{2^i}]$. This follows by the binary-digit tensor decomposition of the polynomial coalgebra into two-dimensional primitive coalgebras. Denote $[x],[x^2],[x^4],[u]$ by $A_0,A_1,A_2,U$. Their excesses are $0,1,3,2$. The first differential sends $U$ to $A_0 A_1$ and kills the three $A_i$. In excess two and $s\ge3$ the only possibilities satisfy
\[
 A_0^{s-2}A_1^2=d(A_0^{s-3}UA_1),\qquad
 d(A_0^{s-1}U)=A_0^s A_1\ne0 .
\]
There is no $v_2$ term in this excess. Since the filtration is finite in every bidegree, this proves $\mathcal H^{s,s+2}(L/(2,a))=0$ already for $s=3$ and for all larger $s$.

In excess three $A_0^{s-3}A_1^3$ is a boundary for $s\ge4$, and $A_0^{s-2}A_1 U$ is a noncycle. The remaining monomial $A_0^{s-1}A_2$ also vanishes in cohomology. With $y=x^2$ the normalized cobar differential satisfies
\[
 \partial\bigl([u|u]+[x|yu]+[xu|y]\bigr)
   =[x|x|x^4]+[y|y|y].
\]
Prepend $s-3$ copies of $x$ and use $\partial[u]=[x|y]$ to see that the term with three copies of $y$ is a boundary for $s\ge4$. Thus in excess three at most the $v_2$ class remains. Formula \eqref{eq:height2} detects $\alpha^{s-1}S$ for the source comodule in every such filtration, so it generates. Mapping to $M_n$ proves the assertion.

For a direct check at the endpoints, take the normalized monomials $[x^{a_1}u^{b_1}|\cdots|x^{a_s}u^{b_s}]$ with $a_j+3b_j>0$ and $\sum_j(a_j+3b_j)=q$. Expanding the reduced coproduct in one bar at a time gives the following dimensions and ranks over $\mathbb F_2$ for the part without $v_2$.
\[
 \begin{array}{c|ccc}
 (s,q)&\dim C^s&\operatorname{rank}(\partial:C^{s-1}\to C^s)&
 \operatorname{rank}(\partial:C^s\to C^{s+1})\\ \hline
 (3,5)&9&5&4\\
 (3,6)&19&9&9\\
 (4,7)&36&22&14
 \end{array}
\]
The middle row explains the distinct endpoints. In excess three the pure arrow part still contributes a class in filtration three.
\end{proof}

\begin{lemma}\label{lem:extraedges}
In addition to Lemmas~\ref{lem:lowbands} and~\ref{lem:edge4}, one has
\begin{enumerate}
\item $D_2^4(3,3)$ is generated by $\alpha^3\rho^3 S$.
\item $B_2(4,3)$ is generated by the images of $\rho^3 z^2$ and $\rho^2\bar t S$.
\item $B_2(3,4)=\mathbb F_2\{\rho^4 S\}$.
\item $D_2^3(2,3)=\mathbb F_2\{\alpha^3\rho\bar t^{\,2}\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1) the quotient in \eqref{eq:M3exact} has zero cohomology in the specified bidegree even before localization. In the universal coefficient sequence the tensor term uses $(s,q)=(4,6)$, where the integral group is killed by two, and the torsion term uses $(5,6)$, which vanishes by Lemma~\ref{lem:allprop} in Chow degree zero and $H_1=0$. Thus the left term surjects. Its uniquely $2$-divisible coefficient summand contributes zero by Proposition~\ref{prop:extline}. For the sign summand apply the coefficient sequence for multiplication by $a$ on $L/2$. Modulo its image there is at most the class of $\alpha^3 S$ by the cobar calculation in Lemma~\ref{lem:edge4}. Its image term comes from $(s,q)=(4,6)$ for $L/2$. In stem two, filtration four this group is already localized by Lemma~\ref{lem:allprop} applied to $n=1$ and the direct sign summand there. It is generated by $\alpha^3\zeta$ modulo two. After multiplication by $a\rho^3$ its image in $M_3$ vanishes by \eqref{eq:rhorelation}. This proves (1).

For (2), the connecting map out of the localized cohomology of $V_3$ in stem four is injective by the proof of Lemma~\ref{lem:lowbands}. Thus $U_3$ surjects in this stem, and its sign summand gives the two displayed generators.

For (3) the proof of Lemma~\ref{lem:topM} at $n=4$ works in all coefficient degrees. The only other potentially nonzero slot besides $K_4$ is $H^{2,3}$, uniquely $2$-divisible. Here $H^{0,2}=0$, and the negative cohomological degrees in weights one and zero vanish. For the incoming differentials to $K_4$ of length at least two the possible sources start with $H^{-1,2}$, $H^{-3,1}$ or $H^{-5,0}$. The first is uniquely $2$-divisible and has no incoming differential from a nonzero group, and the last two vanish. Hence the map from $P$ has zero kernel and uniquely $2$-divisible cokernel. Apply \eqref{eq:height2}.

For (4) the weight is $w=2$. Consider the connecting map in \eqref{eq:M3exact} before inverting $\alpha$,
\[
 \mathcal H^{3,2}(M_3)\longrightarrow \mathcal H^{3,2}(V_3)
       \xrightarrow{\ \delta\ } \mathcal H^{4,2}(U_3).
\]
The universal coefficient sequence for the middle group has outer terms
\[
 \mathcal H^{3,4}(L)\otimes J,\qquad
 \operatorname{Tor}^{\mathbb Z}_1(\mathcal H^{4,4}(L),J).
\]
By Lemmas~\ref{lem:allprop} and~\ref{lem:lowbands} at $n=0$, these integral cohomology groups are $H_1=0$ and $H_0=\mathbb F_2$, respectively. Hence $\mathcal H^{3,2}(V_3)$ embeds in $J[2]$ and has dimension at most one. The sign class $\alpha^4a\rho^3$ in $\mathcal H^{4,2}(U_3)$ is nonzero even after inverting $\alpha$. Its image in $M_3$ is $\alpha^2(\alpha^2\rho^2\bar t)=0$ by \eqref{eq:rhorelation}. Exactness makes $\delta$ injective. Consequently $\mathcal H^{3,2}(U_3)$ surjects onto $D_2^3(2,3)$.

The uniquely $2$-divisible summand of $K_3$ contributes zero by Proposition~\ref{prop:extline}. For the sign summand, multiplication by the invariant $a$ modulo two gives an exact sequence
\[
 \mathcal H^{3,4}(L/2)\xrightarrow{\,a\,}\mathcal H^{3,5}(L/2)
     \longrightarrow\mathcal H^{3,5}(L/(2,a))=0
\]
by the preceding calculation. The first group is generated by $\alpha^3a$, by applying Lemma~\ref{lem:allprop} to the direct sign summand at $n=1$, $h=1$, $s=3$. Thus the image in $M_3$ is generated by $\alpha^3a^2\rho^3=\alpha^3\rho\bar t^{\,2}$. Its nonvanishing follows from Lemma~\ref{lem:lowbands} after localization.
\end{proof}

\subsection{Forcing the differential and returning to small filtration}

\begin{proof}[Proof of Theorem~\ref{thm:real4}]
\emph{The second stem.}
By the Leibniz rule and Theorem~\ref{thm:d2} we obtain \eqref{eq:out3}. Both targets remain nonzero after localization by Lemma~\ref{lem:lowbands}. In particular the second stem cannot be stationary at $\mathcal E_2$.

We show that no $d_r$ with $r\ge3$ can enter this stem. Such a target must have $s\ge3$ and $n\ge2$ since the source has indices $(s-r,3,n-r+1)$. For $n\ge4$ the target is zero already on page two by Lemma~\ref{lem:edge4}. For $n=3$ Lemma~\ref{lem:extraedges}(4) identifies its sole generator in filtration three with $d_2(\rho\bar t\zeta)$. Thus $D_3^3(2,3)=0$, and surjectivity in Lemma~\ref{lem:allprop} propagates this vanishing to all $s\ge3$ at fixed $n=3$.

When $n=2$ and $s\ge4$, the page-two comparison with $B_2$ is an isomorphism. Its only generator $\alpha^s\bar t^{\,2}$ is $d_2(\alpha^{s-3}\bar t\zeta)$. At $s=3$ the only possible remaining incoming differential is $d_3$ from $D_3^0(3,0)$. That source is already zero on page two, since the Lazard ring has no positive-degree invariant by the rational logarithm and torsion-freeness. Finally, no differential of length at least three leaves stem two by Theorem~\ref{thm:rc}. This proves the sharp bound.

\emph{The third stem on finite pages.}
Write $T=\bar t$. In the colimit the following entries list bases.
\[
\begin{array}{c|ccccc}
 n&0&1&2&3&4\\ \hline
 B_2(3,n)&S&\rho S,\ Tz&\rho^2 S,\ \rho Tz&\rho^3 S&\rho^4 S\\
 B_3(3,n)&S&\rho S&\rho^2 S&\rho^3 S&\rho^4 S
\end{array}
\]
Indeed the two omitted classes support \eqref{eq:out3}. The entries involving only $S$ and $\rho$ are products of cycles. Incoming $d_2$'s have sources in $B_2(4,m)$ for $0\le m\le3$. For $m=0$ the generator is $z^2$, and for $1\le m\le3$ generators are $\rho^m z^2$ and $\rho^{m-1}TS$ by Lemmas~\ref{lem:lowbands} and~\ref{lem:extraedges}. Their $d_2$'s vanish. In every larger column the group on page two is generated by $\rho^n S$ or is zero by Lemma~\ref{lem:edge4}.

On later pages $z^2$, $\zeta^2$ and $\gamma\zeta$ denote the classes, when defined, of the products formed on page two. The individual factors need not survive.

Fix one weight $w\ge10$. Every possible nonzero term in stem three has $s=w-3+n\ge7$, so the comparison with $B_4(3,n)$ is an isomorphism by Lemma~\ref{lem:allprop}. Theorem~\ref{thm:uniftorsion} gives strong convergence, and Lemma~\ref{lem:eight} gives an abutment of order eight in this weight. If $d_3(z^2)\ne0$, its value must be $\rho^2 S$. Multiplication by $\rho$ would then kill all the remaining columns $n\ge2$ on page four. At most two factors of order two could survive, which is impossible. It follows that $d_3(z^2)=0$. The possible sources of $d_3$ into columns three and four are generated by the images of $\rho^m z^2,\rho^{m-1}TS$ for $m=1,2$, so those differentials also vanish.

At the chosen weight the factors for $n=0,1,2$ are now permanent. No differential of length at least four can enter them and the second stem excludes any outgoing differential. If the factor for $n=3$ survived $d_4$, it too would be permanent by degree, giving at least four factors of order two. Thus a nonzero $d_4$ must enter $n=3$ at this weight. Its target injects into the colimit on page four. Since $B_4(4,0)$ is generated by $z^2$, we obtain
\[
 d_4(z^2)=\rho^3 S\quad\text{in the colimit}.
\]
This argument only compares the target with the colimit on page four. It uses no uniform stationarity bound in stem three.

\emph{Descent to small filtrations.}
The class $\zeta^2$ is a $d_2$-cycle by the Leibniz rule and its order two. Its $d_3$ would land in $D_3^5(3,2)$. This group injects into the colimit because $D_2^5(3,2)$ already does, and there is no localized incoming $d_2$ there. Thus $d_3(\zeta^2)=0$. The $d_4$ target $D_4^6(3,3)$ is a subquotient of a group of order two by Lemmas~\ref{lem:allprop} and~\ref{lem:lowbands}. Since the localized differential is nonzero, its value before localization must be $\alpha^5\rho^3 S$. The source has no incoming differential from a nonnegative Chow degree. All its $\alpha$-multiples have nonzero differential after localization, proving \eqref{eq:in3}.

One additional descent removes the possible length-five boundary in filtration five. In the original groups one has
\begin{equation}\label{eq:descent4}
 \alpha\gamma=\rho\zeta,\qquad d_4(\gamma\zeta)=\alpha^4\rho^4 S\ne0 .
\end{equation}
The first identity holds on page two by reduction of the defining cocycle for $\zeta$ against the sign coefficient. By \eqref{eq:d2low} the two terms in $d_2(\gamma\zeta)$ are, up to sign, $\alpha^2\rho\bar t\zeta$ and $\alpha^3\gamma\bar t$. They agree by the first identity and are killed by two, hence $d_2(\gamma\zeta)=0$. The $d_3$ of this product localizes to zero and lands in $D_3^4(3,3)$, which injects into $B_3(3,3)$ by Lemma~\ref{lem:extraedges}(1) and the displayed table. Indeed its generator is a cycle with nonzero localized image.

The page-two equality $\alpha(\gamma\zeta)=\rho\zeta^2$ passes to page four. Thus $\alpha d_4(\gamma\zeta)=\rho d_4(\zeta^2)$ up to sign. This is nonzero since $\rho^4 S$ is nonzero on the localized fourth page. The unlocalized target is at most cyclic of order two by Lemma~\ref{lem:edge4}. This proves \eqref{eq:descent4}.

Finally, any differential of length at least five entering stem three would have $s\ge5$ and $n\ge4$ at its target. Lemma~\ref{lem:edge4} makes that entry a subquotient of the cyclic group generated by $\alpha^{s-1}\rho^n S$. This generator is already zero on page five by multiplying \eqref{eq:descent4} by $\alpha^{s-5}\rho^{n-4}$. The argument also covers a product source that has already vanished, since the Leibniz identity then makes the target zero on page four. Outgoing differentials have been excluded by the second stem. This proves the claimed bound and its sharpness.

For $w\ge8$ all possible terms have $s=w-3+n\ge5$. The table on page two therefore applies before localization. Equations \eqref{eq:out3}, \eqref{eq:in3} and \eqref{eq:descent4} leave at most the three pieces of \eqref{eq:3gr}. Lemma~\ref{lem:eight} forces all three to occur. In particular the filtration on the cyclic group is the subgroup chain of indices $1,2,4,8$ starting at $F^{w-3}$. Its extensions are also witnessed by $\eta\rho=2$ in these weights.
\end{proof}

Theorem~\ref{thm:real4} contains the assertions of Theorem~\ref{thm:intro-real} and gives the high-weight associated graded group as well.

\section{Proof of Theorem G: residues and the fourth differential}\label{sec:proofG}
We first construct residue and specialization on the finite pages. We then use a class over $\mathbb Z[1/2]$ and a closed-point test to determine the fourth differential over $\mathbb Q$. This comparison does not require Chow truncations on the arithmetic base.

\subsection{Finite-page residue comparison}\label{sec:residues}

In this subsection all coefficients are localized at two, $\Lambda=\mathbb Z_{(2)}$. We distinguish a map of spectral sequences from an assertion about lifting boundaries along that map. The former is constructed at every odd prime. Subsection~\ref{sec:boundarylifting} supplies the additional arithmetic argument for the latter.

\begin{theorem}[Finite-page residue comparison]\label{thm:residue}
Let $R$ be a discrete valuation ring of mixed characteristic $(0,\ell)$, with $\ell$ odd, fraction field $K$ and residue field $k$. Fix a uniformizer, and write $E_r^{s,t,w}$ for the $\MGL_\Lambda$-based cobar spectral sequence. There are residue homomorphisms on every finite page,
\[
 \partial_R:E_r^{s,t,w}(K)\longrightarrow E_r^{s,t+1,w+1}(k),\qquad r\ge1,
\]
compatible with the page transitions (on cycles modulo boundaries) and commuting with the differential, with the conventional sign for a suspension of an exact couple. In the notation of Section~\ref{sec:third} they preserve $s,h$ and decrease $n$ by one. On the slice filtrations of the individual cobar terms, the associated maps are the ordinary motivic cohomology residues
\[
 H^{p,q}(K,\Lambda)\longrightarrow H^{p-1,q-1}(k,\Lambda)
\]
tensored with the identity on the classical cooperation groups. For $r\ge2$ they commute with the action of $\alpha$ up to the suspension sign. In particular these assertions do not require convergence of either spectral sequence or a comparison of Chow truncations on the arithmetic base.
\end{theorem}
\begin{proof}
Put $Y_T^a=\MGL_{T,\Lambda}^{\wedge(a+1)}$ for $T=\operatorname{Spec}R,\operatorname{Spec}K,\operatorname{Spec}k$, with the usual cosimplicial maps. Write $i,j$ for the closed and open immersions. Absolute purity of the sphere with the residue characteristic inverted is \cite[Theorem 7.8]{RSsurvey}. The purity transformation is natural in the spectrum. Its equivalence extends to cellular objects by stability, compatibility with invertible sphere suspensions and the closure under colimits in \cite[Lemma 7.9]{RSsurvey}. Algebraic cobordism and each of its smash powers are cellular, by their Grassmannian Thom presentations (see \cite[Section 6]{NSO} and also \cite[Theorem 1.4 and Lemma 2.11]{JinPurity} for the more general purity result and its cellular consequence). Since $\ell$ is a unit in $\Lambda$, choosing the trivialization of the normal line gives, coherently in $a$,
\[
 i^!Y_R^a\simeq \Sigma^{-2,-1}Y_k^a.
\]
The localization triangle applied term by term, followed by mapping out of $S^{0,w}$, is a cofiber sequence of cosimplicial ordinary spectra
\[
 G_w^\bullet(R)\longrightarrow G_w^\bullet(K)
 \xrightarrow{\partial} \Sigma^{-1}G_{w+1}^\bullet(k),\qquad
 G_v^a(T)=\map_{\SH(T)}(S^{0,v},Y_T^a).
\]
Here $\map$ denotes the mapping spectrum. The unit normalization of the last arrow, specified below, is common to all degrees. Applying $\Sigma i^!$ in the localization triangle accounts for the increase of one in the homotopy degree. All finite partial totalizations are exact in a stable category. Applying them to this map gives a map of towers and therefore of their exact couples on every finite page. This also accounts for the shift sign, which has no effect on the exponent-two groups in $B_r$. Since $h=t-s-w$ and $n=t-2w$, the stated shifts follow.

We check separately the action of the class of Adams filtration one. In cosimplicial degree one take the universal cooperation $b_{1,R}:S^{2,1}\to Y_R^1$ from the strict change of orientation. Its pullbacks represent the same normalized one-bar cocycle on both fields. The Alexander--Whitney product of this cocycle with a cochain in cosimplicial degree $a$ uses the front edge and the back $a$-face in degree $a+1$. Before evaluating on a cochain these operations come from maps over $R$
\[
  S^{2,1}\wedge Y_R^a
    \longrightarrow Y_R^1\wedge Y_R^a
    \longrightarrow Y_R^{a+1}\wedge Y_R^{a+1}
    \longrightarrow Y_R^{a+1}.
\]
The three maps use $b_{1,R}$, the two coface composites, and multiplication. Naturality of localization and of purity for each such map gives the product identity on the cobar groups with the suspension sign. It descends to normalized cohomology since $[b_1]$ is a cocycle. This proves $\alpha$-compatibility on page two. Over either field $\alpha$ has filtration one and stem zero. It admits no incoming differential of length at least two, and every outgoing target has negative stem and hence vanishes. This uses only the connectivity and normalization estimates over fields. Taking homology of each page proves compatibility on the next, hence on the finite-page colimits $B_r$. This verification accounts for the shift in Adams filtration.

It remains to identify the canonical base change maps on the slices. For a pullback $g$ to either point, preservation of effectivity gives $g^* f_qY_R^a\to f_qY_T^a$ by adjunction and hence a comparison on cofibers. For the unit in slice zero, the map to $M\Lambda$ induced by the unit and the orientation identifies this comparison with pullback of motivic cohomology, by \cite[Theorem 3.1]{Mixed} and \cite[Theorems 9.16, 11.3]{SpitzMZ}. Here the unique positive residue characteristic is inverted. Over the fields use the corresponding zero-slice identification after inverting the exponential characteristic.

More explicitly, let $\mathcal B_q^a$ be a homogeneous monomial basis of the degree-$2q$ classical cooperations in cosimplicial degree $a$. The Lazard classes and strict change-of-orientation coefficients give maps $\Sigma^{2q,q}\mathbf1_\Lambda\to Y^a$ before taking slices. Applying $s_q$ to their sum gives a natural square
\[
\begin{array}{ccc}
 \displaystyle\bigoplus_{\mathcal B_q^a}\Sigma^{2q,q}g^*s_0\mathbf1_{\Lambda,R}
 &\longrightarrow&g^*s_qY_R^a\\
 \downarrow &&\downarrow\\
 \displaystyle\bigoplus_{\mathcal B_q^a}\Sigma^{2q,q}s_0\mathbf1_{\Lambda,T}
 &\longrightarrow&s_qY_T^a .
\end{array}
\]
The horizontal maps are the slice isomorphisms from the Lazard action in \cite[Theorem 3.1]{Mixed} and the Thom description in \cite[Section 6]{NSO}. Indeed the cooperation monomials give the free shifted cobordism summands, and the Lazard monomials give the slices of those summands. The left arrow was just identified in degree zero. Hence the right arrow is an equivalence with the indicated basis, including for the closed point. We will use this comparison for the two projections in Theorem~\ref{thm:Qd4}.

The comparison on $f_0$ is an equivalence by effectivity. Induction in $f_{q+1}\to f_q\to s_q$ now gives the assertion for each $q\ge0$. Every slice is pure by motivic cohomology purity \cite[Theorem 7.6]{RSsurvey}. Induction in those same finite triangles gives purity of the covers, starting at $Y_R^a$. Localization therefore gives compatible maps on covers and slices. We spell out the normalization. For $M\Lambda_R$ compare the purity equivalence with the motivic cohomology localization triangle in \cite[Corollary 7.12 and Theorem 7.18]{SpitzMZ}. The two identifications of the supported term differ by an automorphism of $\Sigma^{-2,-1}M\Lambda_k$, since $i_*$ is fully faithful. This automorphism is scalar. Indeed $M\Lambda_k=s_0\mathbf1_{\Lambda,k}$, and orthogonality to $1$-effective objects identifies
\[
 [M\Lambda_k,M\Lambda_k]\ \cong\ [\mathbf1_{\Lambda,k},M\Lambda_k]
    =H^{0,0}(k,\Lambda)=\Lambda .
\]
Thus the change is a unit of $\Lambda$. Normalize the boundary once on the entire cosimplicial triangle by the unit giving $\partial_R\{\pi\}=1$ for the chosen uniformizer $\pi$, using the weight-one localization sequence \cite[Theorem 3.1]{SpitzMZ}. Naturality with respect to the inclusions of the summands then identifies the boundary on each summand with the usual motivic cohomology residue. The suspensions $\Sigma^{2q,q}$ preserve this convention. The basis is unchanged. This proves the claimed description of the induced maps on the slice filtration of each cobar term. Only the finite cover comparisons above are used.
\end{proof}

\subsection{Specialization at odd primes}

Let $v$ be as in Theorem~\ref{thm:residue}, with uniformizer $\pi_v$. The sphere symbol $[\pi_v]$ has bidegree $(-1,-1)$. Multiplication by this symbol on the generic cobar terms followed by the residue defines maps
\begin{equation}\label{eq:uniformizersp}
 \operatorname{sp}_{v}^{\pi_v}(x)=\partial_v([\pi_v]x):
 D_r^s(h,n;K)\longrightarrow D_r^s(h,n;k).
\end{equation}
We fix the sign convention $\partial_v\{\pi_v\}=1$. The maps preserve all three indices and commute with the finite-page differentials up to the suspension convention. In particular they act on classes over $K$ without requiring an extension to $R$. We need neither multiplicativity of this map nor independence of the uniformizer on ramified classes.

On the coefficient slots the composite is the operation
$y\mapsto\partial_v(\{\pi_v\}\cup y)$, with the classical cooperation factor unchanged. This follows from the action of the symbol on the slices and Theorem~\ref{thm:residue}. For a motivic cohomology class extending to $R$, the projection formula gives its ordinary restriction to $k$. On $n=0$, the entire page-one complex over either field is the classical complex with coefficients $H^{0,0}=\Lambda$. The intervening $n=1$ complex has the single coefficient slot $H^{1,1}$, by Lemma~\ref{lem:lowcoeff}. Hence \eqref{eq:uniformizersp} is the identity on the classical complex in column zero. A cycle in that column remains a cycle after specialization, and no differential of length at least two enters that column over a field. In other columns we will only use the effect of this map on specified coefficient quotients.

\subsection{The rational source and restriction to real closures}

We now let the ground field vary. The next proposition uses a class defined over $\operatorname{Spec}\mathbb Z[1/2]$ to control all finite places at once. The result following it describes an obstruction to detecting the differential by real restriction alone.

\begin{proposition}\label{prop:Qd3}
Over every characteristic-zero field $d_3(\zeta^2)=0$. Over every ordered field the differentials $d_4(\alpha^j\zeta^2)$ are nonzero for all $j\ge0$, with image \eqref{eq:in3} in each real closure. All the differentials in \eqref{eq:out3} are nonzero over such a field as well.
\end{proposition}
\begin{proof}
It suffices to prove the first assertion over $\mathbb Q$. Its target $D_3^5(3,2)$ is a subquotient of $D_2^5(3,2)$, killed by two by \eqref{eq:2line}. We may therefore take coefficients in $\Lambda=\mathbb Z_{(2)}$. At this target $w=6$ and Lemma~\ref{lem:lowcoeff} identifies the normalized complex with the Lazard cobar complex of half-degree $w+2=8$ tensored with $K_2^M(\mathbb Q)_{(2)}$. By the sign and the tame symbols one has
\begin{equation}\label{eq:tate}
 K_2^M(\mathbb Q)_{(2)}
 \simeq \mathbb Z/2\ \oplus\
 \bigoplus_{\ell\ {\rm odd\ prime}}(\mathbb F_\ell^\times)_{(2)} .
\end{equation}
See \cite[III, Examples 5.2.2, 6.2.1 and Application 6.5.1]{Weibel}. The residue field at two contributes nothing since $\mathbb F_2^\times$ is trivial. The projections in \eqref{eq:tate} detect the page-two target jointly, since the decomposition splits the entire complex and cohomology commutes with direct sums.

\emph{One representative.}
Put $B=\operatorname{Spec}\mathbb Z[1/2]$. Over $B$ we use only the finite pages of the $\MGL_\Lambda$ cobar sequence. They are functorial under pullback, since the finite stages of the resolution and their fibers use only finite limits of spectra before taking homotopy groups. No convergence or Chow $t$-structure over $B$ is required.

In the universal torsion-free cobar complex, with right unit $r(a)=a+2b_1$, set
\[
 Z=3a^2b_1+6ab_1^2+4b_1^3.
\]
Then $2Z=\delta(a^3)$, and $\delta Z=0$ by torsion-freeness. Both identities specialize to $B$ by the orientation and the strict arrows of \cite[Lemma 6.4 and Corollary 6.7]{NSO}. In particular the class $\zeta_B$ of the specialized polynomial is killed by two. This avoids dividing by two in any relative cooperation group. By the Leibniz rule $d_2(\zeta_B^2)=0$, since the two terms agree up to sign and are killed by two. Here the commutativity signs act through ordinary signs on the oriented coefficients. Choose a single $d_2$-cycle $y_B$ on page two representing $d_3(\zeta_B^2)$ and let $y_{\mathbb Q}$ denote its restriction. We will test this same representative at every place.

\emph{Vanishing of the odd tame projections.}
Fix an odd prime $\ell$. Restrict first to $R=\mathbb Z_{(\ell)}$ and then along
\[
 j:\operatorname{Spec}\mathbb Q=D(\ell)\hookrightarrow\operatorname{Spec} R .
\]
The first restriction uses only the finite-page naturality just described. The second is an open immersion. Both $j^*$ and $j_\#$ preserve $q$-effective objects. Indeed pullback preserves the smooth generators, and composition with the open immersion takes a smooth scheme to a smooth scheme. For every $q$-effective $P$ over the generic point, adjunction gives
\[
 [P,j^*f_qY]=[j_\#P,f_qY]\simeq[j_\#P,Y]=[P,j^*Y].
\]
The same holds for all suspensions. Thus $j^*f_qY\simeq f_qj^*Y$ and $j^*s_qY\simeq s_qj^*Y$. We need no comparison of slices along $\operatorname{Spec} R\to B$.

By the cooperation formula of \cite[\S6]{NSO}, in each cochain degree it suffices to test the coefficient map
\[
 \pi_{2i+2,i}\MGL_{R,\Lambda}
    \longrightarrow L_{2(i+2)}\otimes K_2^M(\mathbb Q)_{(2)} .
\]
The target vanishes for $i+2<0$. Otherwise \cite[Theorem 3.1]{Mixed} and \cite[Theorem 11.3]{SpitzMZ} apply to $R$ since its only positive residue characteristic $\ell$ is a unit in $\Lambda$. The slice identifications are compatible with $j^*$ by the orientation in slice zero and the Lazard generators in higher slices. For $0\le l<i+2$ one has
\[
 H^{2(l-i)-2,l-i}(R,\Lambda)=0
\]
by negative weight or the complexes in weights zero and one. Effectivity and the successive exact sequences give a lift of every coefficient class to $f_{i+2}$. Its projection to that slice lies in
\[
 L_{2(i+2)}\otimes H^{2,2}(R,\Lambda).
\]
Over the generic point this slot computes the entire coefficient by Lemma~\ref{lem:lowcoeff}, so any such lift suffices.

The image of $H^{2,2}(R,\Lambda)$ has zero boundary in $H^{1,1}(\mathbb F_\ell,\Lambda)$ by the localization triangle of Levine \cite[Theorem 3.1]{SpitzMZ}. This boundary is the tame symbol up to sign. Two units lift together, and the weight-one boundary sends the uniformizer $\ell$ to $\pm1$. The projection formula therefore sends $\{u,\ell\}$ to $\pm[\bar u]$ for $u\in R^\times$. Bilinearity and $\{\ell,\ell\}=\{\ell,-1\}$ give the assertion on every symbol. This proves vanishing of the $\ell$-projection on cochains from $R$, hence on their page-two classes. In particular every finite projection of $y_{\mathbb Q}$ in \eqref{eq:tate} is zero.

\emph{The real projection.}
Restriction to $\mathbb R$ followed by projection onto its sign summand gives the sign in \eqref{eq:tate}. The class $y_{\mathbb R}$ represents zero on page three by Theorem~\ref{thm:real4}. No incoming $d_2$ in $D_2^5(3,2)$ over $\mathbb R$ can be nonzero. Its image in $B_2(3,2)$ vanishes by the calculation in that proof and the target embeds by Lemma~\ref{lem:allprop}. Thus $y_{\mathbb R}$ is zero on page two. Joint detection gives $y_{\mathbb Q}=0$ on page two, proving $d_3(\zeta^2)=0$ integrally over $\mathbb Q$.

Extension of fields proves the vanishing in characteristic zero. The square and its $\alpha$-multiples have Chow degree zero, so cannot be hit by an earlier differential. Over an ordered field their $d_4$'s restrict in every real closure to the nonzero values of \eqref{eq:in3}. The same restriction argument proves nonvanishing in \eqref{eq:out3}.
\end{proof}

\begin{proposition}[Kernel of real restriction]\label{prop:real-kernel}
Over $\mathbb Q$ the incoming $d_2$ in $D_2^5(3,2)$ is zero. For each prime $p\equiv3\pmod4$ let
\[
 c_p=\alpha^4S\,\{-1,p\}\in D_2^5(3,2;\mathbb Q).
\]
These classes induce an injection
\[
 \bigoplus_{p\equiv3\ (4)}\mathbb F_2\{c_p\}\ \lhook\joinrel\longrightarrow\
 \ker\bigl(D_3^5(3,2;\mathbb Q)\longrightarrow
           D_3^5(3,2;\mathbb Q^{\rm rc})\bigr).
\]
\end{proposition}
\begin{proof}
The source of the incoming $d_2$ is $D_2^3(4,1)$. By Lemma~\ref{lem:lowcoeff} its coefficient comodule splits according to
\[
 K_1^M(\mathbb Q)=\mathbb Z/2\{-1\}
       \oplus\bigoplus_{\ell\ \mathrm{prime}}\mathbb Z\{\ell\}.
\]
After inverting $\alpha$, the first summand contributes the cohomology of $L/2$ and each free summand that of $L$, with shifts understood. These two cobar calculations in the proof of Lemma~\ref{lem:lowbands} are independent of the ground field. Hence $B_2(4,1;\mathbb Q)$ is generated by
\[
 \rho z^2,\qquad \bar t S,\qquad [\ell]z^2\quad(\ell\ \mathrm{prime}).
\]
Their $d_2$'s vanish by the Leibniz rule, since $\bar t$, $S$ and the symbols lift from the sphere and $d_2(z^2)=0$. The target $D_2^5(3,2)$ injects into the colimit by Lemma~\ref{lem:allprop}. This proves the first assertion.

Each $c_p$ is a $d_2$-cycle by the sphere lifts of the symbols and Hopf maps. On the coefficient complex in half-degree eight, project by the tame symbol at $p$ and then reduce modulo squares. The symbol $\{-1,p\}$ maps to the class of $-1$ in $\mathbb F_p^\times/(\mathbb F_p^\times)^2$, nonzero since $p\equiv3\pmod4$. Thus $c_p$ maps to $\alpha^4 S$ in $\mathcal H^{5,8}(L/2)$, which remains nonzero after inverting $\alpha$. Every $c_{p'}$ with $p'\ne p$ has zero projection here. This proves independence on page two and hence on page three by the first assertion. In a real closure $p$ has a square root and
\[
 \{-1,p\}=2\{-1,\sqrt p\}=0 .
\]
All these classes therefore belong to the stated kernel.
\end{proof}

\subsection{Specialization of the fourth differential}

\begin{theorem}[The rational fourth differential]\label{thm:Qd4}
In the integral $\MGL$-based Adams--Novikov spectral sequence over $\mathbb Q$, one has
\begin{equation}\label{eq:Qd4full}
 \boxed{\ d_4(\alpha^j\zeta^2)=\alpha^{j+5}\rho^3 S\ne0,\qquad j\ge0.\ }
\end{equation}
The equality holds over every characteristic-zero field, with nonzero right hand side when the field is ordered. It is an equality on page four of the original integral sequence, without inverting $\alpha$ or completing at two.
\end{theorem}
\begin{proof}
We work at two during the calculation, with $\Lambda=\mathbb Z_{(2)}$. By \eqref{eq:2line} the target of the differential over a field in question is killed by two, so this loses no information about its integral value. We use $D_r^s(h,n)$ and $B_r(h,n)$ as defined above, also for the finite fields with odd characteristic (with that characteristic inverted). Colimits are used only on finite pages.

Here are the details of propagation for an odd finite field and its finite extensions. The two-cell sequence \eqref{eq:hopfext} and \eqref{eq:Kline} apply to the sphere with the characteristic inverted, with $d=0$. The one-bar representative $[b_1]$ in the classical column gives $\alpha$ in filtration one and stem zero. It has no incoming differential on pages $r\ge2$, and the targets in negative stem vanish by connectivity and normalization. The calculation of the connecting map in \eqref{eq:etaLES} therefore gives surjectivity for $s\ge h$ and injectivity for $s\ge h+2$ on page two. The cycle and boundary argument of Lemma~\ref{lem:allprop} now applies verbatim on successive pages without a characteristic-zero convergence assumption. In particular $D_r^s(h,n)\to B_r(h,n)$ is an isomorphism for $s\ge h+r$. For a concrete common choice in the finite-field arguments here and in Proposition~\ref{prop:finited3third}, take $w=20$. For $0\le h\le5$, $n\ge0$ and $2\le r\le8$ one has $s=w-h+n\ge h+r$. For the abutments used in stems one through three this weight also satisfies $w\ge\max(3h+5,4h)$ in \cite[Corollary 4.9]{OR}.

\emph{The two possible components over $\mathbb Q$.}
Write $J(F)=H^{1,2}(F,\Lambda)$. The exact sequence \eqref{eq:M3exact} also holds over $\mathbb Q$: for a coefficient of weight $i$, only the slices $i+2$ and $i+3$ can contribute, and the only possible relation entering the latter from the former has coefficient $H^{0,2}=0$. The negative-weight and weight-zero and weight-one complexes give the other required vanishings. The quotient map is the projection to the earlier slice; the symbol slot is its kernel. The coactions are as in \eqref{eq:M3exact}, by naturality of the slice formula for the oriented cooperations. In this case $K_3^M(\mathbb Q)\otimes\Lambda=\mathbb Z/2\{\rho^3\}$ (the calculation for number fields in \cite{BT}), whereas $J(\mathbb Q)=\mathbb Z/8$ by the calculation of $H^{1,2}(\mathbb Q,\mathbb Z)=\mathbb Z/24$ recalled in \cite[Section 5]{RSOfirst}.

At the target $(s,h,n)=(6,3,3)$, projection to the quotient of \eqref{eq:M3exact} gives a map on the second page
\begin{equation}\label{eq:Qquotientmap}
 D_2^6(3,3;\mathbb Q)\longrightarrow
 H^6(D_8\otimes J(\mathbb Q))\cong J(\mathbb Q)/2.
\end{equation}
Here $D_q$ is the classical Lazard cobar complex of half-degree $q$, with coefficients localized at two. Indeed the tensor and Tor groups in the universal coefficient sequence use respectively $(s,q)=(6,8)$ and $(7,8)$ in the integral cobar. These groups are $\mathbb F_2\{\alpha^5\zeta\}$ and zero by the localized algebra $H$ and the finite-page injectivity range on Chow degree zero. The kernel of \eqref{eq:Qquotientmap} is the image of the symbol slot by exactness. In the symbol slot this bidegree is already in the isomorphism range for $\alpha$-localization, by the same comodule estimate as for Lemma~\ref{lem:allprop} on page two. Its two generators have localized names $\rho^3 S$ and $\rho^3 a^3$, by the calculation for $L/2$ in Lemma~\ref{lem:lowbands}. The latter maps to zero on page two: multiply \eqref{eq:rhorelation} by $\alpha^3\zeta$ to get the corresponding unlocalized class. Thus the kernel is generated by $\alpha^5\rho^3 S$. Its image on page four over $\mathbb Q$ is nonzero by restriction to a real closure and Theorem~\ref{thm:real4}. It suffices to find a page-two representative of $d_4(\zeta^2)$ having zero projection in \eqref{eq:Qquotientmap}. In particular we need not identify the entire page-four restriction kernel.

\emph{Finite fields and two forced third differentials.}
Let $F=\mathbb F_\ell$ with $\ell$ odd. In positive weight $m$ the $2$-local motivic cohomology of $F$ is concentrated in cohomological degree one and
\[
 J_m=H^{1,m}(F,\Lambda)\cong (\mathbb Z/(\ell^m-1))_{(2)}.
\]
For example, rational motivic cohomology in positive weight vanishes by Quillen's finite field calculation \cite{Quillen} and the rational weight decomposition; the torsion coefficient sequence and norm residue comparison identify the $2$-primary groups with the invariants and cohomology of $\mathbb Q_2/\mathbb Z_2(m)$. Frobenius acts by $\ell^m$ and $\ell^m-1$ is surjective on this divisible group, yielding exactly the displayed group. Weight zero has only $H^{0,0}=\Lambda$ and negative weights vanish. In the slice formula for $M_n$, this implies that the positive even $n$ rows are zero, and for $n=2m-1>0$ the single slice slot gives
\[
 M_{2m-1}(F)=L\langle-m\rangle\otimes J_m .
\]
There are no slice relations on this slot: an incoming or outgoing differential would have cohomological degree shifted by an odd integer of absolute value at least three, and no such slot is nonzero. The multiplicative slice computation gives the classical coaction on $L$, with $J_m$ in the coefficient slot. These identifications hold for the actual groups by the increasing connectivity of the effective covers. For $n=0$ the complex is the classical cobar.

By the natural universal coefficient sequence for $D_{w+m}\otimes J_m$ and passage to the $\alpha$-colimit, for $n=2m-1>0$ the groups $B_2(h,n;F)$ fit into exact sequences
\begin{equation}\label{eq:finiteuct}
 0\longrightarrow H_{h-m+1}\otimes J_m\longrightarrow B_2(h,2m-1;F)
 \longrightarrow \operatorname{Tor}^{\mathbb Z}_1(H_{h-m},J_m)\longrightarrow0,
\end{equation}
where $H_i$ denotes the stem-$i$ summand of $H=\mathbb F_2[z,S]/(S^2)$, with $H_i=0$ for $i<0$. These groups are killed by two by the high-filtration estimate. In particular the needed dimensions are
\[
 \begin{array}{c|rrrrrr}
       &n=0&1&2&3&4&5\\ \hline
 h=2   &1&1&0&1&0&1\\
 h=3   &1&2&0&1&0&\text{--}
 \end{array}
\]
All entries in stem one with $n\ge5$ and stem two with $n\ge7$ vanish already on page two. In column one of stem three the tensor generator $uS$ uses a generator $u$ of $F^\times/(F^\times)^2$. It is a product of the symbol and $S$.

For this argument we may, and will, restrict to odd primes at which the filtration-one class $S$ specializes as the classical generator and is a cycle through $d_6$. The spreading argument below ensures that all but finitely many primes have this property. Symbols and $\alpha$ lift from the sphere and so do not support differentials. In column zero of stem three the sole generator $S$ has no incoming differential, by nonnegativity of the Chow degree. The only possible incoming $d_2$ into column one of stem three is from $B_2(4,0)=\mathbb F_2\{z^2\}$, whose $d_2$ is zero by the Leibniz rule and the order two of $z$. Even-length outgoing differentials from any positive odd column have zero target, since positive even columns vanish. Thus $B_3(3,1)$ is two-dimensional and contains the cycle $uS$.

We claim that the two maps
\begin{equation}\label{eq:finiteforcedd3}
 B_3(3,1;F)\xrightarrow{d_3}B_3(2,3;F),\qquad
 B_3(3,3;F)\xrightarrow{d_3}B_3(2,5;F)
\end{equation}
are both surjective, and the second is an isomorphism. First, the two targets on page three coincide with their page-two groups, since both adjacent positive even columns are zero for $d_2$. They are one-dimensional by \eqref{eq:finiteuct}. The same argument applies to the second source. To force the first map, choose an arbitrarily large fixed weight $w$ in stem two. At filtration $s=w-2+3$ and in each competing source at the finite pages below, the map to the $\alpha$-colimit is an isomorphism by Lemma~\ref{lem:allprop}. The stem-two abutment is zero at large weights: use the high-weight comparison over fields of finite cohomological dimension \cite[Corollary 4.9]{OR} and the $2$-local periodic answer \cite[Theorem 8.1]{BH}. The finite-field MANSS converges strongly by Theorem~\ref{thm:positive}, since $\operatorname{cd}_2(F)=1$. This assertion may be applied integrally with $\ell$ inverted and then localized on the finite filtrations; no interchange of an inverse limit and localization is required. The target in column three has no outgoing differential of length at least three, since stem one vanishes in columns $n\ge5$. All of its possible incoming differentials other than $d_3$ vanish: $d_2$ has even source column, $d_4$ comes from $S$ in column zero, and longer incoming lengths have negative source column. The sole factor in column three must therefore be hit by $d_3$. Its source has dimension two with the cycle $uS$, so the kernel is precisely the line generated by $uS$.

Apply the same argument to the target in column five, stem two, at the same large weight. No outgoing differential can occur and $d_2,d_4$ have even source columns. The possible $d_5$ has source in column one of stem three, now generated by the surviving image of $uS$, which does not support a differential. The possible $d_6$ comes from $S$ in column zero and is zero. No higher differential can enter. The target must thus be hit by the second map in \eqref{eq:finiteforcedd3}. Both its source and target are one-dimensional on page three. In these forcing arguments the unbounded outgoing lengths have zero target on page two itself; thus only finitely many page comparisons with the colimit are used. In particular we obtain the finite-page conclusion
\begin{equation}\label{eq:finitecyclezero}
 D_3^6(3,3;F)=D_2^6(3,3;F),\qquad
 d_3\text{ is injective on }D_3^6(3,3;F).
\end{equation}
Indeed the source maps isomorphically to $B_3(3,3;F)$, since $6=3+3$. The target of this $d_3$ need not be identified separately with its colimit to infer injectivity. In particular any page-two representative of an element of this fourth page is already zero on page two. This stronger conclusion, rather than vanishing of the fourth page alone, is needed for specialization.

\emph{Spreading a finite-page representative.}
Take $B=\operatorname{Spec}\mathbb Z[1/2]$. Over $B$ we use the finite pages of the cobar resolution at $\MGL_\Lambda$, not an identification with any Chow tower. The universal polynomial for $\zeta_B$ in Proposition~\ref{prop:Qd3} has order dividing two and hence $d_2(\zeta_B^2)=0$. Over the generic point its third differential vanishes by that proposition. The finite pages over $\mathbb Q$ are the filtered colimit of those over the nonempty opens of $B$: in any fixed bidegree the homotopy groups of the finite cobar stages and fibers satisfy continuity by \cite[Lemma A.7]{Hoy}, and kernels, images and quotients commute with filtered colimits. This also applies to the finite-page differentials. Thus there is one open $U\subset B$ where $d_3(\zeta_U^2)=0$. We can shrink $U$ further to spread the filtration-one class $S$ and its cycle conditions through $d_6$. Its specialization is the same classical cobar class: for the diagonal coefficient groups, projection to the slice of index equal to the weight gives the classical complex with coefficient $H^{0,0}$. These projections commute with the two maps from $\operatorname{Spec}\mathbb Z_{(\ell)}$ to its generic and residue fields, as follows also from the slice comparison below. The class over $\mathbb Q$ in this classical complex is the chosen $S$. This proves the claimed property outside a finite set of primes. Alternatively one can spread an Adams lift of the algebraic Hopf map itself.

Now choose one page-two representative $y_U$ of $d_4(\zeta_U^2)$, so that its page-three class is a $d_3$-cycle. Choose a prime $\ell\equiv3$ or $5\pmod 8$ in $U$, which is possible by infinitude of the primes in these progressions. Put $R=\mathbb Z_{(\ell)}$, and denote the restrictions by $y_R,y_{\mathbb Q},y_F$. Each is a representative at the indicated finite pages. By \eqref{eq:finitecyclezero} the image $y_F$ is zero \emph{on page two}. We next compare the projections of this very representative at the two fibers of $R$.

\emph{The weight-two projection and its specialization.}
Use the slices of $Y=\MGL_\Lambda^{\wedge(a+1)}$ for each cosimplicial degree $a$. The Thom calculation of the cooperations \cite[Section 6]{NSO} and the slice theorem \cite[Theorem 3.1]{Mixed} identify $s_qY$ with the shifted motivic Eilenberg--MacLane spectrum tensored with the classical degree-$2q$ cooperations in degree $a$. The theorem applies over $R$ because $\ell$ is a unit in $\Lambda$. The maps on slices are the classical cobar maps on these cooperation groups, by naturality of orientation and the Lazard generators. For the bidegree $(2w+3,w)$, every slice below $q=w+2$ is zero on this homotopy group and the group one stem higher: the relevant motivic cohomology has negative cohomological degree in weights zero and one, or negative weight. Since $Y$ is effective, descending the finite segment of the slice tower therefore gives an isomorphism on this group from $f_{w+2}Y$ to $Y$. Projection to $s_{w+2}Y$ gives, on the normalized page-one complex at $w=6$, a cochain map to $D_8\otimes J(R)$. Only the lower-slice vanishings are required for this projection; there is no assertion about slice convergence on an arithmetic base.

The generic-point pullback commutes with effective covers (it is an open immersion). For the residue field one uses instead the canonical maps $i^* f_q Y\to f_q i^*Y$ induced by preservation of effectivity, and the associated maps of slices. Under the slice identifications these maps are the usual restrictions of motivic cohomology and of the universal orientation generators: in slice zero this follows from \cite[Theorems 9.16 and 11.3]{SpitzMZ}, and higher slices use the same Lazard and cooperation generators of the Thom calculation. Thus the projections described above commute with both restrictions. No claim that an arbitrary closed pullback commutes with effective covers is being used. For the diagonal projection used in spreading $S$ one applies the identical argument with $q=w$ and negative weights below it. A verification on maps out of shifted units is included in the proof of Theorem~\ref{thm:residue}. It only uses the relative slice calculation.

Localization in motivic cohomology gives $J(R)\simeq J(\mathbb Q)$, since the groups $H^{-1,1}(F,\Lambda)$ and $H^{0,1}(F,\Lambda)$ vanish. Since $\ell\equiv3,5\pmod8$, the finite field group $J(F)=J_2$ has order eight, the same as $J(\mathbb Q)$. The restriction $J(R)\to J(F)$ induces an isomorphism modulo two. To see the generator explicitly, take a lift in $H^{0,2}(R,\mathbb Z/8)$ of a generator of $J(R)$ under the coefficient Bockstein. Its restriction to $\mathbb Q$ is a generator of $H^{0,2}(\mathbb Q,\mathbb Z/8)$, since $H^{0,2}(\mathbb Q,\Lambda)=0$. Via the natural cycle class to $H^0_{\mathrm{et}}(R,\mu_8^{\otimes2})$ it is therefore a generator on the generic point by norm residue comparison. The cycle class is compatible with restriction on the Dedekind base with $8$ invertible (the invertible-coefficient comparison of \cite[Theorem 3.9, Section 5.2.3 and the construction of Theorem 9.16]{SpitzMZ}). The finite \`etale sheaf $\mu_8^{\otimes2}$ is constant on $R$, since every odd square is $1$ modulo $8$. The section which is a generator on the generic point remains a generator on the residue field. The field comparison and Bockstein on $F$, where $H^{0,2}(F,\Lambda)=0$, now prove the assertion. This argument tests an element of order eight, not just its order-two multiple, which would not detect the quotient modulo two.

On cohomology in degree six the universal coefficient sequence identifies $H^6(D_8\otimes J(R))$ with $J(R)/2$, naturally for both fibers, by the same classical cobar groups used in \eqref{eq:Qquotientmap}. Its map to $H^6(D_8\otimes J(F))$ is an isomorphism. The zero class $y_F$ on page two has zero projection there. Consequently $y_R$ has zero projection in $J(R)/2$, and the projection of $y_{\mathbb Q}$ in \eqref{eq:Qquotientmap} vanishes. We have kept the same representative throughout; simply knowing that a fourth-page restriction was zero would not suffice.

By the kernel calculation for \eqref{eq:Qquotientmap}, the page-four value of $d_4(\zeta^2)$ over $\mathbb Q$ is in the line generated by $\alpha^5\rho^3 S$. It is nonzero by the real-closure calculation. Equality follows, and multiplicativity with the permanent class $\alpha$ proves \eqref{eq:Qd4full} for all $j$. Finally every characteristic-zero field is an extension of $\mathbb Q$; finite-page functoriality and Proposition~\ref{prop:Qd3} give the asserted equality there. Nonvanishing over ordered fields follows by restriction to any real closure.
\end{proof}

\begin{remark}[Arithmetic scope]
Proposition~\ref{prop:real-kernel} concerns the target of the possible $d_3$, whose finite components are excluded by tame symbols. In contrast, the projection to $H^{1,2}/2$ for the fourth differential is not detected by real restriction, and even the tame symbols on $K_3^M(\mathbb Q)$ cannot detect it. The forced differentials \eqref{eq:finiteforcedd3} and the specialization of an order-eight class remove this additional component. Theorem~\ref{thm:Qd4} determines the specified family of fourth differentials; sharp stationarity over $\mathbb Q$ requires a further analysis. Section~\ref{sec:proofH} gives the required reduction and then proves optimality.
\end{remark}

Theorem~\ref{thm:residue}, Proposition~\ref{prop:Qd3} and Theorem~\ref{thm:Qd4} together prove Theorem~\ref{thm:intro-residue}.

\section{Proof of Theorem H: arithmetic boundary lifting}\label{sec:proofH}

\subsection{Reduction to three arithmetic columns}\label{sec:reduction}

We use $\Lambda=\mathbb Z_{(2)}$ in the following calculations. All targets of length at least five entering stem three, and the targets of the new third and fourth differentials considered here, have filtration strictly greater than the stem. They are killed by two, so their vanishing or identification at two gives the corresponding integral statements. We do not make a uniform assertion about odd-primary source groups in low filtration.

\begin{lemma}[A second descent over the rationals]\label{lem:Qdescent}
Over $\mathbb Q$ one has $d_2(\gamma\zeta)=d_3(\gamma\zeta)=0$ and
\begin{equation}\label{eq:Qdescent}
 \alpha d_4(\gamma\zeta)=\alpha^5\rho^4 S\ne0
 \quad\text{on page four.}
\end{equation}
The vanishing and equality hold after arbitrary extension of the characteristic-zero ground field.
\end{lemma}
\begin{proof}
The identity $\alpha\gamma=\rho\zeta$ on page two and the Leibniz calculation in \eqref{eq:descent4} are valid over $\mathbb Q$; in particular the second differential is zero. Its third differential has target $D_3^4(3,3)$. In the notation of \eqref{eq:M3exact} its page-two representative has a projection
\[
 D_2^4(3,3)\longrightarrow H^4(D_6\otimes J(\mathbb Q))\cong J(\mathbb Q)/2.
\]
The tensor and Tor groups here use $\mathcal H^{4,6}(L)=\mathbb F_2\{\alpha^3\zeta\}$ and $\mathcal H^{5,6}(L)=0$, respectively, by Lemmas~\ref{lem:allprop} and~\ref{lem:lowbands} on Chow degree zero. The kernel is generated by $\alpha^3\rho^3S$. Indeed $K_3^M(\mathbb Q)_{(2)}=\mathbb Z/2\{\rho^3\}$, and the calculation of \(\mathcal H^{4,7}(L/(2,a))\) in Lemma~\ref{lem:edge4} applies without a change of ground field. The other possible image in $\mathcal H^{4,7}(L/2)$ comes from multiplication by $a$ on $\mathcal H^{4,6}(L/2)$. This latter group is generated by the reduction of $\alpha^3\zeta$: the copy of $L/2$ associated with the sign in $K_1^M(\mathbb Q)$ is a direct summand, and Lemma~\ref{lem:allprop} puts this group in the comparison range. Multiplying \eqref{eq:rhorelation} by $\alpha\zeta$ kills its image in $M_3$. Thus the kernel statement does not require the quotient by $J/2$ to split.

For the finite field $F=\mathbb F_\ell$ considered in Theorem~\ref{thm:Qd4}, positive even Chow degrees are zero. In particular $D_3^4(3,3;F)=D_2^4(3,3;F)$. The universal coefficient calculation just used gives $D_2^4(3,3;F)\cong J(F)/2$. Its map to $B_2(3,3;F)$ is an isomorphism: the tensor class in the classical excess-two group is already in its comparison range, and the Tor term vanishes. There is also no $d_2$ into or out of this group in the colimit. Consequently the second forced differential in \eqref{eq:finiteforcedd3} is injective on $D_3^4(3,3;F)$, including this filtration below the general page-three isomorphism range.

Spread the page-three source and one page-two representative of its third differential to a nonempty open of $\operatorname{Spec}\mathbb Z[1/2]$, using precisely the finite-page continuity of Theorem~\ref{thm:Qd4}. Choose $\ell\equiv3,5\pmod8$ in that open, outside the finite exceptional set for the forced differentials. The residue-field image of the representative is a $d_3$-cycle by $d_3^2=0$, so it is zero already on page two by the preceding injectivity. The weight-two projection over $\mathbb Z_{(\ell)}$ and the isomorphism on $J/2$ in the proof of Theorem~\ref{thm:Qd4} apply with half-degree six instead of eight. Thus the rational representative is in the symbol line. Its real restriction on page three is zero by the proof of \eqref{eq:descent4}; the symbol line has nonzero image on that page by Lemma~\ref{lem:extraedges}(1) and the real calculation. Hence the third differential is zero. Finally $\alpha(\gamma\zeta)=\rho\zeta^2$ on page four, and Theorem~\ref{thm:Qd4} gives \eqref{eq:Qdescent}. Nonvanishing follows from real restriction. This proves the integral assertion by the high-filtration estimate on the targets and proves the equality over other characteristic-zero fields by naturality. We have not cancelled $\alpha$ in \eqref{eq:Qdescent}.
\end{proof}

\begin{lemma}[Rational coefficient ranges]\label{lem:Qhighcoeff}
Over $\mathbb Q$, for $s\ge4$ and $n\ge9$, the group $D_2^s(3,n)$ is zero. For $n=5$ and $s\ge4$, it is generated by $\alpha^{s-1}\rho^5 S$, and restriction to a real closure is injective in this entry.
\end{lemma}
\begin{proof}
For $n\ge9$ use the slice indices $d=i+n$ and $b=d-l$ of \eqref{eq:bslots}. In the coefficient degrees $d\le3$, every nonzero slot has $p=n-2b\ge3$. The calculation of integral motivic cohomology of number fields (\cite[Corollary 3.3 and Theorem 3.2]{Kylling}, or localization as in Lemma~\ref{lem:arithmeticU}) gives zero for odd $b$, and $\mathbb Z/2$ generated by the sign class for even $b$. The symbol gives a comodule map $P=(L/(2,a))\langle-n\rangle\to M_n$. The relation $a\rho^n=0$ over $\mathbb Q$ follows from the first slice differential (\cite[Theorem 6.1]{Kylling}) and the maximal-slice argument of Lemma~\ref{lem:topM}. In degree $d\le3$ the incoming first slice differential to $b=0$ has image the multiples of $a$ on the sign summand. The slot $b=2$ is killed by that first differential to Chow degree $n-1$, by multiplication by $a$ on $L/2$. For $d\le2$ no higher incoming differential can hit the remaining sign: the only additional source is at $b=3$ in degree $n+1$, with $H^{n-5,n-2}=0$. This proves that the kernel of $P\to M_n$ is zero through $d=2$ and the cokernel is zero through $d=3$. The normalized-cochain and excess-three calculation in Lemma~\ref{lem:edge4} generates the page-two target by the class $\alpha^{s-1}S$ from $P$ (with its shift and symbol).

In degree $d=3$ one more relation kills this generator. The third \emph{slice} differential into $b=0$ from Chow degree $n+1$, $b=4$, has source $H^{n-7,n-3}$. Its sign class has nonzero real image, since $n-7\ge2$ and the integral Bockstein of $\tau^5\rho^{n-8}$ reduces to $\tau^4\rho^{n-7}$. By the real slice differential $d_3^{\mathrm{sl}}(u^2)=\rho^7 x_3$ and its integral number-field version (\cite[Theorems 5.4 and 6.1]{Kylling}), it imposes the relation $x_3\rho^n=0$ modulo $a\rho^n$. Here $x_3$ is the degree-three Lazard generator of that differential, and in the $2$-typical quotient modulo $(2,v_1)$ it is a unit multiple of $v_2$. The relation is in the last possible slice, so holds in the actual coefficients. In the explicit excess-three calculation of Lemma~\ref{lem:edge4} the generator in filtration $s\ge4$ is represented by $v_2[x|\cdots|x]$ with $s$ bars. Its image is therefore zero after the third slice relation. This proves the claimed vanishing on the Adams second page; the slice differential is used only to calculate its coefficients, not identified with an Adams differential.

For $n=5$ distinguish the lower slice $b=2$, with coefficient $J'=H^{1,3}(\mathbb Q,\Lambda)$, from the symbol slot $b=0$. All other slots vanish: $H^{3,4}=0$ and the groups with cohomological degree at most zero in positive weight are zero over a number field. The incoming first slice differential to the symbol slot has coefficient $H^{2,4}$ and image exactly $a$ times the sign: it is $L$-linear, has Lazard degree one, and is nonzero on the sign by \eqref{eq:slicedone}. Longer incoming differentials have coefficients $H^{0,3}$ or negative cohomological degree and vanish. Thus this highest-slice submodule is exactly $P=(L/(2,a))\langle-5\rangle$. On $b=2$ the only possible outgoing differential is the first slice differential, whose coefficient map $J'\to\mathbb F_2$ is nonzero on the subgroup of order two by \eqref{eq:slicedone}; the rest of the map is obtained by multiplication by $a$. No differential can enter this slot. If $J'_0$ is the kernel of this coefficient map, then $J'_0$ is torsion-free at two: $J'\simeq\Lambda\oplus\mathbb Z/2$ by Lemma~\ref{lem:arithmeticU}. We obtain an exact sequence of comodules
\[
 0\longrightarrow P\longrightarrow M_5\longrightarrow L\langle-3\rangle\otimes J'_0\longrightarrow0.
\]
The coactions on the slice quotients are the classical ones by the oriented cooperation calculation, and the symbol slot has its primitive sphere generator. Only these quotient coactions are used. In degree $s$ the quotient cobar has half-degree $w+3=s+1$ and zero cohomology for $s\ge4$: its universal coefficient tensor term is zero by $H_1=0$ and the page-two injectivity range on Chow degree zero, and its Tor term is zero by torsion-freeness. The sign submodule therefore surjects on $D_2^s(3,5)$. Lemma~\ref{lem:edge4}'s calculation for $P$ identifies the generator.

For completeness the sign generator on a real closure is nonzero in this range; this also checks that no real restriction argument below cancels a class known only after taking a quotient page. In the $n=5$ slice calculation over a real closed field, the kernel of $P\to M_5$ vanishes through $d=4$ and its cokernel is uniquely $2$-divisible through that degree. Indeed at $b=0$ only the multiples of $a$ on the sign are hit by the first slice differential. The other possible sources at $b=3,4$ in degree $n+1=6$ have $H^{0,3},H^{-2,2}$, both uniquely $2$-divisible, and their earlier differentials vanish by rational vanishing and divisibility. At $b=2$ the sign in $H^{1,3}$ is killed by the first differential, leaving the uniquely divisible part; the odd or negative cohomological slots in this range are uniquely divisible as well. These are precisely the real coefficient and differential facts used in Lemma~\ref{lem:topM}. In the normalized complex in positions $s-1,s$ the allowed indices satisfy $d\le4,3$, respectively. The kernel contributes nothing there or in $s+1$. The group $H^{s-1}$ of the cokernel is $2$-divisible, since any cocycle in degree $s-1$ can be divided by two and the next cochain group is $2$-torsion-free. Its connecting map to the exponent-two cohomology of $P$ is zero. Hence the cohomology of $P$ injects into the real page-two entry. Its displayed generator is nonzero by \eqref{eq:height2}. Restriction preserves the symbol and $S$, so the claimed rational restriction is injective.
\end{proof}

\begin{lemma}[The zero column in stem four]\label{lem:Qzero4}
Over $\mathbb Q$, $D_5^s(4,0)_{(2)}=0$ for every $s\ge0$.
\end{lemma}
\begin{proof}
The Chow-zero complex is classical. In the classical $2$-local Adams--Novikov $E_2$ chart the entries of half-degree $q=s+4$ for $1\le s\le4$ are generated by $\alpha_5$ and $\alpha_1^{s-2}\alpha_3^2$ for $2\le s\le4$, respectively; these are the positions $(t-s,s)=(9,1),(10,2),(11,3),(12,4)$ of the alpha-family chart and there are no additional entries there (\cite[Section 1, charts]{IsaksenCharts}). The identity $\alpha_1\alpha_5=\alpha_3^2$ is also recalled in \cite[Section 8]{AM}. Filtration zero vanishes by the rational logarithm and torsion-freeness. The group in filtration four generates all higher filtrations by Lemma~\ref{lem:allprop} on page two. Thus above filtration one every class is a multiple of $\zeta^2$, which supports the nonzero differential in Theorem~\ref{thm:Qd4}. The filtration-one class, if it survives to page four, has $\alpha$-multiple $\zeta^2$ there, and must support a nonzero fourth differential by the Leibniz rule. Otherwise it is already absent. Since each positive-filtration group here is of order two, the assertion follows.

We give an independent check of the four chart entries. Work in the $2$-typical normalized cobar complex of \cite[Theorem 34]{Naumann}, using Hazewinkel generators in half-degrees one and three. For $q=s+4$ each factor in cochain degrees $s-1,s,s+1$ has half-degree at most six, by positivity in the bar slots. The next generator has half-degree seven. Put $x=t_1$, $u=t_2$. Modulo two, $v_1$ is invariant and $x$ is primitive. In the order of composition of Lemma~\ref{lem:edge4} the other formulas are
\[
  \eta_R(v_2)-v_2=v_1^2x+v_1x^2,\qquad
  \overline\Delta(u)=x\otimes x^2+v_1 x\otimes x .
\]
For example, write $\ell_1=v_1/2$ and $2\ell_2=v_2+\ell_1v_1^2$ for the logarithm coefficients. Substituting $\eta_R\ell_1=\ell_1+x$ and $\eta_R\ell_2=\ell_2+\ell_1x^2+u$ before reduction gives the first identity. Applying the latter substitution twice gives the second.

For reproducibility use monomials $v_1^a v_2^b[x^{i_1}u^{j_1}|\cdots|x^{i_k}u^{j_k}]$ of total half-degree $q$, with each $i_l+3j_l>0$. Expand the right unit on the coefficient and the coproduct in one bar at a time, discarding empty bars. Let $r_0,r_2$ denote the ranks of the incoming differential over $\mathbb Q,\mathbb F_2$, respectively. Rational acyclicity in $q>0$ gives $r_0=\sum_{k=s}^q(-1)^{k-s}\dim C^k_q$. Row reduction modulo two gives
\[
\begin{array}{c|rrrr}
 (s,q)&(1,5)&(2,6)&(3,7)&(4,8)\\ \hline
 r_0&2&12&36&81\\
 r_2&1&11&35&80\\
 \operatorname{rank}_{\mathbb F_2}(\partial_{\rm in}\mid v_1^4[x]^s)&2&12&36&81
\end{array}
\]
The torsion of the incoming cokernel is exactly the torsion of cohomology since the outgoing image is free. Thus $r_0-r_2=1$ counts the cyclic factors at two. In the first position the cocycle $(\eta_R(v_1^5)-v_1^5)/2$, and in the remaining positions $\alpha^{s-2}\zeta^2$, are killed by two in cohomology. Their reductions are $v_1^4[x]^s$ by the formulas for the right unit. The augmented ranks show that these reductions are nonzero. The cyclic groups consequently have order two, and $\alpha\alpha_5$ and $\zeta^2$ agree in the second position.
\end{proof}

\begin{theorem}[A reduced range for rational stationarity]\label{thm:Qthirdbound}
Let $R_{\mathbb Q}^{\min}(3)$ denote the least uniform stationary Adams page for stem three over $\mathbb Q$. Then
\[
 \boxed{5\le R_{\mathbb Q}^{\min}(3)\le9.}
\]
More precisely, any nonzero differential of length $r\ge5$ entering stem three must have one of the following target Chow degrees $n$ and source Chow degrees $m=n-r+1$:
\[
\begin{array}{c|c|c}
r & n & m\\ \hline
5&6,7,8&2,3,4\\
6&6,7,8&1,2,3\\
7&7,8&1,2\\
8&8&1
\end{array}
\]
This preliminary reduction leaves nine positions to check in Subsection~\ref{sec:boundarylifting}. No outgoing differential from stem three has length at least five.
\end{theorem}
\begin{proof}
The lower bound follows from Theorem~\ref{thm:Qd4}; the absence of outgoing differentials follows from Theorem~\ref{thm:Psecond}. A length-$r$ incoming differential with $r\ge5$ has target $s\ge r$ and $n\ge r-1$ by nonnegative filtration and Chow degree. We can work at two because its target is killed by two. When $n\ge9$, Lemma~\ref{lem:Qhighcoeff} rules out the target on page two, including the endpoint $s=5$.

The column $n=5$ for $s\ge6$ is killed by the same multiplication of \eqref{eq:Qd4full}. For $s=5$ choose a page-two representative of $d_4(\gamma\zeta)$. Its real restriction is $\alpha^4\rho^4 S$ already on page two: the real target is cyclic by Lemma~\ref{lem:edge4} and has nonzero fourth-page value by \eqref{eq:descent4}. Multiplication by $\rho$ and the injectivity of real restriction for $n=5$ in Lemma~\ref{lem:Qhighcoeff} identify the resulting page-two class as $\alpha^4\rho^5 S$. Thus the generator in column five is zero on page five, by $d_4(\rho\gamma\zeta)$ or because it already vanished. All length-five incoming differentials into $n=4$ have source column zero, excluded by Lemma~\ref{lem:Qzero4}.

For $r\ge9$ the target has $s\ge9$ and $n\ge8$. Columns $n\ge9$ have just been excluded, and the only remaining possibility $r=9,n=8$ has source column zero, again excluded. Hence page nine suffices. For lengths five through eight, nonnegative source degree and the disappearance of source column zero give exactly the displayed rows of the table. All statements apply uniformly in weight without passing to a limit of localized pages.
\end{proof}

\begin{remark}[Arithmetic groups in the reduced range]\label{rem:Qremaining}
The remaining coefficient slots in columns six, seven and eight can be specified more precisely. Besides the symbol slot $b=0$, the only possible slots through coefficient degree three on these columns are respectively
\[
 (b,p,q)=(2,2,4),\qquad (3,1,4),\qquad (3,2,5).
\]
For columns seven and eight the even slot $b=2$ has only a sign and is killed by the first slice differential. For column six let $A_6$ be the kernel of the first slice differential on $H^{2,4}(\mathbb Q,\Lambda)$ with target $aK_5^M(\mathbb Q)_{(2)}$. It removes the sign, but need not remove the finite-place torsion. For seven and eight write $A_7=H^{1,4}(\mathbb Q,\Lambda)$ and $A_8=H^{2,5}(\mathbb Q,\Lambda)$. The slot $b=3$ in these two cases has no first outgoing slice differential, and the second slice differential is zero by \cite[Theorem 6.1 and its proof]{Kylling}. No higher slice differential can leave it. The lower slots vanish by the number-field cohomology range; incoming slice differentials to these arithmetic slots have cohomological degree at most zero and positive weight. Thus the quotient by the symbol submodule in each of columns six, seven and eight is $L\langle-(n-b)\rangle\otimes A_n$. The symbol submodule is a quotient of $P$ with kernel zero in degrees at most two, by the first slice relation and the absence of a second slice differential. The excess computation in Lemma~\ref{lem:edge4} therefore generates its degree-$s$ cohomology by the symbol class for $s\ge4$. For $s\ge6$ this symbol contributes nothing on page five by Theorem~\ref{thm:Qd4}. Applying the universal coefficient sequence to the three indicated arithmetic slots, the corresponding $E_5$ targets in that range are subquotients, respectively, of
\[
 A_6[2],\qquad A_7/2,\qquad A_8/2.
\]
Indeed their classical excesses are $1,0,0$: $H_1=0$ and $H_0=\mathbb F_2$, with no negative-excess term. The filtration-five endpoint for length five can also have the symbol submodule and must be treated separately. Subsection~\ref{sec:boundarylifting} treats this endpoint directly and lifts the boundaries that eliminate the three arithmetic contributions.
\end{remark}

\subsection{Arithmetic coefficient groups}\label{sec:arith-coefficients}
We use the localization sequence to identify the ramified and unramified parts of the three target coefficient groups.

\begin{proposition}[Arithmetic coefficients]\label{prop:arithsplit}
Write $J_m(\ell)=H^{1,m}(\mathbb F_\ell,\Lambda)$ and use $A_6,A_7,A_8$ as in Remark~\ref{rem:Qremaining}. The direct sums of ordinary residues and the indicated unramified specialization have the following descriptions:
\[
 \begin{split}
 A_6&\xrightarrow{\sim}\bigoplus_{\ell\text{ odd}} J_3(\ell),\\
 A_7&\simeq\mathbb Z/16,\\
 A_8&\xrightarrow{\sim}\bigoplus_{\ell\text{ odd}} J_4(\ell).
 \end{split}\tag{*}
\]
All ordinary residues of $A_7$ are zero. For $R=\mathbb Z_{(\ell)}$, $H^{1,4}(R,\Lambda)\to A_7$ is an isomorphism, and closed-point specialization induces an isomorphism $A_7/2\to J_4(\ell)/2$ when $\ell\equiv3,5\pmod8$.
\end{proposition}
\begin{proof}
The localization sequence for $\operatorname{Spec}\mathbb Z$ and its generic point, together with the finite-field formula above, reads in the relevant range
\[
 0\to H^{2,m}(\mathbb Z,\Lambda)\to H^{2,m}(\mathbb Q,\Lambda)
 \to\bigoplus_\ell J_{m-1}(\ell)\to H^{3,m}(\mathbb Z,\Lambda)
 \to H^{3,m}(\mathbb Q,\Lambda).
\]
The preceding group vanishes because $H^{0,m-1}(\mathbb F_\ell,\Lambda)=0$. The summand at two vanishes since $2^{m-1}-1$ is odd. By \cite[Theorem 10.1]{KRO} we have $H^{2,4}(\mathbb Z,\Lambda)=\mathbb Z/2$, $H^{3,4}(\mathbb Z,\Lambda)=0$ and $H^{3,5}(\mathbb Z,\Lambda)=\mathbb Z/2$. Only the order at two is needed in bidegree $(2,4)$.

We verify the weight-five vanishing at two separately. Put $U=H^{2,5}(\mathbb Z,\Lambda)$. The coefficient sequence gives
\[
  0\longrightarrow H^{1,5}(\mathbb Z,\Lambda)/2
    \longrightarrow H^{1,5}(\mathbb Z,\mathbb Z/2)
    \longrightarrow U[2]\longrightarrow0 .
\]
The first term has dimension two since $H^{1,5}(\mathbb Z,\Lambda)=\Lambda\oplus\mathbb Z/2$. The middle term has dimension two by real restriction, with one-dimensional image and kernel \cite[Theorem 10.1 and Lemma 10.2]{KRO}. Hence $U[2]=0$. On the other hand $U$ embeds in $H^{2,5}(\mathbb Q,\Lambda)$ by the preceding localization sequence. The latter is torsion since $H^{2,5}(\mathbb Q,\mathbb Q)$ is the weight-five summand of $K_8(\mathbb Q)\otimes\mathbb Q$, which vanishes by Borel's rank theorem \cite[IV, Theorem 1.18]{Weibel}. A torsion $\Lambda$-module without elements of order two is zero. This argument uses no conjectural integral vanishing in odd weight.

The map $H^{3,5}(\mathbb Z,\Lambda)\to H^{3,5}(\mathbb Q,\Lambda)$ is injective. Its generator reduces nontrivially by the coefficient sequence and is detected over $\mathbb R$ by \cite[Lemma 10.2]{KRO}. The same real-restriction test detects the generator in $H^{2,4}(\mathbb Z,\Lambda)$. The first slice differential defining $A_6$ is nonzero on this sign generator by the real calculation (its target is the order-two sign group). Its restriction to the localization kernel is therefore an isomorphism onto the target. Consequently restriction of the residue sum to $A_6$ is bijective, regardless of whether the original extension has a canonical splitting. This proves both asserted residue isomorphisms.

For $m=4$, localization in degree one gives $H^{1,4}(\mathbb Z,\Lambda)\simeq A_7$ and the same isomorphism for $R$. By the integral calculation this group is finite. The rational coefficient sequence and field norm-residue comparison then identify it with $H^0(\mathbb Q,\mathbb Q_2/\mathbb Z_2(4))$. The cyclotomic character has image $\mathbb Z_2^\times$. Every odd fourth power is one modulo sixteen, and $3^4-1=80$ has valuation four. The invariants thus have order sixteen. For the specialization assertion take a Bockstein lift to $H^{0,4}(R,\mathbb Z/16)$ of a generator. The generic restriction is a generator; the cycle class to the finite constant sheaf $\mu_{16}^{\otimes4}$ is compatible with both fibers, as in the specialization argument in Theorem~\ref{thm:Qd4}. Its residue-field restriction is a generator of order sixteen. Since $v_2(\ell^4-1)=4$ when $\ell\equiv3,5\pmod8$, the Bockstein on the finite field identifies that generator with a generator of $J_4(\ell)$. Ordinary residues, on the other hand, land in $H^{0,3}(\mathbb F_\ell,\Lambda)=0$.
\end{proof}

\subsection{Finite-field third differentials}\label{sec:finite-differentials}

\begin{proposition}[Two additional finite-field differentials]\label{prop:finited3third}
For every odd prime $\ell$, with $F=\mathbb F_\ell$, the maps
\begin{equation}\label{eq:forcedall}
 B_3(4,3;F)\xrightarrow{d_3} B_3(3,5;F),\qquad
 B_3(4,5;F)\xrightarrow{d_3} B_3(3,7;F)
\end{equation}
are onto. The first induces an isomorphism from the Tor quotient of its source in \eqref{eq:finiteuct}. The second is an isomorphism. Consequently $D_4^s(3,5;F)=D_4^s(3,7;F)=0$ for $s\ge7$.
\end{proposition}
\begin{proof}
\emph{Obtaining the column-zero cycles.}
We show that for every $\ell$ there is some finite extension $F'/F$ over which the column-zero classes $S$ and $z^2$ are cycles through $d_8$. We can use a single number field for this purpose.

Over $\mathbb C$ there is an integral class $\mu_9\in\pi_{9,5}\mathbf1$ realizing the classical $\mu_9$ at two, by \cite[Lemma 2.10 and the proof of Theorem 3.2]{Horn} and \cite[Section 8]{AM}. We explain why a class with this realization exists over some number field. Use the fixed inclusion $\overline{\mathbb Q}\subset\mathbb C$. By continuity \cite[Lemma A.7]{Hoy}, the class comes from a smooth integral affine $\overline{\mathbb Q}$-scheme $U$ of finite type and a point $\operatorname{Spec}\mathbb C\to U$. Indeed one first descends to a finitely generated extension and then shrinks a smooth model. By smooth adjunction the class over $U$ is represented by a map
\[
 S^{9,5}\wedge\Sigma^\infty_+U\longrightarrow\mathbf1
 \quad\text{over }\overline{\mathbb Q}.
\]
Choose a closed point of $U$, necessarily rational over $\overline{\mathbb Q}$. After extension to $\mathbb C$, its evaluation and the original evaluation have the same Betti realization, since the two complex points are joined by a path in the analytification of the smooth geometrically integral scheme $U$. The evaluation at the algebraic point descends by continuity to a number field $E$.

Over $E$ its image in $\pi_{9,5}\MGL_\Lambda$ vanishes by negative Chow degree. Choose a first Adams lift in $\pi_{9,5}\fib(\mathbf1_\Lambda\to\MGL_\Lambda)$. Its cocycle has filtration one and internal bidegree $(10,5)$. Realization identifies the column-zero complex with the classical one by the universal orientation. The classical detection of $\mu_9$ in \cite[Section 8]{AM} therefore identifies this class with $\alpha_5$. A first lift of an actual sphere element supplies a cycle on every finite page. Also $S$ is a cycle over $E$ by base change of the algebraic Hopf class from $\mathbb Q$. By the classical identity $\alpha\alpha_5=\zeta^2$, the square and its $\alpha$-multiples are cycles there.

For any odd $\ell$ choose a place $v$ of $E$ over $\ell$. Equation~\eqref{eq:uniformizersp} transports these column-zero cycles to its residue field $F'$ with the same classical detectors. This argument works at ramified places as well, since the symbol used is that of a uniformizer of $E_v$ chosen in $E$. There is no factor equal to the ramification index. Thus the required finite extension exists for every odd prime.

\emph{Forcing the differentials over the extension.}

From \eqref{eq:finiteuct} one obtains the following table of dimensions over $F'$ on page two (positive even columns are omitted, and the shown stems are zero in all larger columns):
\[
\begin{array}{c|rrrrrr}
 h\backslash n &0&1&3&5&7&9\\\hline
 0&1&1&0&0&0&0\\
 1&0&1&1&0&0&0\\
 2&1&1&1&1&0&0\\
 3&1&2&1&1&1&0\\
 4&1&2&2&1&1&1
\end{array}
\]
In stem one, column one, the Tor group $J_1[2]$ has no outgoing differential and its only possible incoming one is $d_2$ from $z$ in stem two, column zero. The high-weight stem-one abutment vanishes by \cite[Corollary 4.9]{OR}, so $d_2(z)$ generates this Tor line. By multiplication by the permanent cycle $S$, the class $zS$ has $d_2$ projecting onto the Tor line of $B_2(4,1)$. The nonvanishing of the projection follows by naturality of the universal coefficient sequence and the isomorphism $H_0\xrightarrow{S}H_3$. Thus $B_3(4,1)$ is generated by the surviving tensor line $u z^2$, which cannot support any of the competing differentials through $d_8$. In $B_3(4,3)=B_2(4,3)$ the tensor line is the product of $S$ and the tensor generator in $B_3(1,3)$. The latter cannot support any differential, since its possible targets in stem zero vanish. Hence this tensor line also cannot support a differential, even if it is later hit.

At high fixed weight the stem-three abutment over $F'$ has order four by \cite[Corollary 4.9]{OR}, since the Witt group of a finite field of odd characteristic has order four. The two factors in columns zero and one generated by $S,uS$ survive: the outgoing maps vanish by permanence of $S$ and the symbol, and the only possible incoming map into column one is $d_2(z^2)=0$. Both columns five and seven have one-dimensional page-three terms, with no outgoing maps from page three onwards. The possible incoming lengths for column five are $3,5,6$. Length five would come from $B_5(4,1)$, generated by $u z^2$ if nonzero; length six comes from $z^2$. Both vanish. Thus $d_3$ onto column five must be nonzero, since there is no room in the abutment for a third factor. Its kernel is exactly the tensor line in $B_3(4,3)$. For column seven the possible incoming lengths are $3,5,7,8$. Length five comes from that surviving tensor line in column three and is zero. Lengths seven and eight are excluded by the cycles $u z^2,z^2$. Hence the remaining possible $d_3$ onto column seven is nonzero. Its source is one-dimensional. For example, the weight $20$ used in the proof of Theorem~\ref{thm:Qd4} works for every competing page here. The longer outgoing differentials have zero targets already on page two, and longer incoming ones have negative source column. Strong convergence over finite fields applies at that weight by Theorem~\ref{thm:positive}, as in the proof of Theorem~\ref{thm:Qd4}.

\emph{Descent to the prime field.}
Write $f:\operatorname{Spec} F'\to\operatorname{Spec} F$, and let $d=[F':F]$. Restriction and transfer are defined on the cobar resolutions. For transfer use the natural counit
\[
 f_* f^*Y_F^a\simeq f_! f^!Y_F^a\longrightarrow Y_F^a
\]
for a finite \'etale morphism. Applying mapping spectra and finite partial totalizations gives transfer on finite pages. The exchange maps and projection formula of the six operations are recalled in \cite[Section 2 and Proposition C.13]{HoyTrace}. In the four positive odd columns of \eqref{eq:forcedall} the page-three terms in question agree with page two because the neighboring even columns are positive. Restriction after transfer on each cobar term is the sum of the Galois conjugates, by base change along $f$ and the decomposition of $F'\otimes_F F'$. Restriction on $J_m$ is the inclusion of Frobenius invariants in $\mathbb Q_2/\mathbb Z_2(m)$. It is injective. The single-slot description therefore identifies transfer on this complex with the identity on the classical factor tensored with the norm on $J_m$. Indeed restriction is injective on the relevant page-one groups, which are sums of copies of $J_m$. The norm commutes with the classical cobar operations and with the action of $[b_1]$. Thus the transfer is $\alpha$-linear on the page-two terms in question, and hence on the identical page-three terms. This is the compatibility required for the colimit in \eqref{eq:forcedall}. On the cyclic groups the norm is multiplication by
\[
 1+\ell^m+\cdots+\ell^{(d-1)m}=(\ell^{dm}-1)/(\ell^m-1)
\]
in the common divisible module. Its valuation is exactly the difference of the valuations of the two group orders. Restriction is thus an isomorphism on $J_m[2]$, and transfer is onto on $J_m/2$. For instance, for $\mathbb F_9/\mathbb F_3$ and $m=4$ the two group orders, on the base and on the extension respectively, are $16$ and $32$. Restriction is zero on the quotients by two, whereas the norm multiplier $82$ has valuation one and gives a surjection on those quotients.

For the first map in \eqref{eq:forcedall}, restriction is an isomorphism on the source Tor quotient $J_2[2]$ and on the target $J_3[2]$. It takes the source tensor line into the tensor line. The calculation over $F'$ now identifies the kernel over $F$ and proves surjectivity. For the second map transfer carries a nonzero differential to a nonzero differential, since its target is $J_4/2$ and transfer is surjective there. This proves \eqref{eq:forcedall}. The unlocalized conclusion follows from Lemma~\ref{lem:allprop} on page four.
\end{proof}

The finite-field targets vanish on page four. To draw a conclusion over $\mathbb Q$ we will work one page earlier. The point is to realize a prescribed collection of local differentials as the images of one rational differential in a specified filtration.

\subsection{Arithmetic boundary lifting in the third stem}\label{sec:boundarylifting}

We keep $\Lambda=\mathbb Z_{(2)}$ up to the final integral assertion. It will suffice to lift the boundaries in Adams filtration five. Their sources then have filtration two, below the general isomorphism range for passage to $B_3$. We will apply the comparison to a finite-field source only after constructing an actual class in that filtration.

Write $P_n=(L/(2,a))\langle-n\rangle$, and let $I_n$ be its image in $M_n$ under the map sending $1$ to $\rho^n$. Set
\[
 A_4=H^{2,3}(\mathbb Q,\Lambda),\qquad
 A_5=J'_0\subset H^{1,3}(\mathbb Q,\Lambda)
\]
with $J'_0$ as in Lemma~\ref{lem:Qhighcoeff}. We use $A_6,A_7,A_8$ from Remark~\ref{rem:Qremaining}. Define $q_n$ by the following table. Here $p_n=2q_n-n$ and $b_n=n-q_n$.
\begin{equation}\label{eq:liftindices}
\begin{array}{c|ccccc}
 n &4&5&6&7&8\\ \hline
 b_n &1&2&2&3&3\\
 p_n &2&1&2&1&2\\
 q_n &3&3&4&4&5
\end{array}
\end{equation}

\begin{lemma}[Coefficient projections and real restriction]\label{lem:liftcoeff}
For $4\le n\le8$ there are exact sequences of comodules over $\mathbb Q$
\begin{equation}\label{eq:liftcoeffseq}
 0\longrightarrow I_n\longrightarrow M_n
 \xrightarrow{p_n^{\rm ar}} L\langle-q_n\rangle\otimes A_n
 \longrightarrow0.
\end{equation}
For $4\le n\le6$ we have $I_n=P_n$ and restriction to the real closure $k_0=\mathbb Q^{\rm rc}$ maps the first term isomorphically to the first term of
\begin{equation}\label{eq:liftreal}
 0\longrightarrow P_n\longrightarrow M_n(k_0)
 \longrightarrow N_n\longrightarrow0,
\end{equation}
where $N_n$ is uniquely $2$-divisible. Consequently, in these three columns the projection in \eqref{eq:liftcoeffseq} is onto in cobar cohomology in every bidegree, including filtration zero.
\end{lemma}
\begin{proof}
In the notation of \eqref{eq:bslots}, the nonsymbol slots that survive are given by \eqref{eq:liftindices}. For $n=4$ the single lower slot is $H^{2,3}$, as in \eqref{eq:coefficientproj}. The first slice differential from $H^{1,3}$ in column five has image the multiples of $a$ on the sign by \eqref{eq:slicedone}. The calculation for column five is in Lemma~\ref{lem:Qhighcoeff}. For columns six through eight the slots and their outgoing differentials are given in Remark~\ref{rem:Qremaining}. In more detail, the $b=1$ slots there are zero. The $b=2$ slot leaves $A_6$ in column six and is killed on the sign in columns seven and eight. The $b=3$ entries for seven and eight have no surviving outgoing differential, using \cite[Theorem 6.1 and its proof]{Kylling}. All larger $b$ have nonpositive cohomological degree in positive weight or vanish by weight. An incoming slice differential to the indicated arithmetic slot has source with nonpositive cohomological degree and vanishes. For $n=4,5,6$ the only relation on the symbol is the first slice relation. Indeed the higher sources in column $n+1$ have cohomological degree $n-2r-1$ for slice length $r\ge2$. The sole positive case is $H^{1,4}$ for $n=6$, $r=2$, and the second slice differential is zero. This also explains why no assertion about injectivity of $P_8\to M_8$ is needed.

The symbol is primitive. Its image is therefore a subcomodule and the quotient has just the indicated arithmetic slot. The $L$-action on it is the ordinary one by multiplicativity of slices. Its generators $1\otimes x$ have the lowest possible weight $-q_n$ in the quotient. Their reduced coaction is zero since every positive cooperation has strictly positive half-degree and would require a coefficient in smaller weight. This gives the classical coaction in \eqref{eq:liftcoeffseq} without any splitting assumption.

For \eqref{eq:liftreal} take the real algebraic closure $k_0=\mathbb Q^{\rm rc}\subset\mathbb R$. In this field $H^{p,q}=0$ for $p\le0<q$ by continuity from number fields and \cite[Theorem 3.2]{Kylling}. In weight zero use $\mathbb Z(0)$, and negative weights vanish. In particular every slot with $b\ge3$ in columns four through six is zero. The sign summand of $K_n^M(k_0)_{(2)}$ has uniquely $2$-divisible complement by Lemma~\ref{lem:lowbands}. In $b=1$ the groups are uniquely $2$-divisible by Lemma~\ref{lem:topM}. In $b=2$ use $H^{0,2}=0$ for $n=4$ and the first slice differential on the sign for $n=5,6$. This leaves a uniquely $2$-divisible group in that slot. In the incoming direction the only possible higher source for a relation on the sign is $H^{1,4}$ at $n=6,r=2$. This group is $2$-divisible by Lemma~\ref{lem:topM}. Its first differential is zero since the target is torsion-free and the differential vanishes rationally. It therefore cannot hit the exponent-two symbol quotient on the next page. This gives exactly the relation $a\rho^n=0$ on the sign and leaves a finite extension of uniquely $2$-divisible groups in each weight in $N_n$. The compatibility of the sign maps follows from restriction of the sphere symbol and the Lazard generators.

For fixed internal degree, apply normalized cobar cohomology to the two exact rows. The connecting homomorphism for \eqref{eq:liftreal} is zero. Its source is uniquely $2$-divisible since division by two commutes with the cochain differential, and its target is killed by two. The comparison on that target is the identity on the cohomology of $P_n$. Naturality makes the connecting homomorphism for \eqref{eq:liftcoeffseq} zero, as required.
\end{proof}

\begin{lemma}[The source slots]\label{lem:liftsourcearith}
The sum of residues is an isomorphism
\[
 A_4\xrightarrow{\sim}\bigoplus_{\ell\ {\rm odd}}J_2(\ell).
\]
For $m=5,6$ every $x\in A_m$ has a primitive lift
\[
 \widetilde x\in D_2^0(2,m;\mathbb Q)
\]
such that $d_2\widetilde x=0$ and $\bar t\,\widetilde x=0$ on page two. There is a class $x_5\in A_5$ specializing to a generator of $J_3(3)/2$.
\end{lemma}
\begin{proof}
In weight three, $H^{2,3}(\mathbb Z,\Lambda)=0$ and $H^{3,3}(\mathbb Z,\Lambda)$ injects into $H^{3,3}(\mathbb Q,\Lambda)$ by reduction and real restriction, using \cite[Theorem 10.1 and Lemma 10.2]{KRO}. Localization as in Proposition~\ref{prop:arithsplit} proves the assertion about $A_4$.

The generator $1\otimes x$ of the coefficient slot in weight $-q_m=2-m$ is primitive. Lift this invariant by Lemma~\ref{lem:liftcoeff}. The target of $d_2$ is $D_2^2(1,m+1)$. In the quotient of \eqref{eq:liftcoeffseq} the classical half-degree there is $3-b_{m+1}<2$, so the degree-two normalized cochain group is zero. In the symbol term $P_{m+1}$, the required cohomology is $\mathcal H^{2,3}(L/(2,a))=0$. Indeed in the notation of Lemma~\ref{lem:edge4} the two possible bars $[x|x^2],[x^2|x]$ are spanned by the differentials of $[u]$ and $[x^3]$. There is no symbol relation in the coefficient degrees used here, since the kernel of $P_{m+1}\to I_{m+1}$ is zero through degree two. Thus $d_2\widetilde x=0$.

For $m=6$, the class $\rho\widetilde x$ is in coefficient degree $d=2$ in $M_7$, strictly below the arithmetic slot at $b=3$. For $m=5$ its image in the arithmetic quotient of $M_6$ is $\rho\cup x$ in $H^{2,4}(\mathbb Q,\Lambda)$ by multiplicativity of slices. This product is zero. Both factors extend over $\mathbb Z$ by localization. The reduction of $x$ restricts to zero over $\mathbb R$ because $x$ is in the first slice kernel, which on the sign is detected by \eqref{eq:slicedone}. Reduction followed by real restriction is injective on the order-two group $H^{2,4}(\mathbb Z,\Lambda)$, as in Proposition~\ref{prop:arithsplit}. Hence in both cases $\rho\widetilde x$ is in the symbol submodule, which $a$ annihilates. The equality $\bar t=a\rho$ proves the assertion in the actual coefficients.

Finally Lemma~\ref{lem:arithmeticU} gives an integral class with reduction $\tau^2\{2\}$ in $H^{1,3}$. Its real reduction is zero, so the first slice differential is zero by real detection on the target $aK_4^M(\mathbb Q)_{(2)}$. Take this class for $x_5$. By \eqref{eq:uniformizersp} its reduction specializes at $3$ to $\tau^2\{\overline{2}\}\ne0$ in $H^{1,3}(\mathbb F_3,\mathbb Z/2)$. Here one can also compute the specialization by applying the mod-two tame symbol to $\{3\}\tau^2\{2\}$. Thus its specialization generates $J_3(3)/2$.
\end{proof}

\subsubsection{Lifting the differentials before inverting the Hopf class}

Set
\[
 T_6=\bigoplus_{\ell\ {\rm odd}}J_3(\ell)[2],\qquad
 T_7=J_4(3)/2,\qquad
 T_8=\bigoplus_{\ell\ {\rm odd}}J_4(\ell)/2.
\]
Use the following testing maps on the indicated pages. In columns six and eight take the residues at all odd primes, and in column seven take $\operatorname{sp}_3^3$. After each of these maps pass to the finite-field $\alpha$-colimit. Thus the local target columns are $5,7,7$, respectively. By \eqref{eq:finiteuct} their stem-three groups on pages two and three are the displayed groups, with the direct sums taken over the indicated places. We write $\Theta_n$ for these tests in the rational target filtration five, distinguishing the page by the domain.

\begin{lemma}[Detection in filtration five]\label{lem:testfive}
For $6\le n\le8$ the maps
\[
 \Theta_n:D_2^5(3,n;\mathbb Q)\longrightarrow T_n
\]
have kernel generated by $\alpha^4\rho^n S$, possibly zero. They annihilate all incoming $d_2$-boundaries. Consequently the kernel on $D_3^5(3,n;\mathbb Q)$ is contained in the line generated by the image of this symbol class.
\end{lemma}
\begin{proof}
The normalized complex for the arithmetic quotient of \eqref{eq:liftcoeffseq} is $D_{8-b_n}\otimes A_n$. In column six the universal coefficient sequence in degree five has zero tensor term and Tor term $A_6[2]$, since
\[
 H^5(D_6)=0,\qquad H^6(D_6)=\mathbb F_2\{\alpha^6\}.
\]
In columns seven and eight it has tensor term $A_n/2$ and zero Tor term, using $H^5(D_5)=\mathbb F_2\{\alpha^5\}$ and $H^6(D_5)=0$. These classical calculations are in the comparison range of Lemma~\ref{lem:allprop} in column zero, with the last vanishing also immediate from normalization.

By Theorem~\ref{thm:residue} and \eqref{eq:uniformizersp}, the tests on these quotients are exactly the maps of Proposition~\ref{prop:arithsplit} on the indicated torsion subgroups or quotients modulo two. For instance the classical half-degree $w+q_n$ is unchanged when residue increases $w$ by one and decreases $q_n$ by one. For the middle column $H^{1,4}$ extends over $\mathbb Z_{(3)}$. To check the filtration at the level of a coefficient of weight $i$, residue sends $(i,n)$ to $(i+1,n-1)$ and preserves the slice index $l$. Thus $d=i+n$ and $b=d-l$ are unchanged. Multiplication by $[\pi_v]$ before residue preserves the same indices in the composite. The symbol comes from the highest slice $l=d$, while each finite-field target here has its sole slot at $b>0$. Hence the symbol maps to zero and the map on the quotient is determined on that single associated graded piece. At filtration five all three finite-field page-two targets map isomorphically to $B_2$ by $5=3+2$. Thus the tests factor through the arithmetic projection followed by an injection. In particular the residue tuples have finite support. Exactness identifies the kernel with the image of the symbol cohomology. Lemma~\ref{lem:edge4} gives its asserted generator, since the kernel of $P_n\to I_n$ is zero through degree two and has zero normalized cochains in position six in this calculation.

Every local target has positive even neighboring columns, which vanish on page two. Hence every rational incoming $d_2$ maps to zero, and a rational $d_2$-cycle testing to zero on page three already tests to zero on page two. This proves the last assertion without requiring an isomorphism $D_3^5\to B_3$.
\end{proof}

The indices for lifting can be read off before computing any boundary. A $d_3$ raises $n$ by two and preserves $w$. At source filtration two and target filtration five both formulas for $w$ give $8-n$. The local columns are shifted only in the two residue tests.
\[
\begin{array}{c|c|c|c|c}
 n & w & \text{columns over }\mathbb Q & \text{test}
     & \text{columns over the residue field}\\ \hline
 6&2&4\to6&(\partial_\ell)_\ell&3\to5\\
 7&1&5\to7&\operatorname{sp}_3^3&5\to7\\
 8&0&6\to8&(\partial_\ell)_\ell&5\to7
\end{array}
\]

\begin{theorem}[Arithmetic boundary lifting]\label{thm:boundarylift}
For each $n=6,7,8$ the composite
\begin{equation}\label{eq:sharpcomposite}
 D_3^2(4,n-2;\mathbb Q)
 \xrightarrow{\ d_3\ }D_3^5(3,n;\mathbb Q)
 \xrightarrow{\ \Theta_n\ } T_n
\end{equation}
is surjective. Thus every finitely supported tuple of the indicated finite-field boundaries in columns six and eight, and the unramified boundary tested at $3$ in column seven, is realized by a single rational $d_3$ in the stated bidegree. The sources can also be taken on the integral page, with the tests applied after localization at two. In each column $D_4^5(3,n;\mathbb Q)$ is generated by the surviving image of $\alpha^4\rho^n S$.
\end{theorem}

\begin{proof}
We construct the three sources before localizing at $\alpha$. For the two residue tests and the specialization test the respective local source columns are $3,5,5$. In these odd columns both neighboring even columns vanish. Thus on the finite-field side the class on page three is determined by its page-two representative. It suffices to check that the proposed rational classes are $d_2$-cycles and that their local images have the required components in \eqref{eq:forcedall}. The tests commute with $d_3$ and the suspension signs disappear on $T_n$.

\emph{Column six.}
Choose $c\in A_4[2]$. In the arithmetic quotient of $M_4$ take
\begin{equation}\label{eq:torlift}
 \xi(c)=(a\alpha\zeta)c\in H^2(D_5\otimes A_4).
\end{equation}
This notation means the map from the mod-two cobar complex induced by $1\mapsto c$. Indeed $d_{\rm cob}a=2[b_1]$ for the unit convention used here, so the indicated cochain is closed after multiplication by $c$. The integral Bockstein of the mod-two class $a\alpha\zeta$ is $\alpha^2\zeta$ up to sign. This element remains nonzero after inverting $\alpha$, by Lemma~\ref{lem:lowbands}. On the localized classical cohomology the Tor projection is therefore the generator in $\operatorname{Tor}_1(H_2,\mathbb Z/2)$. Under $1\mapsto\partial_\ell c$ the induced map
\[
 \operatorname{Tor}_1(\mathbb Z/2,\mathbb Z/2)
 \longrightarrow\operatorname{Tor}_1(\mathbb Z/2,J_2(\ell))
       =J_2(\ell)[2]
\]
sends $1$ to $\partial_\ell c$, as seen by resolving the first argument. This computes the quotient coordinate in \eqref{eq:finiteuct} even when the map on tensor terms modulo two is zero. Here $a$ occurs only in a mod-two cocycle.

Lift $\xi(c)$ to $y\in D_2^2(4,4;\mathbb Q)$ by Lemma~\ref{lem:liftcoeff}. Its real restriction projects to zero in the cohomology of $N_4$. Indeed $A_4$ is torsion and $N_4$ is torsion-free, so the map of quotient comodules to $N_4$ is zero. By exactness the real restriction of $y$ comes from $P_4$. The same symbol cohomology is available over $\mathbb Q$, so subtract its image to obtain a lift $y_4(c)$ with zero real restriction. This correction leaves every arithmetic coordinate unchanged. Now
\[
 d_2 y_4(c)\in D_2^4(3,5;\mathbb Q)
\]
has zero real restriction. Lemma~\ref{lem:Qhighcoeff} makes that restriction injective. Hence $y_4(c)$ is a $d_2$-cycle. By Lemma~\ref{lem:liftsourcearith}, the tuples $(\partial_\ell c)_\ell$ run through the direct sum of all the source Tor lines. The first map in \eqref{eq:forcedall} identifies each of them with its target line. This proves surjectivity for $n=6$.

\emph{Column seven.}
Take $x_5$ from Lemma~\ref{lem:liftsourcearith}, and set
\[
 y_5=\alpha\zeta\,\widetilde x_5\in D_2^2(4,5;\mathbb Q).
\]
The product is a $d_2$-cycle by \eqref{eq:d2low} and Lemma~\ref{lem:liftsourcearith}, since
\[
 d_2 y_5=\pm\alpha^4\bar t\,\widetilde x_5=0 .
\]
On the coefficient quotient its specialization at $3$ is the product of the classical class $\alpha\zeta$ with the nonzero class of $x_5$ in $J_3(3)/2$. The symbol ambiguity maps to zero because the finite-field complex has a single slot. The tensor coordinate is therefore nonzero in $B_3(4,5;\mathbb F_3)$, where $\alpha\zeta$ corresponds to $z$. The second isomorphism of \eqref{eq:forcedall} gives the generator of $T_7$. Only the projection of the product has been specialized. No multiplicativity of \eqref{eq:uniformizersp} on arbitrary classes is needed.

\emph{Column eight.}
For $x\in A_6$ put
\[
 y_6(x)=\alpha\zeta\,\widetilde x\in D_2^2(4,6;\mathbb Q).
\]
The very same Leibniz calculation gives $d_2 y_6(x)=0$. Its image in $B_3(4,5;\mathbb F_\ell)$ has tensor coordinate $z\otimes(\partial_\ell x\bmod 2)$. Proposition~\ref{prop:arithsplit} allows these coordinates to be prescribed independently with finite support. Applying the second map in \eqref{eq:forcedall} at every prime proves surjectivity onto $T_8$.

A lift with a nonzero prescribed local differential cannot itself have been a $d_2$-boundary. For an arbitrary rational $d_3$-cycle in the target of \eqref{eq:sharpcomposite}, subtract the boundary just constructed with the same tests. The remainder is in the kernel of Lemma~\ref{lem:testfive}. This proves the assertion about page four.

Finally the Adams pages over $\mathbb Q$ commute with localization at two at each finite stage. On page one this follows from compactness of the spheres and the description by normalized cobar terms. Exactness of localization then gives the assertion by induction. Write a constructed page-three source as $y/b$ with $y$ integral and $b$ odd. Since $2T_n=0$, the integral source $y$ has the same tested differential. This does not require the mixed-characteristic residue to be defined integrally at its residue characteristic.
\end{proof}

\subsection{Completion of the proof of Theorem H}

\begin{proof}[Proof of the stationarity assertion of Theorem~\ref{thm:Qsharp}]
First work at two. In the proof of Theorem~\ref{thm:Qthirdbound} we showed that $\alpha^4\rho^5 S$ vanishes on page five. More precisely, if $v$ is a page-two representative of $d_4(\gamma\zeta)$, then $\rho v=\alpha^4\rho^5 S$ on page two, by the injective real test in column five. For $n=6,7,8$, multiplication by the permanent symbol $\rho^{n-5}$ gives
\[
 \rho^{n-4}v=\alpha^4\rho^n S .
\]
This page-two representative is zero on page five, since on page four it represents $d_4(\rho^{n-4}\gamma\zeta)$ up to sign, zero included. Thus Theorem~\ref{thm:boundarylift} gives $D_5^5(3,n;\mathbb Q)=0$ for all three columns. By the surjectivity part of Lemma~\ref{lem:allprop}, the same vanishing holds for every $s\ge5$ at fixed $n$. This uses the unlocalized endpoint in filtration five.

Any differential of length at least five entering stem three has target filtration at least five. Its integral target on page two is killed by two by \eqref{eq:2line}. Every subsequent subquotient is therefore unchanged by localization at two. The vanishing just proved is integral in the three columns. Theorem~\ref{thm:Qthirdbound} excludes every other such incoming differential and all outgoing differentials of those lengths. This proves uniform stationarity on page five. The nonzero fourth differential of Theorem~\ref{thm:Qd4} proves optimality. Formula~\eqref{eq:page} gives the Chow indexing.
\end{proof}

\section*{Methodologies}
OpenAI's ChatGPT and Codex were used to explore proof strategies, develop proposed arguments, draft and revise the text, reorganize the proofs and main statements, locate and compare references, write computational checks, and conduct a preliminary review. This assistance extended to the comparison of towers, the convergence and torsion arguments, and the arithmetic calculations, including the proposed finite-page residue and boundary lifting arguments. Responsibility for the proofs, citations and claims of novelty rests with the human authors.

\raggedbottom

\end{document}